\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{tikz}

\definecolor{hstInk}{HTML}{152F44}
\definecolor{hstOcean}{HTML}{006B78}
\definecolor{hstClay}{HTML}{A94416}
\definecolor{hstSlate}{HTML}{536775}
\tikzset{
  hst/.style={x=1cm,y=1cm,>=stealth,draw=hstInk,text=hstInk,
    line cap=round,line join=round,font=\small,inner sep=2pt},
  hst head/.style={font=\small\sffamily\bfseries,text=hstInk},
  hst note/.style={font=\footnotesize\sffamily,text=hstSlate},
  hst guide/.style={draw=hstSlate!75,line width=.48pt,dash pattern=on 2.2pt off 2.4pt},
  hst fine/.style={draw=hstSlate,line width=.55pt},
  hst main/.style={draw=hstOcean,line width=1.24pt},
  hst alt/.style={draw=hstClay,line width=1.13pt},
  hst root/.style={circle,minimum size=4.8pt,inner sep=0pt,draw=hstInk,
    line width=.85pt,fill=white},
  hst dot/.style={circle,minimum size=4.2pt,inner sep=0pt,fill=hstInk,draw=none}
}

\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Van Vleck spectral trees for high-order Heun operators.
  Proposed answers to Boris Shapiro's Problems 1--3},
  pdfauthor={YURI ODAGIRI},
  pdfsubject={Preprint, 31 December 2026 (s06)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\supp}{\operatorname{supp}}

\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Spec}{\operatorname{Spec}}

\allowdisplaybreaks[2]
\title{Van Vleck spectral trees for high-order Heun operators\\[4pt]
\large Proposed answers to Boris Shapiro's Problems~1--3}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 31 December 2026}
\begin{document}
\maketitle
\begin{center}
\begin{minipage}{0.9\linewidth}
\small\centering
This preprint has not been peer reviewed. The companion repository
\href{https://github.com/ixixi/heun-spectral-trees}{\texttt{ixixi/heun-spectral-trees}}
contains the Lean proofs, arithmetic certificates and instructions for reproducing the checks.
\end{minipage}
\end{center}
\begin{abstract}
This paper addresses Problems~1--3 of Boris Shapiro for Heun operators
of Fuchs index one and order $k\ge3$. The limiting holomorphic moments
of the Van Vleck zeros can describe both a measure with a planar
density and a measure on a tree. Which measure do the zeros select?

Suppose the leading polynomial $Q$ has noncollinear roots, possibly
repeated. For any fixed lower coefficients satisfying the degree
bounds, the normalized counting measures converge weakly to a positive
mother body on a finite tree. Every leaf is a root of $Q$. The spectra
converge in Hausdorff distance to the union of the roots and the
nonroots $t$ admitting at least two shortest rays from $t$ to infinity in the
metric $|(z-t)/Q(z)|^{1/k}|dz|$. We identify the limit before using
computer-assisted estimates to exclude cycles.

The exterior Cauchy transform is a relative period. Across an ordinary
edge its jump is the negative derivative of the action difference
between the two shortest rays. For quartic $Q$ with noncollinear roots the limit
is the unique compactly supported finite positive measure $\rho$ whose Cauchy transform solves
Shapiro's third-order equation near infinity and which satisfies the
following local condition. For each $t\in\supp\rho$ with $Q(t)\ne0$
there is a compactly supported probability $\sigma_t$ such that
$C_{\sigma_t}(z)^3=(z-t)/Q(z)$ for planar almost every $z$.
\end{abstract}

\section{Shapiro's three problems}\label{sec:intro}
This paper follows the problem and equation numbers in the published
version of Shapiro's article \cite[Sections~6--7, pp.~22--23]{S}.
The questions concern the linear Van Vleck parameters $t$ for which
a differential equation has a polynomial solution of degree $n$.
What distribution do these parameters approach as $n$ tends to infinity?

Let $k\ge3$, $a=1/k$, $N=k+1$. In Shapiro's normalization
\cite[(2)--(4)]{S} consider
\[
 \D=\sum_{j=1}^k Q_j(z)\partial_z^j,\qquad
 \deg Q_j\le j+1,\qquad Q=Q_k=\prod_{j=1}^N(z-\xi_j).
\]
We scale the operator so that $Q$ is monic.
Write $n^{\underline j}=n(n-1)\cdots(n-j+1)$ and use $(b)_j$ for a
\emph{rising} factorial. For all sufficiently large $n$ put
\[
 \lambda_n=\sum_j [z^{j+1}]Q_j\, n^{\underline j},\qquad
 B_n=(z-\D/\lambda_n)|_{\C[z]_{\le n}},\qquad
 \mu_n=\frac1{n+1}\sum_{t\in\Spec B_n}\delta_t .
\]
The determinant counts algebraic multiplicities. For the underlying
sets we disregard repetitions. The eigenvalue equation is
$\D S=\lambda_n(z-t)S$.
We distinguish the spectral parameter $t$ from the argument $z$ of $S$.
Our conventions for potentials and transforms are
\[
 U^\nu(t)=\int\log|t-x|\,d\nu(x),\qquad
 C_\nu(t)=2\partial_t U^\nu(t)=\int\frac{d\nu(x)}{t-x}.
\]
These identities hold as distributions and pointwise at regular points.
Put $K=\operatorname{conv}Z(Q)$.

\paragraph{Problem 1. Which mother body do the spectral zeros select?}
Shapiro proved convergence of every holomorphic moment, convergence of
the Cauchy transforms and potentials outside $K$, and weak convergence
for collinear roots \cite[Theorems~2, 3 and~5]{S}. For noncollinear
roots the Dirichlet average following \eqref{moment2} has a planar
density on $K$ and the same limiting moments. These moments alone
cannot establish concentration on a tree.

Theorem~\ref{main} identifies the limit as a positive measure on a
finite tree. Its logarithmic potential agrees with that of Shapiro's
averaged frozen Toeplitz measure on the unbounded component of the
complement of the union of the two supports
\cite[Definition~1 and Proposition~5]{S}.
Every leaf is a root of $Q$, but a root can be a branch point.
Figure~\ref{fig:hst-supports} compares the Dirichlet average with the
spectral limit for $Q(z)=z^4-z$. The root at $0$ joins the three arms.
See Corollary~\ref{star} and, for zero lower coefficients in this
example, Colbrook~\cite{C}.

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \foreach \dx in {0,8.2}{
    \begin{scope}[xshift=\dx cm]
      \coordinate (O) at (0,0);
      \coordinate (R) at (0:1.80);
      \coordinate (U) at (120:1.80);
      \coordinate (D) at (240:1.80);
      \ifdim\dx pt=0pt
        \node[hst head] at (.32,2.12) {Dirichlet average};
        \fill[hstOcean!9] (R)--(U)--(D)--cycle;
        \begin{scope}
          \clip (R)--(U)--(D)--cycle;
          \foreach \s in {-3.0,-2.82,...,3.3}
            \draw[hstOcean!45,line width=.35pt] (\s,-1.7)--++(2.2,3.4);
        \end{scope}
        \draw[hstOcean,line width=.75pt] (R)--(U)--(D)--cycle;
        \node at (.32,-2.08) {Support $K$};
      \else
        \node[hst head] at (.32,2.12) {Spectral limit};
        \draw[hst guide] (R)--(U)--(D)--cycle;
        \foreach \p in {R,U,D} \draw[hst main,line width=1.65pt] (O)--(\p);
        \node at (.32,-2.08) {Support $T_Q$};
      \fi
      \foreach \p in {R,U,D,O} \node[hst root] at (\p) {};
      \node[left=3pt] at (U) {$\zeta$};
      \node[left=3pt] at (D) {$\zeta^2$};
      \node[right=3pt] at (R) {$1$};
      \node[left=3pt,fill=white,inner sep=1pt] at (O) {$0$};
    \end{scope}
  }
  \node at (4.42,.51) {$Q(z)=z^4-z$};
  \draw[hstSlate!55] (3.14,.05)--(5.70,.05);
  \node[hst note] at (4.42,-.34) {Same holomorphic moments};
  \node at (4.42,-.80) {$M_0,M_1,M_2,\ldots$};
\end{tikzpicture}
\caption{Two supports for the same exterior Cauchy germ, with
$\zeta=e^{2\pi i/3}$. Hatching indicates support only.
The spectral zeros select the three arms on the right. Circles mark
roots of $Q$, including the branch point at $0$.}
\label{fig:hst-supports}
\end{figure}

\paragraph{Problem 2. How does the exterior germ determine the support?}
Shapiro and Tater conjectured a limit supported on a tree
\cite[\S4, Conjecture~3]{ST}. Weak convergence to a law depending only
on $Q$ is the index-one case of \cite[\S4, Conjecture~1]{HS}.
For noncollinear roots and fixed $k$, reconstruction has two steps. First recover $Q$
from the first $k+2$ Laurent coefficients $M_0,\ldots,M_{k+1}$ of the
exterior Cauchy transform by inverting \eqref{moment2}
(Section~\ref{sec:finish}). Then include every root and each
nonroot with at least two shortest rays to infinity. At an ordinary
edge both local branches extend holomorphically across the edge.
The distance comparison selects a different branch on each side.

For noncollinear roots each multiplicity is at most $k-1$. Use the
metric completion at the finite singularities of
\begin{equation}\label{metric}
 ds_t=\left|\frac{z-t}{Q(z)}\right|^a |dz|.
\end{equation}
At $t\in Z(Q)$ cancel the common factor. There is a cylindrical end of
circumference $2\pi$ with height $h_t(z)=\log|z|+o(1)$. For any sufficiently
high level $L$ define
\begin{equation}\label{distance}
 H_Q(t)=L-\dist_{ds_t}(t,\{h_t=L\}),\qquad
 c_k=\int_0^1\frac{1-(1-u)^a}{u}\,du .
\end{equation}
A \emph{shortest ray} is a shortest segment to such a level continued
normally to infinity. A \emph{tie} means that two or more such rays
exist. The metric changes with the point being tested. Define
\begin{equation}\label{tree}
 T_Q=Z(Q)\cup\{t\notin Z(Q):\text{there is a tie at }t\}.
\end{equation}

\begin{theorem}[Spectral selection and tree]\label{main}
For noncollinear roots, with arbitrary fixed lower coefficients,
\[
 \mu_n\ \Longrightarrow\ \mu_Q=\frac1{2\pi}\Delta H_Q,\qquad
 U^{\mu_Q}=H_Q-c_k,\qquad
 d_{\rm H}(\Spec B_n,T_Q)\longrightarrow0 .
\]
The probability $\mu_Q$ is atomless. Its support $T_Q\subset K$ is a
finite embedded tree with real-analytic open edges and positive edge
densities. Its leaves belong to $Z(Q)$. At each leading root its degree
equals the number of shortest rays for the canceled metric. Away from
the roots a tie of $d$ rays has degree $d$. The measure is a positive
mother body for the averaged frozen measure of \cite{S}.
\end{theorem}
Figure~\ref{fig:vv-spectra} shows finite spectra for four asymmetric root configurations.

\begin{figure}[p]
\centering
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=2.43cm,y=2.43cm,inner sep=1pt]
\path[use as bounding box] (-1.565,-1.51) rectangle (1.39,1.56);
\node[anchor=west,font=\sffamily\bfseries\small,text=hstOcean] at (-1.33,1.416) {(a)};
\node[anchor=west,text=hstInk,font=\small] at (-.96,1.416) {$k=3$};
\node[anchor=east,text=hstInk,font=\small] at (1.25,1.416) {$n=90$};
\draw[hstSlate!65,line width=.4pt] (-1.29,1.22)--(-1.29,-1.29)--(1.25,-1.29);
\foreach \a in {-1,0,1}{
 \draw[hstSlate!65,line width=.38pt] (\a,-1.29)--(\a,-1.333)
 node[below=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
 \draw[hstSlate!65,line width=.38pt] (-1.29,\a)--(-1.333,\a)
 node[left=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
}
\fill[hstOcean]
(-0.9000000,-0.4000000) circle[radius=0.91pt]
(-0.8518866,-0.3843464) circle[radius=0.91pt]
(-0.8046310,-0.3689809) circle[radius=0.91pt]
(-0.7582134,-0.3538926) circle[radius=0.91pt]
(-0.7126135,-0.3390700) circle[radius=0.91pt]
(-0.6678108,-0.3245008) circle[radius=0.91pt]
(-0.6237843,-0.3101722) circle[radius=0.91pt]
(-0.5805128,-0.2960708) circle[radius=0.91pt]
(-0.5379748,-0.2821821) circle[radius=0.91pt]
(-0.4961485,-0.2684914) circle[radius=0.91pt]
(-0.4550120,-0.2549829) circle[radius=0.91pt]
(-0.4145430,-0.2416404) circle[radius=0.91pt]
(-0.3747191,-0.2284469) circle[radius=0.91pt]
(-0.3355178,-0.2153850) circle[radius=0.91pt]
(-0.2969165,-0.2024365) circle[radius=0.91pt]
(-0.2588926,-0.1895831) circle[radius=0.91pt]
(-0.2214234,-0.1768060) circle[radius=0.91pt]
(-0.1844864,-0.1640861) circle[radius=0.91pt]
(-0.1480449,-0.1514009) circle[radius=0.91pt]
(-0.1122264,-0.1316444) circle[radius=0.91pt]
(-0.1120707,-0.1487965) circle[radius=0.91pt]
(-0.1000000,0.6000000) circle[radius=0.91pt]
(-0.0993576,-0.1074369) circle[radius=0.91pt]
(-0.0985765,-0.1831921) circle[radius=0.91pt]
(-0.0883260,-0.0833044) circle[radius=0.91pt]
(-0.0857205,-0.2192710) circle[radius=0.91pt]
(-0.0822470,0.5613746) circle[radius=0.91pt]
(-0.0772997,-0.0591859) circle[radius=0.91pt]
(-0.0727355,-0.2559529) circle[radius=0.91pt]
(-0.0663525,-0.0350983) circle[radius=0.91pt]
(-0.0646018,0.5231809) circle[radius=0.91pt]
(-0.0596231,-0.2932607) circle[radius=0.91pt]
(-0.0554868,-0.0110480) circle[radius=0.91pt]
(-0.0470602,0.4853937) circle[radius=0.91pt]
(-0.0463856,-0.3312196) circle[radius=0.91pt]
(-0.0447086,0.0129585) circle[radius=0.91pt]
;
\fill[hstOcean]
(-0.0340237,0.0369145) circle[radius=0.91pt]
(-0.0330243,-0.3698549) circle[radius=0.91pt]
(-0.0296190,0.4479875) circle[radius=0.91pt]
(-0.0234387,0.0608137) circle[radius=0.91pt]
(-0.0195393,-0.4091920) circle[radius=0.91pt]
(-0.0129604,0.0846496) circle[radius=0.91pt]
(-0.0122754,0.4109371) circle[radius=0.91pt]
(-0.0059296,-0.4492562) circle[radius=0.91pt]
(-0.0025962,0.1084161) circle[radius=0.91pt]
(0.0049722,0.3742173) circle[radius=0.91pt]
(0.0076462,0.1321072) circle[radius=0.91pt]
(0.0078066,-0.4900729) circle[radius=0.91pt]
(0.0177587,0.1557176) circle[radius=0.91pt]
(0.0216722,-0.5316669) circle[radius=0.91pt]
(0.0221250,0.3378036) circle[radius=0.91pt]
(0.0277326,0.1792418) circle[radius=0.91pt]
(0.0356707,-0.5740631) circle[radius=0.91pt]
(0.0375600,0.2026794) circle[radius=0.91pt]
(0.0391830,0.3016724) circle[radius=0.91pt]
(0.0471765,0.2259643) circle[radius=0.91pt]
(0.0498064,-0.6172857) circle[radius=0.91pt]
(0.0564254,0.2668170) circle[radius=0.91pt]
(0.0582109,0.2495121) circle[radius=0.91pt]
(0.0640843,-0.6613588) circle[radius=0.91pt]
(0.0785098,-0.7063057) circle[radius=0.91pt]
(0.0871638,0.2726942) circle[radius=0.91pt]
(0.0930888,-0.7521496) circle[radius=0.91pt]
(0.1078277,-0.7989130) circle[radius=0.91pt]
(0.1170952,0.2899631) circle[radius=0.91pt]
(0.1227330,-0.8466178) circle[radius=0.91pt]
(0.1378115,-0.8952857) circle[radius=0.91pt]
(0.1471654,0.3079020) circle[radius=0.91pt]
(0.1530703,-0.9449375) circle[radius=0.91pt]
(0.1685165,-0.9955939) circle[radius=0.91pt]
(0.1774493,0.3265447) circle[radius=0.91pt]
(0.1841573,-1.0472748) circle[radius=0.91pt]
;
\fill[hstOcean]
(0.2000000,-1.1000000) circle[radius=0.91pt]
(0.2079846,0.3459190) circle[radius=0.91pt]
(0.2388104,0.3660491) circle[radius=0.91pt]
(0.2699664,0.3869552) circle[radius=0.91pt]
(0.3014917,0.4086539) circle[radius=0.91pt]
(0.3334247,0.4311589) circle[radius=0.91pt]
(0.3658023,0.4544807) circle[radius=0.91pt]
(0.3986597,0.4786278) circle[radius=0.91pt]
(0.4320302,0.5036067) circle[radius=0.91pt]
(0.4659453,0.5294227) circle[radius=0.91pt]
(0.5004343,0.5560799) circle[radius=0.91pt]
(0.5355250,0.5835818) circle[radius=0.91pt]
(0.5712432,0.6119316) circle[radius=0.91pt]
(0.6076133,0.6411322) circle[radius=0.91pt]
(0.6446581,0.6711864) circle[radius=0.91pt]
(0.6823993,0.7020972) circle[radius=0.91pt]
(0.7208572,0.7338675) circle[radius=0.91pt]
(0.7600513,0.7665006) circle[radius=0.91pt]
(0.8000000,0.8000000) circle[radius=0.91pt]
;
\draw[hstClay,line width=.96pt] (-0.9,-0.4) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.1,0.6) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.2,-1.1) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.8,0.8) circle[radius=2.66pt];
\end{tikzpicture}%
\hspace{5.7mm}%
\begin{tikzpicture}[x=2.43cm,y=2.43cm,inner sep=1pt]
\path[use as bounding box] (-1.565,-1.51) rectangle (1.39,1.56);
\node[anchor=west,font=\sffamily\bfseries\small,text=hstOcean] at (-1.33,1.416) {(b)};
\node[anchor=west,text=hstInk,font=\small] at (-.96,1.416) {$k=5$};
\node[anchor=east,text=hstInk,font=\small] at (1.25,1.416) {$n=150$};
\draw[hstSlate!65,line width=.4pt] (-1.29,1.22)--(-1.29,-1.29)--(1.25,-1.29);
\foreach \a in {-1,0,1}{
 \draw[hstSlate!65,line width=.38pt] (\a,-1.29)--(\a,-1.333)
 node[below=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
 \draw[hstSlate!65,line width=.38pt] (-1.29,\a)--(-1.333,\a)
 node[left=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
}
\fill[hstOcean]
(-1.1000000,-0.3000000) circle[radius=0.84pt]
(-1.0529158,-0.2782031) circle[radius=0.84pt]
(-1.0069084,-0.2565938) circle[radius=0.84pt]
(-1.0000000,0.5000000) circle[radius=0.84pt]
(-0.9619372,-0.2351523) circle[radius=0.84pt]
(-0.9579662,0.4760303) circle[radius=0.84pt]
(-0.9179608,-0.2138601) circle[radius=0.84pt]
(-0.9167264,0.4524769) circle[radius=0.84pt]
(-0.8762319,0.4293204) circle[radius=0.84pt]
(-0.8749369,-0.1926998) circle[radius=0.84pt]
(-0.8364335,0.4065423) circle[radius=0.84pt]
(-0.8328227,-0.1716555) circle[radius=0.84pt]
(-0.7972820,0.3841251) circle[radius=0.84pt]
(-0.7915752,-0.1507130) circle[radius=0.84pt]
(-0.7587286,0.3620519) circle[radius=0.84pt]
(-0.7511513,-0.1298600) circle[radius=0.84pt]
(-0.7207253,0.3403073) circle[radius=0.84pt]
(-0.7115083,-0.1090863) circle[radius=0.84pt]
(-0.6832256,0.3188766) circle[radius=0.84pt]
(-0.6726040,-0.0883836) circle[radius=0.84pt]
(-0.6461846,0.2977463) circle[radius=0.84pt]
(-0.6343976,-0.0677455) circle[radius=0.84pt]
(-0.6095600,0.2769040) circle[radius=0.84pt]
(-0.5968494,-0.0471676) circle[radius=0.84pt]
(-0.5733117,0.2563382) circle[radius=0.84pt]
(-0.5599216,-0.0266469) circle[radius=0.84pt]
(-0.5374028,0.2360385) circle[radius=0.84pt]
(-0.5235783,-0.0061820) circle[radius=0.84pt]
(-0.5017994,0.2159953) circle[radius=0.84pt]
(-0.4877856,0.0142275) circle[radius=0.84pt]
(-0.4664711,0.1961998) circle[radius=0.84pt]
(-0.4525119,0.0345810) circle[radius=0.84pt]
(-0.4313906,0.1766444) circle[radius=0.84pt]
(-0.4177279,0.0548775) circle[radius=0.84pt]
(-0.3965338,0.1573218) circle[radius=0.84pt]
(-0.3834061,0.0751158) circle[radius=0.84pt]
;
\fill[hstOcean]
(-0.3618743,0.1382244) circle[radius=0.84pt]
(-0.3495596,0.0952847) circle[radius=0.84pt]
(-0.3285355,0.1198100) circle[radius=0.84pt]
(-0.3123177,0.1122562) circle[radius=0.84pt]
(-0.2889970,0.1152406) circle[radius=0.84pt]
(-0.2668268,0.1155057) circle[radius=0.84pt]
(-0.2444758,0.1162143) circle[radius=0.84pt]
(-0.2222186,0.1168992) circle[radius=0.84pt]
(-0.2000097,0.1176351) circle[radius=0.84pt]
(-0.2000000,0.9000000) circle[radius=0.84pt]
(-0.1964564,0.8523145) circle[radius=0.84pt]
(-0.1930783,0.8054245) circle[radius=0.84pt]
(-0.1898587,0.7592883) circle[radius=0.84pt]
(-0.1867900,0.7138643) circle[radius=0.84pt]
(-0.1838644,0.6691118) circle[radius=0.84pt]
(-0.1810733,0.6249902) circle[radius=0.84pt]
(-0.1784080,0.5814604) circle[radius=0.84pt]
(-0.1777892,0.1183832) circle[radius=0.84pt]
(-0.1758593,0.5384839) circle[radius=0.84pt]
(-0.1734180,0.4960235) circle[radius=0.84pt]
(-0.1710747,0.4540436) circle[radius=0.84pt]
(-0.1688201,0.4125096) circle[radius=0.84pt]
(-0.1666447,0.3713889) circle[radius=0.84pt]
(-0.1645396,0.3306503) circle[radius=0.84pt]
(-0.1624958,0.2902643) circle[radius=0.84pt]
(-0.1605046,0.2502030) circle[radius=0.84pt]
(-0.1585577,0.2104400) circle[radius=0.84pt]
(-0.1566471,0.1709506) circle[radius=0.84pt]
(-0.1549351,0.1316352) circle[radius=0.84pt]
(-0.1542956,0.1172036) circle[radius=0.84pt]
(-0.1352411,0.1094506) circle[radius=0.84pt]
(-0.1181707,0.1008910) circle[radius=0.84pt]
(-0.1010845,0.0921921) circle[radius=0.84pt]
(-0.0839659,0.0835061) circle[radius=0.84pt]
(-0.0668267,0.0748355) circle[radius=0.84pt]
(-0.0496683,0.0661803) circle[radius=0.84pt]
;
\fill[hstOcean]
(-0.0324921,0.0575410) circle[radius=0.84pt]
(-0.0152995,0.0489183) circle[radius=0.84pt]
(0.0019082,0.0403129) circle[radius=0.84pt]
(0.0191296,0.0317253) circle[radius=0.84pt]
(0.0363633,0.0231563) circle[radius=0.84pt]
(0.0536080,0.0146065) circle[radius=0.84pt]
(0.0708624,0.0060765) circle[radius=0.84pt]
(0.0881251,-0.0024331) circle[radius=0.84pt]
(0.1053943,-0.0109216) circle[radius=0.84pt]
(0.1226690,-0.0193968) circle[radius=0.84pt]
(0.1400701,-0.0278639) circle[radius=0.84pt]
(0.1572795,-0.0344791) circle[radius=0.84pt]
(0.1665178,-0.0447152) circle[radius=0.84pt]
(0.1782984,-0.0628007) circle[radius=0.84pt]
(0.1910778,-0.0810145) circle[radius=0.84pt]
(0.1911653,-0.0174158) circle[radius=0.84pt]
(0.2039529,-0.0992599) circle[radius=0.84pt]
(0.2168973,-0.1175383) circle[radius=0.84pt]
(0.2240834,0.0050964) circle[radius=0.84pt]
(0.2299101,-0.1358489) circle[radius=0.84pt]
(0.2429938,-0.1541923) circle[radius=0.84pt]
(0.2561305,-0.1725629) circle[radius=0.84pt]
(0.2572343,0.0277997) circle[radius=0.84pt]
(0.2694328,-0.1909842) circle[radius=0.84pt]
(0.2822025,-0.2093352) circle[radius=0.84pt]
(0.2906403,0.0507051) circle[radius=0.84pt]
(0.2990148,-0.2273579) circle[radius=0.84pt]
(0.2997807,-0.2440497) circle[radius=0.84pt]
(0.3031684,-0.2834785) circle[radius=0.84pt]
(0.3073630,-0.3241586) circle[radius=0.84pt]
(0.3117221,-0.3652741) circle[radius=0.84pt]
(0.3162630,-0.4068454) circle[radius=0.84pt]
(0.3210014,-0.4488910) circle[radius=0.84pt]
(0.3243246,0.0738240) circle[radius=0.84pt]
(0.3259542,-0.4914317) circle[radius=0.84pt]
(0.3311396,-0.5344896) circle[radius=0.84pt]
;
\fill[hstOcean]
(0.3349987,-0.2474457) circle[radius=0.84pt]
(0.3365764,-0.5780895) circle[radius=0.84pt]
(0.3422840,-0.6222579) circle[radius=0.84pt]
(0.3482824,-0.6670239) circle[radius=0.84pt]
(0.3545912,-0.7124187) circle[radius=0.84pt]
(0.3583113,0.0971688) circle[radius=0.84pt]
(0.3612299,-0.7584757) circle[radius=0.84pt]
(0.3682175,-0.8052305) circle[radius=0.84pt]
(0.3709410,-0.2638017) circle[radius=0.84pt]
(0.3755720,-0.8527206) circle[radius=0.84pt]
(0.3833104,-0.9009850) circle[radius=0.84pt]
(0.3914483,-0.9500643) circle[radius=0.84pt]
(0.3926256,0.1207518) circle[radius=0.84pt]
(0.4000000,-1.0000000) circle[radius=0.84pt]
(0.4072109,-0.2802624) circle[radius=0.84pt]
(0.4272940,0.1445864) circle[radius=0.84pt]
(0.4438085,-0.2968307) circle[radius=0.84pt]
(0.4623438,0.1686861) circle[radius=0.84pt]
(0.4807553,-0.3135302) circle[radius=0.84pt]
(0.4978038,0.1930650) circle[radius=0.84pt]
(0.5180759,-0.3303864) circle[radius=0.84pt]
(0.5337036,0.2177378) circle[radius=0.84pt]
(0.5557977,-0.3474270) circle[radius=0.84pt]
(0.5700739,0.2427194) circle[radius=0.84pt]
(0.5939511,-0.3646817) circle[radius=0.84pt]
(0.6069464,0.2680256) circle[radius=0.84pt]
(0.6325698,-0.3821815) circle[radius=0.84pt]
(0.6443534,0.2936722) circle[radius=0.84pt]
(0.6716900,-0.3999587) circle[radius=0.84pt]
(0.6823283,0.3196758) circle[radius=0.84pt]
(0.7113510,-0.4180462) circle[radius=0.84pt]
(0.7209048,0.3460533) circle[radius=0.84pt]
(0.7515943,-0.4364771) circle[radius=0.84pt]
(0.7601172,0.3728221) circle[radius=0.84pt]
(0.7924636,-0.4552841) circle[radius=0.84pt]
(0.8000000,0.4000000) circle[radius=0.84pt]
;
\fill[hstOcean]
(0.8340044,-0.4744993) circle[radius=0.84pt]
(0.8762633,-0.4941539) circle[radius=0.84pt]
(0.9192879,-0.5142774) circle[radius=0.84pt]
(0.9631261,-0.5348980) circle[radius=0.84pt]
(1.0078259,-0.5560423) circle[radius=0.84pt]
(1.0534349,-0.5777352) circle[radius=0.84pt]
(1.1000000,-0.6000000) circle[radius=0.84pt]
;
\draw[hstClay,line width=.96pt] (-1.1,-0.3) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-1.0,0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.2,0.9) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.4,-1.0) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.8,0.4) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (1.1,-0.6) circle[radius=2.66pt];
\end{tikzpicture}
\par\vspace{3.8mm}
\begin{tikzpicture}[x=2.43cm,y=2.43cm,inner sep=1pt]
\path[use as bounding box] (-1.565,-1.51) rectangle (1.39,1.56);
\node[anchor=west,font=\sffamily\bfseries\small,text=hstOcean] at (-1.33,1.416) {(c)};
\node[anchor=west,text=hstInk,font=\small] at (-.96,1.416) {$k=9$};
\node[anchor=east,text=hstInk,font=\small] at (1.25,1.416) {$n=270$};
\draw[hstSlate!65,line width=.4pt] (-1.29,1.22)--(-1.29,-1.29)--(1.25,-1.29);
\foreach \a in {-1,0,1}{
 \draw[hstSlate!65,line width=.38pt] (\a,-1.29)--(\a,-1.333)
 node[below=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
 \draw[hstSlate!65,line width=.38pt] (-1.29,\a)--(-1.333,\a)
 node[left=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
}
\fill[hstOcean]
(-1.0000000,-0.6000000) circle[radius=0.79pt]
(-0.9652976,-0.5751323) circle[radius=0.79pt]
(-0.9317168,-0.5507333) circle[radius=0.79pt]
(-0.9000000,-0.2000000) circle[radius=0.79pt]
(-0.8992266,-0.5267555) circle[radius=0.79pt]
(-0.8677927,-0.5031480) circle[radius=0.79pt]
(-0.8640977,-0.1960412) circle[radius=0.79pt]
(-0.8373758,-0.4798567) circle[radius=0.79pt]
(-0.8286952,-0.1920289) circle[radius=0.79pt]
(-0.8079307,-0.4568258) circle[radius=0.79pt]
(-0.8000000,0.2000000) circle[radius=0.79pt]
(-0.7937487,-0.1879323) circle[radius=0.79pt]
(-0.7794043,-0.4340000) circle[radius=0.79pt]
(-0.7677754,0.1855990) circle[radius=0.79pt]
(-0.7592177,-0.1837268) circle[radius=0.79pt]
(-0.7517357,-0.4113272) circle[radius=0.79pt]
(-0.7360083,0.1713784) circle[radius=0.79pt]
(-0.7250650,-0.1793939) circle[radius=0.79pt]
(-0.7248573,-0.3887621) circle[radius=0.79pt]
(-0.7046376,0.1573112) circle[radius=0.79pt]
(-0.6986975,-0.3662686) circle[radius=0.79pt]
(-0.6912565,-0.1749214) circle[radius=0.79pt]
(-0.6736074,0.1433706) circle[radius=0.79pt]
(-0.6731842,-0.3438209) circle[radius=0.79pt]
(-0.6577614,-0.1703028) circle[radius=0.79pt]
(-0.6482483,-0.3214027) circle[radius=0.79pt]
(-0.6428683,0.1295317) circle[radius=0.79pt]
(-0.6245520,-0.1655371) circle[radius=0.79pt]
(-0.6238263,-0.2990054) circle[radius=0.79pt]
(-0.6123780,0.1157718) circle[radius=0.79pt]
(-0.6000000,0.5000000) circle[radius=0.79pt]
(-0.5998617,-0.2766260) circle[radius=0.79pt]
(-0.5916040,-0.1606273) circle[radius=0.79pt]
(-0.5821012,0.1020715) circle[radius=0.79pt]
(-0.5777229,0.4696347) circle[radius=0.79pt]
(-0.5763052,-0.2542644) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.5588957,-0.1555799) circle[radius=0.79pt]
(-0.5561348,0.4395943) circle[radius=0.79pt]
(-0.5531138,-0.2319218) circle[radius=0.79pt]
(-0.5520091,0.0884147) circle[radius=0.79pt]
(-0.5352001,0.4098363) circle[radius=0.79pt]
(-0.5302506,-0.2095998) circle[radius=0.79pt]
(-0.5264074,-0.1504026) circle[radius=0.79pt]
(-0.5220793,0.0747885) circle[radius=0.79pt]
(-0.5148798,0.3803214) circle[radius=0.79pt]
(-0.5076804,-0.1872988) circle[radius=0.79pt]
(-0.4951326,0.3510153) circle[radius=0.79pt]
(-0.4940365,-0.1450937) circle[radius=0.79pt]
(-0.4922945,0.0611834) circle[radius=0.79pt]
(-0.4853608,-0.1649331) circle[radius=0.79pt]
(-0.4759155,0.3218884) circle[radius=0.79pt]
(-0.4660450,-0.1438441) circle[radius=0.79pt]
(-0.4626422,0.0475927) circle[radius=0.79pt]
(-0.4581189,-0.1374475) circle[radius=0.79pt]
(-0.4571856,0.2929167) circle[radius=0.79pt]
(-0.4403653,-0.1292167) circle[radius=0.79pt]
(-0.4389012,0.2640812) circle[radius=0.79pt]
(-0.4331135,0.0340123) circle[radius=0.79pt]
(-0.4266172,-0.1214821) circle[radius=0.79pt]
(-0.4210223,0.2353674) circle[radius=0.79pt]
(-0.4116045,-0.1136106) circle[radius=0.79pt]
(-0.4037025,0.0204401) circle[radius=0.79pt]
(-0.4035118,0.2067647) circle[radius=0.79pt]
(-0.3971127,-0.1057461) circle[radius=0.79pt]
(-0.3863349,0.1782652) circle[radius=0.79pt]
(-0.3824869,-0.0978788) circle[radius=0.79pt]
(-0.3744059,0.0068754) circle[radius=0.79pt]
(-0.3694603,0.1498636) circle[radius=0.79pt]
(-0.3679572,-0.0900003) circle[radius=0.79pt]
(-0.3534388,-0.0821198) circle[radius=0.79pt]
(-0.3528589,0.1215561) circle[radius=0.79pt]
(-0.3452225,-0.0066809) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.3389589,-0.0742339) circle[radius=0.79pt]
(-0.3365045,0.0933404) circle[radius=0.79pt]
(-0.3245048,-0.0663460) circle[radius=0.79pt]
(-0.3203729,0.0652149) circle[radius=0.79pt]
(-0.3161514,-0.0202294) circle[radius=0.79pt]
(-0.3100819,-0.0584597) circle[radius=0.79pt]
(-0.3044422,0.0371792) circle[radius=0.79pt]
(-0.2957162,-0.0505121) circle[radius=0.79pt]
(-0.2886894,0.0092326) circle[radius=0.79pt]
(-0.2871564,-0.0338389) circle[radius=0.79pt]
(-0.2804229,-0.0427095) circle[radius=0.79pt]
(-0.2730822,-0.0187271) circle[radius=0.79pt]
(-0.2672410,-0.0386454) circle[radius=0.79pt]
(-0.2576761,-0.0375650) circle[radius=0.79pt]
(-0.2480518,-0.0385589) circle[radius=0.79pt]
(-0.2380144,-0.0398494) circle[radius=0.79pt]
(-0.2278575,-0.0410782) circle[radius=0.79pt]
(-0.2177083,-0.0422839) circle[radius=0.79pt]
(-0.2075646,-0.0434924) circle[radius=0.79pt]
(-0.1974224,-0.0447052) circle[radius=0.79pt]
(-0.1872815,-0.0459219) circle[radius=0.79pt]
(-0.1771424,-0.0471424) circle[radius=0.79pt]
(-0.1670056,-0.0483669) circle[radius=0.79pt]
(-0.1568714,-0.0495957) circle[radius=0.79pt]
(-0.1467402,-0.0508288) circle[radius=0.79pt]
(-0.1366123,-0.0520665) circle[radius=0.79pt]
(-0.1264882,-0.0533088) circle[radius=0.79pt]
(-0.1163682,-0.0545560) circle[radius=0.79pt]
(-0.1062525,-0.0558082) circle[radius=0.79pt]
(-0.1000000,-0.8000000) circle[radius=0.79pt]
(-0.0971290,-0.7610598) circle[radius=0.79pt]
(-0.0961416,-0.0570656) circle[radius=0.79pt]
(-0.0942343,-0.7228782) circle[radius=0.79pt]
(-0.0913008,-0.6854152) circle[radius=0.79pt]
(-0.0883136,-0.6486295) circle[radius=0.79pt]
(-0.0860357,-0.0583282) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.0852587,-0.6124787) circle[radius=0.79pt]
(-0.0821236,-0.5769194) circle[radius=0.79pt]
(-0.0788977,-0.5419073) circle[radius=0.79pt]
(-0.0759353,-0.0595963) circle[radius=0.79pt]
(-0.0755733,-0.5073976) circle[radius=0.79pt]
(-0.0721455,-0.4733457) circle[radius=0.79pt]
(-0.0686128,-0.4397076) circle[radius=0.79pt]
(-0.0658406,-0.0608699) circle[radius=0.79pt]
(-0.0649767,-0.4064412) circle[radius=0.79pt]
(-0.0612418,-0.3735065) circle[radius=0.79pt]
(-0.0574152,-0.3408666) circle[radius=0.79pt]
(-0.0557528,-0.0621483) circle[radius=0.79pt]
(-0.0535055,-0.3084876) circle[radius=0.79pt]
(-0.0495228,-0.2763388) circle[radius=0.79pt]
(-0.0456785,-0.0634258) circle[radius=0.79pt]
(-0.0454775,-0.2443932) circle[radius=0.79pt]
(-0.0413799,-0.2126263) circle[radius=0.79pt]
(-0.0372400,-0.1810166) circle[radius=0.79pt]
(-0.0356647,-0.0646591) circle[radius=0.79pt]
(-0.0330672,-0.1495451) circle[radius=0.79pt]
(-0.0288695,-0.1181944) circle[radius=0.79pt]
(-0.0259570,-0.0655754) circle[radius=0.79pt]
(-0.0246543,-0.0869492) circle[radius=0.79pt]
(-0.0168550,-0.0653512) circle[radius=0.79pt]
(-0.0077333,-0.0639116) circle[radius=0.79pt]
(0.0016609,-0.0621718) circle[radius=0.79pt]
(0.0111332,-0.0604288) circle[radius=0.79pt]
(0.0206182,-0.0586985) circle[radius=0.79pt]
(0.0301066,-0.0569770) circle[radius=0.79pt]
(0.0395999,-0.0552649) circle[radius=0.79pt]
(0.0491057,-0.0535811) circle[radius=0.79pt]
(0.0585943,-0.0520504) circle[radius=0.79pt]
(0.0673014,-0.0509541) circle[radius=0.79pt]
(0.0744129,-0.0479695) circle[radius=0.79pt]
(0.0827977,-0.0432884) circle[radius=0.79pt]
(0.0833092,-0.0754549) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.0917281,-0.0386327) circle[radius=0.79pt]
(0.0984681,-0.1045234) circle[radius=0.79pt]
(0.1007423,-0.0340037) circle[radius=0.79pt]
(0.1097787,-0.0293817) circle[radius=0.79pt]
(0.1136627,-0.1337359) circle[radius=0.79pt]
(0.1188289,-0.0247637) circle[radius=0.79pt]
(0.1278919,-0.0201493) circle[radius=0.79pt]
(0.1288979,-0.1631019) circle[radius=0.79pt]
(0.1369683,-0.0155397) circle[radius=0.79pt]
(0.1441776,-0.1926316) circle[radius=0.79pt]
(0.1460527,-0.0109411) circle[radius=0.79pt]
(0.1551047,-0.0063374) circle[radius=0.79pt]
(0.1595053,-0.2223363) circle[radius=0.79pt]
(0.1641270,-0.0015102) circle[radius=0.79pt]
(0.1738325,0.0042356) circle[radius=0.79pt]
(0.1748838,-0.2522280) circle[radius=0.79pt]
(0.1822508,-0.0010936) circle[radius=0.79pt]
(0.1835847,0.0127482) circle[radius=0.79pt]
(0.1903155,-0.2823200) circle[radius=0.79pt]
(0.1921683,0.0214355) circle[radius=0.79pt]
(0.2007229,0.0300205) circle[radius=0.79pt]
(0.2058024,-0.3126268) circle[radius=0.79pt]
(0.2093020,0.0386041) circle[radius=0.79pt]
(0.2096257,-0.0152370) circle[radius=0.79pt]
(0.2179035,0.0471967) circle[radius=0.79pt]
(0.2213462,-0.3431646) circle[radius=0.79pt]
(0.2265264,0.0557968) circle[radius=0.79pt]
(0.2351568,0.0643990) circle[radius=0.79pt]
(0.2369487,-0.3739509) circle[radius=0.79pt]
(0.2370867,-0.0294656) circle[radius=0.79pt]
(0.2438309,0.0730498) circle[radius=0.79pt]
(0.2526120,-0.4050052) circle[radius=0.79pt]
(0.2526768,0.0817057) circle[radius=0.79pt]
(0.2607120,0.0897037) circle[radius=0.79pt]
(0.2646006,-0.0438075) circle[radius=0.79pt]
(0.2683390,-0.4363488) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.2690655,0.0994770) circle[radius=0.79pt]
(0.2738533,0.1151939) circle[radius=0.79pt]
(0.2809240,0.1458645) circle[radius=0.79pt]
(0.2841333,-0.4680053) circle[radius=0.79pt]
(0.2864554,0.1772075) circle[radius=0.79pt]
(0.2864680,0.0998127) circle[radius=0.79pt]
(0.2903269,0.1243348) circle[radius=0.79pt]
(0.2921083,0.2088241) circle[radius=0.79pt]
(0.2921797,-0.0582708) circle[radius=0.79pt]
(0.2979011,0.2406424) circle[radius=0.79pt]
(0.3000000,-0.5000000) circle[radius=0.79pt]
(0.3038519,0.2726715) circle[radius=0.79pt]
(0.3099832,0.3049230) circle[radius=0.79pt]
(0.3135543,0.1473306) circle[radius=0.79pt]
(0.3163201,0.3374104) circle[radius=0.79pt]
(0.3184426,0.1047859) circle[radius=0.79pt]
(0.3198381,-0.0728653) circle[radius=0.79pt]
(0.3228898,0.3701498) circle[radius=0.79pt]
(0.3297221,0.4031602) circle[radius=0.79pt]
(0.3368493,0.4364643) circle[radius=0.79pt]
(0.3374136,0.1703956) circle[radius=0.79pt]
(0.3443054,0.4700889) circle[radius=0.79pt]
(0.3475932,-0.0876026) circle[radius=0.79pt]
(0.3507573,0.1095067) circle[radius=0.79pt]
(0.3521261,0.5040657) circle[radius=0.79pt]
(0.3603474,0.5384314) circle[radius=0.79pt]
(0.3615006,0.1935496) circle[radius=0.79pt]
(0.3690051,0.5732287) circle[radius=0.79pt]
(0.3754652,-0.1024958) circle[radius=0.79pt]
(0.3781329,0.6085054) circle[radius=0.79pt]
(0.3832509,0.1142199) circle[radius=0.79pt]
(0.3858134,0.2167801) circle[radius=0.79pt]
(0.3877615,0.6443140) circle[radius=0.79pt]
(0.3979176,0.6807109) circle[radius=0.79pt]
(0.4034780,-0.1175592) circle[radius=0.79pt]
(0.4086232,0.7177544) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.4103591,0.2400803) circle[radius=0.79pt]
(0.4159205,0.1189403) circle[radius=0.79pt]
(0.4198958,0.7555038) circle[radius=0.79pt]
(0.4316592,-0.1328084) circle[radius=0.79pt]
(0.4317487,0.7940178) circle[radius=0.79pt]
(0.4351461,0.2634431) circle[radius=0.79pt]
(0.4441920,0.8333540) circle[radius=0.79pt]
(0.4487714,0.1236871) circle[radius=0.79pt]
(0.4572332,0.8735679) circle[radius=0.79pt]
(0.4600407,-0.1482596) circle[radius=0.79pt]
(0.4601848,0.2868617) circle[radius=0.79pt]
(0.4708782,0.9147129) circle[radius=0.79pt]
(0.4818103,0.1284822) circle[radius=0.79pt]
(0.4851322,0.9568404) circle[radius=0.79pt]
(0.4854882,0.3103301) circle[radius=0.79pt]
(0.4886585,-0.1639293) circle[radius=0.79pt]
(0.5000000,1.0000000) circle[radius=0.79pt]
(0.5110716,0.3338433) circle[radius=0.79pt]
(0.5150458,0.1333502) circle[radius=0.79pt]
(0.5175528,-0.1798337) circle[radius=0.79pt]
(0.5369538,0.3573987) circle[radius=0.79pt]
(0.5467677,-0.1959887) circle[radius=0.79pt]
(0.5484889,0.1383178) circle[radius=0.79pt]
(0.5631570,0.3809966) circle[radius=0.79pt]
(0.5763507,-0.2124092) circle[radius=0.79pt]
(0.5821538,0.1434139) circle[radius=0.79pt]
(0.5897068,0.4046417) circle[radius=0.79pt]
(0.6063522,-0.2291095) circle[radius=0.79pt]
(0.6160588,0.1486692) circle[radius=0.79pt]
(0.6166326,0.4283442) circle[radius=0.79pt]
(0.6368247,-0.2461028) circle[radius=0.79pt]
(0.6439666,0.4521206) circle[radius=0.79pt]
(0.6502274,0.1541157) circle[radius=0.79pt]
(0.6678221,-0.2634020) circle[radius=0.79pt]
(0.6717437,0.4759953) circle[radius=0.79pt]
(0.6846885,0.1597856) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.6993991,-0.2810196) circle[radius=0.79pt]
(0.7000000,0.5000000) circle[radius=0.79pt]
(0.7194776,0.1657099) circle[radius=0.79pt]
(0.7316103,-0.2989683) circle[radius=0.79pt]
(0.7546366,0.1719174) circle[radius=0.79pt]
(0.7645102,-0.3172614) circle[radius=0.79pt]
(0.7902135,0.1784331) circle[radius=0.79pt]
(0.7981522,-0.3359129) circle[radius=0.79pt]
(0.8262614,0.1852769) circle[radius=0.79pt]
(0.8325887,-0.3549374) circle[radius=0.79pt]
(0.8628373,0.1924630) circle[radius=0.79pt]
(0.8678707,-0.3743509) circle[radius=0.79pt]
(0.9000000,0.2000000) circle[radius=0.79pt]
(0.9040479,-0.3941702) circle[radius=0.79pt]
(0.9411684,-0.4144129) circle[radius=0.79pt]
(0.9792789,-0.4350978) circle[radius=0.79pt]
(1.0184250,-0.4562439) circle[radius=0.79pt]
(1.0586509,-0.4778712) circle[radius=0.79pt]
(1.1000000,-0.5000000) circle[radius=0.79pt]
;
\draw[hstClay,line width=.96pt] (-1.0,-0.6) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.9,-0.2) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.8,0.2) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.6,0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.1,-0.8) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.3,-0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.5,1.0) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.7,0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.9,0.2) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (1.1,-0.5) circle[radius=2.66pt];
\end{tikzpicture}%
\hspace{5.7mm}%
\begin{tikzpicture}[x=2.43cm,y=2.43cm,inner sep=1pt]
\path[use as bounding box] (-1.565,-1.51) rectangle (1.39,1.56);
\node[anchor=west,font=\sffamily\bfseries\small,text=hstOcean] at (-1.33,1.416) {(d)};
\node[anchor=west,text=hstInk,font=\small] at (-.96,1.416) {$k=10$};
\node[anchor=east,text=hstInk,font=\small] at (1.25,1.416) {$n=300$};
\draw[hstSlate!65,line width=.4pt] (-1.29,1.22)--(-1.29,-1.29)--(1.25,-1.29);
\foreach \a in {-1,0,1}{
 \draw[hstSlate!65,line width=.38pt] (\a,-1.29)--(\a,-1.333)
 node[below=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
 \draw[hstSlate!65,line width=.38pt] (-1.29,\a)--(-1.333,\a)
 node[left=1.1pt,text=hstSlate,font=\scriptsize] {$\a$};
}
\fill[hstOcean]
(-1.1000000,-0.3000000) circle[radius=0.79pt]
(-1.0630868,-0.2867939) circle[radius=0.79pt]
(-1.0273323,-0.2738514) circle[radius=0.79pt]
(-0.9927089,-0.2611588) circle[radius=0.79pt]
(-0.9591890,-0.2487031) circle[radius=0.79pt]
(-0.9267449,-0.2364728) circle[radius=0.79pt]
(-0.8953479,-0.2244578) circle[radius=0.79pt]
(-0.8649682,-0.2126507) circle[radius=0.79pt]
(-0.8355737,-0.2010480) circle[radius=0.79pt]
(-0.8071298,-0.1896514) circle[radius=0.79pt]
(-0.8000000,0.1000000) circle[radius=0.79pt]
(-0.7795978,-0.1784701) circle[radius=0.79pt]
(-0.7710515,0.0929137) circle[radius=0.79pt]
(-0.7529333,-0.1675230) circle[radius=0.79pt]
(-0.7426027,0.0860036) circle[radius=0.79pt]
(-0.7270836,-0.1568417) circle[radius=0.79pt]
(-0.7146181,0.0792595) circle[radius=0.79pt]
(-0.7019816,-0.1464717) circle[radius=0.79pt]
(-0.6870620,0.0726680) circle[radius=0.79pt]
(-0.6775376,-0.1364713) circle[radius=0.79pt]
(-0.6598983,0.0662123) circle[radius=0.79pt]
(-0.6536268,-0.1268991) circle[radius=0.79pt]
(-0.6330902,0.0598740) circle[radius=0.79pt]
(-0.6300851,-0.1177862) circle[radius=0.79pt]
(-0.6067346,-0.1091021) circle[radius=0.79pt]
(-0.6065997,0.0536337) circle[radius=0.79pt]
(-0.6000000,-0.2000000) circle[radius=0.79pt]
(-0.6000000,0.4000000) circle[radius=0.79pt]
(-0.5834351,-0.1007554) circle[radius=0.79pt]
(-0.5806284,-0.1776696) circle[radius=0.79pt]
(-0.5803880,0.0474729) circle[radius=0.79pt]
(-0.5791715,0.3793766) circle[radius=0.79pt]
(-0.5616329,-0.1554726) circle[radius=0.79pt]
(-0.5601095,-0.0926340) circle[radius=0.79pt]
(-0.5587234,0.3590822) circle[radius=0.79pt]
(-0.5544159,0.0413756) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.5430006,-0.1334023) circle[radius=0.79pt]
(-0.5386176,0.3390930) circle[radius=0.79pt]
(-0.5367287,-0.0846280) circle[radius=0.79pt]
(-0.5286440,0.0353294) circle[radius=0.79pt]
(-0.5247181,-0.1114499) circle[radius=0.79pt]
(-0.5188163,0.3193862) circle[radius=0.79pt]
(-0.5130834,-0.0766681) circle[radius=0.79pt]
(-0.5068137,-0.0895025) circle[radius=0.79pt]
(-0.5030345,0.0293268) circle[radius=0.79pt]
(-0.4992822,0.2999396) circle[radius=0.79pt]
(-0.4927396,-0.0704595) circle[radius=0.79pt]
(-0.4847227,-0.0657347) circle[radius=0.79pt]
(-0.4799795,0.2807322) circle[radius=0.79pt]
(-0.4775518,0.0233653) circle[radius=0.79pt]
(-0.4721506,-0.0565335) circle[radius=0.79pt]
(-0.4612472,-0.0494837) circle[radius=0.79pt]
(-0.4608742,0.2617434) circle[radius=0.79pt]
(-0.4521635,0.0174468) circle[radius=0.79pt]
(-0.4499424,-0.0414905) circle[radius=0.79pt]
(-0.4419345,0.2429533) circle[radius=0.79pt]
(-0.4387889,-0.0338692) circle[radius=0.79pt]
(-0.4276645,-0.0260631) circle[radius=0.79pt]
(-0.4268414,0.0115776) circle[radius=0.79pt]
(-0.4231310,0.2243429) circle[radius=0.79pt]
(-0.4165820,-0.0183009) circle[radius=0.79pt]
(-0.4055743,-0.0104573) circle[radius=0.79pt]
(-0.4044369,0.2058934) circle[radius=0.79pt]
(-0.4015761,0.0057457) circle[radius=0.79pt]
(-0.3941582,-0.0026993) circle[radius=0.79pt]
(-0.3858279,0.1875873) circle[radius=0.79pt]
(-0.3839546,0.0031188) circle[radius=0.79pt]
(-0.3758011,0.0069540) circle[radius=0.79pt]
(-0.3672818,0.1694073) circle[radius=0.79pt]
(-0.3668175,0.0098372) circle[radius=0.79pt]
(-0.3576917,0.0131297) circle[radius=0.79pt]
(-0.3487788,0.1513377) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.3486937,0.0164317) circle[radius=0.79pt]
(-0.3396945,0.0197212) circle[radius=0.79pt]
(-0.3307030,0.0230348) circle[radius=0.79pt]
(-0.3303007,0.1333636) circle[radius=0.79pt]
(-0.3217281,0.0263661) circle[radius=0.79pt]
(-0.3127678,0.0297137) circle[radius=0.79pt]
(-0.3118308,0.1154715) circle[radius=0.79pt]
(-0.3038226,0.0330783) circle[radius=0.79pt]
(-0.2948930,0.0364598) circle[radius=0.79pt]
(-0.2933537,0.0976491) circle[radius=0.79pt]
(-0.2859797,0.0398580) circle[radius=0.79pt]
(-0.2770837,0.0432741) circle[radius=0.79pt]
(-0.2748549,0.0798858) circle[radius=0.79pt]
(-0.2682005,0.0467179) circle[radius=0.79pt]
(-0.2592375,0.0501961) circle[radius=0.79pt]
(-0.2563247,0.0621759) circle[radius=0.79pt]
(-0.2500043,0.0531107) circle[radius=0.79pt]
(-0.2416516,0.0548318) circle[radius=0.79pt]
(-0.2339478,0.0558733) circle[radius=0.79pt]
(-0.2261857,0.0566211) circle[radius=0.79pt]
(-0.2183442,0.0573762) circle[radius=0.79pt]
(-0.2104985,0.0581636) circle[radius=0.79pt]
(-0.2026590,0.0589681) circle[radius=0.79pt]
(-0.2000000,-1.2000000) circle[radius=0.79pt]
(-0.2000000,0.5000000) circle[radius=0.79pt]
(-0.1962718,-1.1509071) circle[radius=0.79pt]
(-0.1948233,0.0597865) circle[radius=0.79pt]
(-0.1927522,0.4735931) circle[radius=0.79pt]
(-0.1926692,-1.1031014) circle[radius=0.79pt]
(-0.1891891,-1.0565401) circle[radius=0.79pt]
(-0.1869905,0.0606193) circle[radius=0.79pt]
(-0.1858282,-1.0111811) circle[radius=0.79pt]
(-0.1855159,0.4474614) circle[radius=0.79pt]
(-0.1825834,-0.9669831) circle[radius=0.79pt]
(-0.1794519,-0.9239053) circle[radius=0.79pt]
(-0.1791610,0.0614669) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.1782865,0.4215683) circle[radius=0.79pt]
(-0.1764310,-0.8819077) circle[radius=0.79pt]
(-0.1735179,-0.8409508) circle[radius=0.79pt]
(-0.1713348,0.0623293) circle[radius=0.79pt]
(-0.1710602,0.3958798) circle[radius=0.79pt]
(-0.1707104,-0.8009957) circle[radius=0.79pt]
(-0.1680061,-0.7620040) circle[radius=0.79pt]
(-0.1654032,-0.7239381) circle[radius=0.79pt]
(-0.1638345,0.3703653) circle[radius=0.79pt]
(-0.1635123,0.0632067) circle[radius=0.79pt]
(-0.1628998,-0.6867606) circle[radius=0.79pt]
(-0.1604944,-0.6504347) circle[radius=0.79pt]
(-0.1581857,-0.6149242) circle[radius=0.79pt]
(-0.1566076,0.3449975) circle[radius=0.79pt]
(-0.1559727,-0.5801933) circle[radius=0.79pt]
(-0.1556942,0.0640999) circle[radius=0.79pt]
(-0.1538544,-0.5462066) circle[radius=0.79pt]
(-0.1518301,-0.5129294) circle[radius=0.79pt]
(-0.1498992,-0.4803273) circle[radius=0.79pt]
(-0.1493780,0.3197517) circle[radius=0.79pt]
(-0.1480613,-0.4483668) circle[radius=0.79pt]
(-0.1478856,0.0650131) circle[radius=0.79pt]
(-0.1463157,-0.4170146) circle[radius=0.79pt]
(-0.1446619,-0.3862386) circle[radius=0.79pt]
(-0.1430991,-0.3560073) circle[radius=0.79pt]
(-0.1421446,0.2946062) circle[radius=0.79pt]
(-0.1416264,-0.3262899) circle[radius=0.79pt]
(-0.1402424,-0.2970572) circle[radius=0.79pt]
(-0.1401289,0.0659651) circle[radius=0.79pt]
(-0.1389457,-0.2682809) circle[radius=0.79pt]
(-0.1377343,-0.2399339) circle[radius=0.79pt]
(-0.1366060,-0.2119907) circle[radius=0.79pt]
(-0.1355583,-0.1844273) circle[radius=0.79pt]
(-0.1349066,0.2695414) circle[radius=0.79pt]
(-0.1345882,-0.1572214) circle[radius=0.79pt]
(-0.1336928,-0.1303521) circle[radius=0.79pt]
;
\fill[hstOcean]
(-0.1328687,-0.1038003) circle[radius=0.79pt]
(-0.1326747,0.0670284) circle[radius=0.79pt]
(-0.1321125,-0.0775486) circle[radius=0.79pt]
(-0.1314208,-0.0515809) circle[radius=0.79pt]
(-0.1307900,-0.0258831) circle[radius=0.79pt]
(-0.1302167,-0.0004421) circle[radius=0.79pt]
(-0.1296975,0.0247534) circle[radius=0.79pt]
(-0.1292292,0.0497136) circle[radius=0.79pt]
(-0.1276631,0.2445400) circle[radius=0.79pt]
(-0.1260655,0.0686145) circle[radius=0.79pt]
(-0.1204128,0.2195864) circle[radius=0.79pt]
(-0.1198237,0.0712024) circle[radius=0.79pt]
(-0.1133448,0.0741421) circle[radius=0.79pt]
(-0.1131546,0.1946666) circle[radius=0.79pt]
(-0.1067815,0.0770896) circle[radius=0.79pt]
(-0.1058870,0.1697678) circle[radius=0.79pt]
(-0.1002092,0.0800321) circle[radius=0.79pt]
(-0.0986081,0.1448781) circle[radius=0.79pt]
(-0.0936097,0.0829777) circle[radius=0.79pt]
(-0.0913157,0.1199868) circle[radius=0.79pt]
(-0.0868154,0.0859308) circle[radius=0.79pt]
(-0.0840156,0.0950854) circle[radius=0.79pt]
(-0.0792686,0.0884145) circle[radius=0.79pt]
(-0.0718155,0.0897672) circle[radius=0.79pt]
(-0.0646491,0.0909088) circle[radius=0.79pt]
(-0.0575363,0.0920265) circle[radius=0.79pt]
(-0.0504316,0.0931492) circle[radius=0.79pt]
(-0.0433286,0.0942859) circle[radius=0.79pt]
(-0.0362381,0.0954457) circle[radius=0.79pt]
(-0.0292284,0.0966137) circle[radius=0.79pt]
(-0.0224261,0.0975208) circle[radius=0.79pt]
(-0.0154735,0.0975774) circle[radius=0.79pt]
(-0.0143428,0.1144518) circle[radius=0.79pt]
(-0.0079048,0.0969265) circle[radius=0.79pt]
(-0.0077576,0.1391239) circle[radius=0.79pt]
(-0.0012471,0.1638000) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.0001217,0.0962431) circle[radius=0.79pt]
(0.0051872,0.1884914) circle[radius=0.79pt]
(0.0070646,0.0966262) circle[radius=0.79pt]
(0.0115454,0.2132078) circle[radius=0.79pt]
(0.0126891,0.0935151) circle[radius=0.79pt]
(0.0178272,0.2379603) circle[radius=0.79pt]
(0.0209971,0.0897204) circle[radius=0.79pt]
(0.0240325,0.2627612) circle[radius=0.79pt]
(0.0258969,0.1122639) circle[radius=0.79pt]
(0.0297272,0.0861246) circle[radius=0.79pt]
(0.0301614,0.2876249) circle[radius=0.79pt]
(0.0362144,0.3125679) circle[radius=0.79pt]
(0.0385333,0.0825250) circle[radius=0.79pt]
(0.0421931,0.3376094) circle[radius=0.79pt]
(0.0445718,0.1297423) circle[radius=0.79pt]
(0.0473680,0.0789292) circle[radius=0.79pt]
(0.0481009,0.3627717) circle[radius=0.79pt]
(0.0539429,0.3880805) circle[radius=0.79pt]
(0.0562286,0.0753424) circle[radius=0.79pt]
(0.0597275,0.4135650) circle[radius=0.79pt]
(0.0631877,0.1473470) circle[radius=0.79pt]
(0.0651153,0.0717656) circle[radius=0.79pt]
(0.0654659,0.4392579) circle[radius=0.79pt]
(0.0711735,0.4651955) circle[radius=0.79pt]
(0.0740280,0.0681988) circle[radius=0.79pt]
(0.0768689,0.4914169) circle[radius=0.79pt]
(0.0817514,0.1650839) circle[radius=0.79pt]
(0.0825741,0.5179638) circle[radius=0.79pt]
(0.0829667,0.0646422) circle[radius=0.79pt]
(0.0883137,0.5448798) circle[radius=0.79pt]
(0.0919312,0.0610959) circle[radius=0.79pt]
(0.0941135,0.5722099) circle[radius=0.79pt]
(0.1000000,0.6000000) circle[radius=0.79pt]
(0.1002705,0.1829599) circle[radius=0.79pt]
(0.1009213,0.0575599) circle[radius=0.79pt]
(0.1099368,0.0540345) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.1187531,0.2009833) circle[radius=0.79pt]
(0.1189776,0.0505197) circle[radius=0.79pt]
(0.1280434,0.0470156) circle[radius=0.79pt]
(0.1371340,0.0435224) circle[radius=0.79pt]
(0.1372076,0.2191636) circle[radius=0.79pt]
(0.1462492,0.0400401) circle[radius=0.79pt]
(0.1553886,0.0365687) circle[radius=0.79pt]
(0.1556432,0.2375119) circle[radius=0.79pt]
(0.1645521,0.0331084) circle[radius=0.79pt]
(0.1737393,0.0296593) circle[radius=0.79pt]
(0.1740695,0.2560408) circle[radius=0.79pt]
(0.1829501,0.0262214) circle[radius=0.79pt]
(0.1921841,0.0227944) circle[radius=0.79pt]
(0.1924972,0.2747651) circle[radius=0.79pt]
(0.2014388,0.0193784) circle[radius=0.79pt]
(0.2107179,0.0159792) circle[radius=0.79pt]
(0.2109376,0.2937013) circle[radius=0.79pt]
(0.2200385,0.0125807) circle[radius=0.79pt]
(0.2293083,0.0091499) circle[radius=0.79pt]
(0.2294037,0.3128684) circle[radius=0.79pt]
(0.2385406,0.0059607) circle[radius=0.79pt]
(0.2479099,0.3322878) circle[radius=0.79pt]
(0.2487601,0.0028801) circle[radius=0.79pt]
(0.2564014,-0.0037918) circle[radius=0.79pt]
(0.2633018,-0.0009849) circle[radius=0.79pt]
(0.2664728,0.3519835) circle[radius=0.79pt]
(0.2736598,-0.0254768) circle[radius=0.79pt]
(0.2782710,-0.0002832) circle[radius=0.79pt]
(0.2851115,0.3719819) circle[radius=0.79pt]
(0.2888570,-0.0031641) circle[radius=0.79pt]
(0.2907400,-0.0475256) circle[radius=0.79pt]
(0.3038482,0.3923113) circle[radius=0.79pt]
(0.3078345,0.0033507) circle[radius=0.79pt]
(0.3080873,-0.0697187) circle[radius=0.79pt]
(0.3117012,-0.0102246) circle[radius=0.79pt]
(0.3227083,0.4130020) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.3257169,-0.0920616) circle[radius=0.79pt]
(0.3345606,0.0096008) circle[radius=0.79pt]
(0.3364755,-0.0190412) circle[radius=0.79pt]
(0.3417205,0.4340849) circle[radius=0.79pt]
(0.3436444,-0.1145538) circle[radius=0.79pt]
(0.3609165,0.4555916) circle[radius=0.79pt]
(0.3611685,0.0159886) circle[radius=0.79pt]
(0.3614638,-0.0276751) circle[radius=0.79pt]
(0.3618865,-0.1371954) circle[radius=0.79pt]
(0.3803309,0.4775532) circle[radius=0.79pt]
(0.3804610,-0.1599870) circle[radius=0.79pt]
(0.3865803,-0.0362728) circle[radius=0.79pt]
(0.3879200,0.0224820) circle[radius=0.79pt]
(0.3993864,-0.1829298) circle[radius=0.79pt]
(0.4000000,0.5000000) circle[radius=0.79pt]
(0.4118289,-0.0448494) circle[radius=0.79pt]
(0.4148445,0.0290720) circle[radius=0.79pt]
(0.4186826,-0.2060258) circle[radius=0.79pt]
(0.4372141,-0.0534168) circle[radius=0.79pt]
(0.4383698,-0.2292775) circle[radius=0.79pt]
(0.4419685,0.0357558) circle[radius=0.79pt]
(0.4584698,-0.2526879) circle[radius=0.79pt]
(0.4627465,-0.0619890) circle[radius=0.79pt]
(0.4693199,0.0425322) circle[radius=0.79pt]
(0.4790052,-0.2762608) circle[radius=0.79pt]
(0.4884445,-0.0705815) circle[radius=0.79pt]
(0.4969278,0.0494009) circle[radius=0.79pt]
(0.5000000,-0.3000000) circle[radius=0.79pt]
(0.5143374,-0.0792107) circle[radius=0.79pt]
(0.5248223,0.0563623) circle[radius=0.79pt]
(0.5404674,-0.0878927) circle[radius=0.79pt]
(0.5530344,0.0634163) circle[radius=0.79pt]
(0.5668908,-0.0966426) circle[radius=0.79pt]
(0.5815954,0.0705623) circle[radius=0.79pt]
(0.5936781,-0.1054724) circle[radius=0.79pt]
(0.6105379,0.0777984) circle[radius=0.79pt]
;
\fill[hstOcean]
(0.6209117,-0.1143913) circle[radius=0.79pt]
(0.6398955,0.0851208) circle[radius=0.79pt]
(0.6486815,-0.1234063) circle[radius=0.79pt]
(0.6697036,0.0925238) circle[radius=0.79pt]
(0.6770799,-0.1325234) circle[radius=0.79pt]
(0.7000000,0.1000000) circle[radius=0.79pt]
(0.7061964,-0.1417493) circle[radius=0.79pt]
(0.7361139,-0.1510928) circle[radius=0.79pt]
(0.7669064,-0.1605649) circle[radius=0.79pt]
(0.7986387,-0.1701781) circle[radius=0.79pt]
(0.8313667,-0.1799459) circle[radius=0.79pt]
(0.8651395,-0.1898819) circle[radius=0.79pt]
(0.9000000,-0.2000000) circle[radius=0.79pt]
;
\draw[hstClay,line width=.96pt] (-1.1,-0.3) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.8,0.1) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.6,-0.2) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.6,0.4) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.2,-1.2) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (-0.2,0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.1,0.6) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.4,0.5) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.5,-0.3) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.7,0.1) circle[radius=2.66pt];
\draw[hstClay,line width=.96pt] (0.9,-0.2) circle[radius=2.66pt];
\end{tikzpicture}
\par\vspace{3.8mm}
{\small\sffamily\color{hstInk}
\tikz[baseline=-.48ex]\fill[hstOcean] (0,0) circle[radius=1.18pt];\enspace
Eigenvalues of $B_n$\hspace{9mm}
\tikz[baseline=-.48ex]\draw[hstClay,line width=.96pt] (0,0) circle[radius=2.66pt];\enspace
Zeros of $Q$}
\par\vspace{3mm}
{\footnotesize
\renewcommand{\arraystretch}{1.1}%
\begin{tabular}{@{}p{12mm}@{\hspace{4mm}}p{\dimexpr.975\linewidth-16mm\relax}@{}}
\toprule
\textsf{Panel} & \textsf{Values of $10\xi$ for $Q(\xi)=0$}\\
\midrule
\textsf{(a)} & $-9{-}4i,\; -1{+}6i,\; 2{-}11i,\; 8{+}8i$\\
\textsf{(b)} & $-11{-}3i,\; -10{+}5i,\; -2{+}9i,\; 4{-}10i,\; 8{+}4i,\; 11{-}6i$\\
\textsf{(c)} & $-10{-}6i,\; -9{-}2i,\; -8{+}2i,\; -6{+}5i,\; -1{-}8i,\; 3{-}5i,\; 5{+}10i,\; 7{+}5i,\; 9{+}2i,\; 11{-}5i$\\
\textsf{(d)} & $-11{-}3i,\; -8{+}i,\; -6{-}2i,\; -6{+}4i,\; -2{-}12i,\; -2{+}5i,\; 1{+}6i,\; 4{+}5i,\; 5{-}3i,\; 7{+}i,\; 9{-}2i$\\
\bottomrule
\end{tabular}}
\end{minipage}
\caption{Finite Van Vleck spectra for $\D=Q(z)\partial_z^k$ and $n=30k$.
Dots mark all $n+1$ computed eigenvalues of $B_n$. Open circles mark
the roots of the monic polynomial $Q$. The horizontal and vertical axes
show $\Re t$ and $\Im t$ on the same scale. Using complex ball arithmetic
in FLINT, we formed $\det(tI-B_n)$ at $2n+160$ bits of precision.
To check its zeros, we formed a second polynomial at $3n+240$ bits by
eliminating the coefficients of $S$ in the coordinates $w=z-c$,
$u=t-c$, where $c=(1-i)/16$. We plotted the midpoints of the eigenvalue enclosures,
rounding each coordinate to seven decimal places. No connecting curves are drawn.}
\label{fig:vv-spectra}
\end{figure}

\paragraph{Problem 3. Which periods give the jumps? What ensures uniqueness for quartics?}
The jump comes from differentiating an action difference when two
shortest rays exchange roles. For uniqueness we supplement the
exterior equation with a local test suggested by the zeros of the
polynomial solutions $S$. The auxiliary probability in the $z$-plane
may depend on the spectral parameter $t$.

\begin{definition}\label{admissible}
A compactly supported positive finite measure is \emph{admissible for $Q$}
if for each $t$ in its support outside $Z(Q)$ there exists a compactly
supported probability $\sigma_t$ in the $z$-plane satisfying
\begin{equation}\label{aux}
                C_{\sigma_t}(z)^k=(z-t)/Q(z)
                 \qquad\text{for planar a.e. }z .
\end{equation}
\end{definition}
This is a local test at a proposed support point. It imposes no choice
of cuts, global topology, density or limiting spectral process. The
equation arises from limits of eigenpolynomials as in \cite{HS}.

\begin{theorem}[Periods and uniqueness]\label{periodmain}
Assume the roots are noncollinear. Write $\omega=y\,dz$ on the
normalized curve $y^k=(z-t)/Q(z)$. Let $C_Q$ be the germ at infinity
of the limiting Cauchy transform. Then $C_Q=a\int_b\omega/(z-t)$ for
the outgoing lift $b$ specified in \eqref{band}, from the point over
$t$ to the end $zy\to1$. This germ extends to $\C\setminus T_Q$.
For each fixed $t$ in this domain, the integral is taken along the
lift of the unique shortest ray from $t$ in the $z$-plane.

On an oriented ordinary edge, where $Q(t)\ne0$ and exactly two rays
minimize, let $C_i,C_j$ denote the branches selected on the left
and right, respectively. Take the two outgoing chains $b_i,b_j$
with a common terminal tail as in Section~\ref{sec:band}.2.
For $\Pi=\int_{b_i-b_j}\omega$,
\[
   C_i-C_j=-\Pi',\qquad
   d\mu_Q=\frac{C_j-C_i}{2\pi i}\,dt
          =\frac{d\Im\Pi}{2\pi}.
\]
The limit $\mu_Q$ is the unique admissible measure whose
transform near infinity solves \eqref{pf} below. In order three this
is precisely the equation in \cite[(25)]{S}. The exterior germ and
the pointwise test \eqref{aux} recover the whole support.
\end{theorem}

For any quartic with noncollinear roots the Cauchy transform of
the planar Dirichlet law also solves \cite[(25)]{S} near infinity.
Figure~\ref{fig:hst-supports} illustrates why an additional condition
is needed. Proposition~\ref{prop:pf} fixes the exterior germ.
By Proposition~\ref{test} the support of every admissible candidate
is contained in $T_Q$.
Since this tree has area zero and connected complement, the germ then
determines the measure (Section~\ref{sec:finish}).

With the end arc taken counterclockwise from $i$ to $j$, $\Pi/(2\pi i)$
gives the limiting fraction of Stieltjes zeros in that sector
(Theorem~\ref{counts}). Its variation gives the Van Vleck mass.
On an ordinary edge $\Re\Pi=0$. Differentiation along the edge gives
$\Re(T\Pi')=0$, where $T$ is the unit tangent.
For a quartic with simple noncollinear roots, fix an ordinary open
edge. Proposition~\ref{rotation} shows that for all but countably many
rotations, the condition in \cite[(26)]{S} for integral cycles with
nonzero period germs can hold at only countably many points of the
rotated edge. Figure~\ref{fig:hst-rotation} illustrates the role of $T$.

\paragraph{Plan of the argument.}
The key to spectral selection is connectedness in the \emph{joint}
space of pairs $(Q,t)$ with $Q$ simple, $Q(t)\ne0$ and one shortest
ray (Corollary~\ref{connected}). Sections~\ref{sec:band}--\ref{sec:selection}
use this space to continue the exterior data before the topology of
$T_Q$ for a fixed $Q$ is known. To rule out spectral accumulation
at nonroots with a unique shortest ray, we need only the implication
from \eqref{aux} to a tie.
The converse follows after convergence in Section~\ref{det-selection}.

Section~\ref{root:section} counts the half-arcs at each root.
Section~\ref{sec:transfer} constructs the finite graph and reduces
the exclusion of cycles to an orientation test for a polygon of periods.
Sections~\ref{low:section} and~\ref{high:section} prove the required
orientation with the arithmetic checks in the appendix.
Section~\ref{sec:finish} assembles the argument, treats the collinear
case and recalls the classical order-two result of \cite[Theorem~2]{STT}.
\smallskip
\tableofcontents

\section{The band symbol as a relative period}\label{sec:band}

\subsection{Exchanging the two projections}
We revisit Shapiro's band argument \cite[Theorem~2]{S} to track the
branch and the endpoint. A related change of projection occurs in \cite[Section 12]{O}.
There a coordinate $s=(z-4)G_X(z)$ makes a spectral curve quadratic in
$z$, and the other projection describes the Jacobi bands. Here the
second projection instead produces a cyclic cover. The results of
\cite{O} are not hypotheses of the proof.

Put $P(w)=w^N Q(1/w)=\prod_j(1-\xi_jw)$ and
$b_\tau(w)=(1-\tau^kP(w))/w$. The action of $z-\D/\lambda_n$ on all
polynomials restricts to $B_n$ and so do its powers. Write $p_i=[z^i]p$
with $p_i=0$ for $i<0$, and $i_+=\max(i,0)$.
For $\deg p\le n$ and every integer $i$ the coefficient rule is
\[
 [z^i]B_np=\sum_{d=-k}^1 a_n((i-d)_+,d)p_{i-d},\qquad
 a_n(j,d)=\mathbf 1_{\{d=1\}}
 -\sum_{r=1}^k [z^{r+d}]Q_r\,\frac{j^{\underline r}}{\lambda_n}.
\]
For $i<0$ the falling factorial kills every term with $i-d\ge0$
and $r+d\ge0$. At the upper boundary the degree-$n+1$ terms cancel.

Dividing by $n^k$ gives $\lambda_n/n^k\to1$ and
$a_n(j,d)=[w^{-d}]b_{j/n}+O(n^{-1})$ for $0\le j\le n$, uniformly
on compact coefficient sets. Bounded bandwidth and bounded entries
give a uniform spectral bound. If $j/n\to\tau$, then
$(j+c)_+/n\to\tau$ for every fixed shift $c$. Thus for every fixed
$m$ and $d$, induction using the coefficient rule gives
$[z^{j+d}]B_n^m z^j\to[w^{-d}]b_\tau^m$, including the boundary
columns. For $d=0$ the error relative to $[w^0]b_{j/n}^m$ tends to
zero uniformly in $j$ by subsequence compactness. Taking normalized
traces, which count all eigenvalues with algebraic multiplicities,
and passing to Riemann sums gives
\begin{equation}\label{moments}
 M_m=\lim_n\int x^m\,d\mu_n(x)
      =\int_0^1\operatorname{CT}_w b_\tau(w)^m\,d\tau .
\end{equation}
In particular the normalized log determinants converge near infinity
to \[
        \log|t|-\Re\sum_{m\ge1}\frac{M_m}{m t^m}.
\]

For large $|t|$ the transform germ $C_Q=\sum_{m\ge0} M_m t^{-m-1}$
is the $\tau$-integral of the constant term of $(t-b_\tau)^{-1}$.
Indeed, on a fixed circle $|w|=r>0$ we have $|b_\tau(w)/t|\le1/2$
for all $0\le\tau\le1$ once $|t|$ is large. This geometric majorant
allows termwise integration both on the circle and in $\tau$.
Cauchy's formula extracts $[w^m](1-\tau^k P(w))^m$ from the
$m$th term after removing $t^{-m-1}$.

Choose a small circle about zero as the contour. Division by $w$
leaves just one simple pole inside, at the small solution $w_*$ of
$tw_*=1-\tau^kP(w_*)$. To see uniformity, put $v=\tau^k/t$ and
$u=(1-\tau^k)/t$. Since $P(0)=1$, the map
\[
 (v,w)\longmapsto \big(v,w+v(P(w)-1)\big)
\]
has identity derivative at $(0,0)$. Its local inverse at $(v,u)$
gives $w_*$ analytically. Take the circle inside the inverse chart
and then $|t|$ large enough for the solution to lie strictly inside
for every $|\tau^k|\le1$. The derivative $1+vP'(w_*)$ stays away
from zero. The residue is
\[
 \frac1{t+\tau^kP'(w_*)}=-\partial_t\log w_*
               =\partial_t\log\Psi,\qquad \Psi=(1-\tau^k)/w_* .
\]
At $\tau=1$ use the continuous value $1/(t+P'(0))$ of the residue.
Indeed $P(w)=1+wP_1(w)$ gives
$w_*=(1-\tau^k)/(t+\tau^kP_1(w_*))$ with $P_1$ bounded on the disk.
With $z=1/w_*$ and $y=\tau/z$,
the same curve is
\begin{equation}\label{cover}
 t=z-Q(z)y^k,\qquad \omega=y\,dz,\qquad \eta=\frac{y\,dz}{z-t}.
\end{equation}
At fixed $t$ along the lifted path,
\[
 (\partial_t\log\Psi)_\tau\,d\tau
 =\frac{(\partial_t z)_\tau}{z}\,d\tau
 =-\frac{(\partial_t\tau)_z}{z}\,dz=a\eta .
\]
The path runs from the point over $t$ to $\infty_1$ where $zy\to1$.
The residue is continuous on the closed parameter interval, so the
pullback is integrable at both ends. To straighten the path put
$g(w)=P(w)^a$ with $g(0)=1$ and $s=\tau g(w_*)$. Then $tw_*=1-s^k$.
Implicit differentiation gives
\[
 \frac{ds}{d\tau}=\frac{t\,g(w_*)}{t+\tau^kP'(w_*)},\qquad
 a\eta=\frac{ds}{t\,g((1-s^k)/t)} .
\]
In fact $(t+\tau^kP'(w_*))\,dw_*/d\tau=-k\tau^{k-1}P(w_*)$ and
$kg^{k-1}g'=P'$. The image of the path runs from $0$ to $1$ inside
$|s|<2$ for large $|t|$, since $w_*\to0$ uniformly. The last
differential is holomorphic on that entire disk. Using a primitive
there, replace the path by $[0,1]$ and set $u=1-s^k$. This gives
\begin{align}
 C_Q(t)&=a\int_b\eta
   =\frac at\int_0^1(1-u)^{a-1}\prod_j(1-u\xi_j/t)^{-a}\,du,
             \label{band}\\
 M_m&=\frac{m!}{(1+a)_m}[w^m]\prod_j(1-\xi_j w)^{-a}. \label{moment2}
\end{align}
All powers in the second integral are normalized at $u=0$.
The product and $P(u/t)^{-a}$ have the same $k$th power and agree
at zero, so they agree along the interval. For a finite coefficient
calculation of \eqref{moment2}, expand
$(1-\tau^k-\tau^k(P-1))^m$ in \eqref{moments}. The multiplier of
$[w^m](P-1)^j$ for $0\le j\le m$ is
\[
 \binom mj(-1)^j\!\int_0^1\tau^{kj}(1-\tau^k)^{m-j}\,d\tau
  = \binom mj(-1)^j a\,\mathrm B(a+j,m-j+1)
  = \frac{m!}{(1+a)_m}\binom{-a}j .
\]
Since $P-1$ has zero constant term, these terms suffice for $[w^m]P^{-a}$.
For comparison consider $Z=\sum_j W_j\xi_j$ with
$(W_j)\sim\operatorname{Dirichlet}(a,\ldots,a)$. We use the
successive beta construction to specify the law, retaining every
occurrence of a repeated root. Start with the last root. Given the
average $Z_n$ on the last $n$ roots, add the preceding root $\xi$ by
setting $Z_{n+1}=X\xi+(1-X)Z_n$ with
$X\sim\operatorname{Beta}(a,na)$ independent of $Z_n$.
At each step the support is the full convex hull of the roots used
so far, since the support of $X$ is $[0,1]$ and the map is continuous
on the product of the two compact supports.

The beta integral gives
$\mathbb E[X^i(1-X)^j]=(a)_i(na)_j/((n+1)a)_{i+j}$.
Expanding $Z_{n+1}^m$ therefore multiplies the formal series
$\sum_{m\ge0}(na)_m\mathbb E[Z_n^m]w^m/m!$ by
$(1-\xi w)^{-a}$ to give the corresponding series for $Z_{n+1}$.
The one-root series already has this form. After all $k+1$ roots
we have $(k+1)a=1+a$, giving exactly \eqref{moment2}.

\subsection{Transport, signs and the differential equation}
For $Q(t)\ne0$ take the smooth compact model of \eqref{cover}.
We puncture the points at infinity when integrating $\omega$. For a
chain $b$ as above define locally
\begin{equation}\label{action}
 A_b=\lim_{z_R\to\infty_1}
       \left(\int_b^{z_R}\omega-\log z_R\right),\quad
 H_b=-\Re A_b,\quad C_b=-\partial_t A_b=a\int_b\eta .
\end{equation}
A continuous choice of logarithm is understood along a terminal tail.
The remainder after subtracting $dz/z$ is $O(|z|^{-2})\,dz$ locally
uniformly. On a compact ordinary arc keep the projection fixed.
For \(s\) near \(t\) the lifted density is multiplied by
\((1-(s-t)/(z-t))^a\), a holomorphic function of \(s\) with a
uniformly bounded derivative there.

Near the moving endpoint fix a nearby ordinary point \(w\ne t\).
Take local analytic factors \(G(s)^k=w-s\) and \(F(z)^k=1/Q(z)\)
with \(G(t)F(w)\) the prescribed sheet at \(w\). Write
\[
 z=s+x^k(w-s),\qquad y=xG(s)F(z),\qquad 0\le x\le1 .
\]
The pullbacks of \(\omega\) and \(a\eta\) are respectively
\(kx^k(w-s)G(s)F(z)\,dx\) and \(G(s)F(z)\,dx\).
Direct differentiation gives
\[
 \partial_s\big(kx^k(w-s)G(s)F(z)\big)+G(s)F(z)
 =\partial_x\big(x(1-x^k)G(s)F(z)\big).
\]
The endpoint terms vanish. The integrands and their parameter
derivatives are continuous on a small closed parameter disk times
the unit interval. This proves holomorphy and the stated derivative.
The local analytic factors also vary holomorphically with the
labelled roots as long as the path stays clear of them.
For the terminal part take \(z=1/(xw)\) with \(w\ne0\) small
and \(x\) decreasing from one to zero. Set
\(p_s(u)=(1-su)^a/P(u)^a\), normalized to one at zero, so \(zy=p_s(xw)\).
With \(\log z=-\log x-\log w\), this part of the action equals
\[
 \log w+\int_0^1\frac{p_s(xw)-1}{x}\,dx.
\]
The quotient has a continuous extension at zero. Its \(s\)-derivative
\(-awp_s(xw)/(1-sxw)\) is uniformly bounded for \(s\) near \(t\)
on the entire interval. It integrates to \(-a\int\eta\) with the
indicated orientation.

Choose common tails for differences. Changing a winding at the chosen
end adds an integral multiple of $2\pi i$ to the action. For
$\gamma=b_i-b_j$,
\begin{equation}\label{perioddiff}
 H_i-H_j=-\Re\Pi_\gamma,\quad C_i-C_j=-\partial_t\Pi_\gamma
 =a\int_\gamma\eta,\qquad \Pi_\gamma=\int_\gamma\omega .
\end{equation}
In particular transport around a loop $\ell$ changes $C_b$ by
$a\int_{M_\ell b-b}\eta$, using transport of the lifted chain. This
describes monodromy separately from switching the selected branch.

Assuming their Conjecture~3, Shapiro and Tater asked whether the
limiting Cauchy transform satisfies a linear ODE with universal
constants \cite[\S4, Problem~1]{ST}. Shapiro derived the operator
$\mathcal L_k$ for closed periods \cite[Proposition~3]{S}.

\begin{proposition}\label{prop:pf}
For $k\ge 2$ put $\alpha=1-a$. Each germ $C_b$ in \eqref{action} satisfies
\begin{equation}\label{pf}
 \mathcal L_k C_b=-\frac1{k-1},\qquad
 \mathcal L_k=\sum_{j=0}^k
 \frac{k+1-j}{j!(\alpha)_{k-j}} Q^{(j)}(t)\partial_t^{k-j}.
\end{equation}
There is at most one single-valued solution on a punctured neighborhood
of infinity.
\end{proposition}
\begin{proof}
Write $u=z-t$ and $f=y/u$. On any ordinary chart of the cover,
differentiation of $Q(z)y^k=u$ at fixed $z$ gives
$\partial_t y=-ay/u$. Hence $\partial_t f=\alpha f/u$ and induction
gives $\partial_t^r f=(\alpha)_r f/u^r$. Substitution and Taylor
expansion of $Q$ at $t$ yield
\[
 \mathcal L_k f=\frac{f}{u^k}
 \sum_{j=0}^k (k+1-j)\frac{Q^{(j)}(t)}{j!}u^j
 =\frac{f}{u^k}\big((k+1)Q(z)-uQ'(z)\big).
\]
The coefficient of $u^{k+1}$ cancels. At fixed $t$, the cover equation
instead gives $kQ(z)\partial_z y=Q(z)y/u-Q'(z)y$. Since
$\alpha(k+1)=k-a$, we obtain
\[
 \partial_z\big[Q(z)y/u^k\big]=-\alpha\,\mathcal L_k f .
\]
This is the differential identity underlying \cite[(19)]{S}. To handle
the moving endpoint put $\zeta=e^{2\pi i/k}$ and $D(y)=\zeta y$ over
the identity in $z$. Integrate along $\Gamma=b-D_*b$, traversing the
second path backwards first. Then
$\int_\Gamma\eta=(1-\zeta)\int_b\eta$.
The form $\eta$ is regular over $t$ in the coordinate $(z-t)^{1/k}$.
Deform the middle of $\Gamma$ off that point and then keep the projected
path fixed for nearby $t$. It still represents the transported chain,
as can be checked directly at the initial joint \(w\).
Choose a square root \(v\) of \(\zeta\), and use the loop
\[
 U=(x+(1-x)v)^2 G(t),\qquad z=t+U^k,\qquad 0\le x\le1 .
\]
It returns to \(w\) and avoids \(t\), because the chord
from \(v\) to \(1\) avoids zero. For a nearby parameter \(s\),
\(U_s=U(1-(s-t)/(z-t))^a\) has \(U_s^k=z-s\).
Its endpoints are \(\zeta G(s),G(s)\) by continuation of the
local root. Choose \(w\) close enough to \(t\), then shrink the
parameter disk, so the whole lift lies in a disk on which
\(F(s+u^k)\,du\) has a primitive \(P_s\) vanishing at zero.
On the lift this differential is \(a\eta\).
Since \(P_s(\zeta u)=\zeta P_s(u)\), the loop contributes
\((1-\zeta)P_s(G(s))\), precisely the difference of the two
initial integrals of \(a\eta\). The transported sheets at the
ordinary joints agree by uniqueness of a local root.

Here is the domination needed to differentiate
this integral. At a base parameter $t$ write $U=1/(z-t)$ and let
$B\,dx$ denote $\eta$ along the fixed projection $z=z(x)$. The gap
reciprocal $U$ is bounded, since it tends to zero at both ends.
The density $B$ is integrable, since $\eta=O(|z|^{-2})\,dz$ on
the terminal rays. At parameter $s$ near $t$ the transported lift
multiplies $y$ by $(1-(s-t)U)^a$. Thus the $n$th derivative of the
density at $s$ is
\[
 (\alpha)_n U^n(1-(s-t)U)^{-\alpha-n} B .
\]
For $|s-t|\sup|U|\le1/2$ this is bounded by a constant times $|B|$,
for each $n$. All derivatives may therefore pass under the integral.
The bracket has values $\zeta$ and $1$ at the initial and final ends.
Division by $1-\zeta$ and multiplication by $a$ give \eqref{pf}.

For the exterior germ \eqref{band} one can make this detour
explicit. Choose $|v|=1$ with $v^2=\zeta$. In the radial coordinate
of Section~\ref{sec:band} take
\[
 r=(x+(1-x)v)^2,\quad w=(1-r^k)/t,\quad
 z=1/w,\quad y=rw/g(w),\qquad 0<x<1.
\]
Here $0<|r|<1$, since $v\ne\pm1$. Thus $z$ avoids $t$ and the two
ends have $zy\to\zeta,1$, respectively. The pullback of $a\eta$ is
$dr/(t\,g(w))$, integrable up to the two ends. Holding $z$ fixed at
a nearby parameter $s$ replaces $r$ by
$r_s=r(1-(s-t)w/r^k)^a$, with the same endpoints. Since
$w/r^k=1/(z-t)$ is bounded, $|r_s|<2$ uniformly for small $|s-t|$.
We have $w=(1-r_s^k)/s$. The primitive of
$dr_s/(s\,g((1-r_s^k)/s))$ therefore gives the same integral as
the two straight radii from $\zeta$ through $0$ to $1$. The first
radius contributes $-\zeta$ times the integral on the second.
This identifies the normalized transported integral with $C_Q(s)$
throughout a neighborhood of $t$.

For uniqueness, let $g$ be a single-valued solution of the homogeneous
equation near infinity. Put $v_r=t^r g^{(r)}$ for $0\le r\le k$.
In $t^{-1}\mathcal L_k g$ the coefficient of $v_r$ is analytic in
$1/t$ and tends to $N\binom kr/(\alpha)_r$ as $t\to\infty$, by
monicity. The coefficient of $v_k$ stays away from zero. Thus for
$v=(v_0,\ldots,v_{k-1})$ we have $|v_k|\le L\|v\|_\infty$ outside
a fixed circle, for some $L\ge1$. Since $t v_r'=r v_r+v_{r+1}$ for
$r<k$, on every ray $t=w e^s$ starting on that circle we have
\[
 \left\|\frac{d}{ds}v(w e^s)\right\|_\infty
 \le(k+L)\|v(w e^s)\|_\infty,\qquad s\ge0.
\]
Gronwall's inequality bounds $\|v(w e^s)\|_\infty$ by
$\|v(w)\|_\infty e^{(k+L)s}$. The initial circle is compact,
so $g=O(|t|^n)$ uniformly for any integer $n>k+L$.
Hence $g$ is meromorphic at infinity. If its leading Laurent term is
$c\,t^{-m}$ with $c\ne0$ and $m\in\mathbb Z$, the coefficient of
$c\,t^{-m}$ in $t^{-1}\mathcal L_k g$ must vanish. It equals
\[
 N\sum_{r=0}^k(-1)^r\binom kr\frac{(m)_r}{(\alpha)_r}
       =N\frac{(\alpha-m)_k}{(\alpha)_k}
\]
by the terminating Vandermonde identity. Its roots $\alpha,\ldots,
\alpha+k-1$ are nonintegral. Thus $g=0$, even though the roots have
integral differences. Applying this to the difference of two solutions
proves uniqueness. Equivalently the local monodromy of the homogeneous
equation has no nonzero fixed vector.
\end{proof}
In particular $k=3$ gives
\begin{equation}\label{quartic}
 81QC'''+162Q'C''+90Q''C'+10Q'''C+30=0 .
\end{equation}
The inhomogeneous constant records the two ends of the lifted path.
Closed period differences satisfy the homogeneous equation.
\section{Shortest rays and separation of action derivatives}\label{sec:rays}

\subsection{Local branches of the distance}
Suppose $Q(t)\ne0$ and all multiplicities are less than $k$.
On the exterior sheet a primitive $F_t(z)=\log z+O(1/z)$ of $\omega$
has single-valued exponential, a coordinate near infinity. The end is
therefore a Euclidean half-cylinder in $F_t=h_t+i\theta$. The distance
in \eqref{distance} increases by precisely the increment in $L$ by
the unit gradient bound after the last crossing of the lower level
and perpendicular extension of a minimizer. A high truncation is
compact. Integration of a local power times a unit gives cone angles
$2\pi(1+a)$ at $t$ and $2\pi(1-ma)$ at a root of multiplicity $m$.

A shortest path exists and is simple. It misses all positive-curvature
tips, since a geodesic through a tip would need angles at least $\pi$
on both sides. It meets the terminal circle normally. Two distinct
shortest rays from $t$ cannot meet again. Splicing would either give
a corner on a shortest path or force identical continuations. Their
cyclic order at the end thus agrees with that at departure.
Transport the end sheet back along a ray. In metric arclength \(s\)
it satisfies \(\omega(\dot z)=1\), hence \(y=1/\dot z\).
One can evaluate the action using the three pieces in
\S\ref{sec:band}. Cut the ray at times \(0<r<R\) near the two ends.
In the initial disk write \(u=y/F(z)\), so \(u^k=z-t\). The primitive
of \(ku^kF(t+u^k)\,du\) vanishing at zero increases at unit rate
on the ray. Thus the initial substitute arc has integral \(r\).
The middle portion contributes \(R-r\), and the real part of the
terminal action is \(-h_t(z(R))\) by the change of variable \(x=1/v\)
in the radial integral. This gives \(-\Re A=H_Q(t)\).
The same calculation for \(a\eta\), whose primitive in the initial
chart has derivative \(F(t+u^k)\), gives
\[
 C_i=a\int_0^\infty\frac{ds}{z_i(s)-t}.
\]
Indeed the terminal primitive has derivative
\(-a p_t(v)/(1-tv)\) in \(v=1/z\), and vanishes at \(v=0\).
The integral is absolutely convergent since
\(|z_i(s)-t|\asymp s^{k/(k+1)}\) at departure and
\(|z_i(s)|\asymp e^s\) at infinity.
The possible initial Euclidean directions
$d$ and the cone angle $\beta$ between consecutive rays obey
\begin{equation}\label{gaps}
 d^N=Q(t)/|Q(t)|,\qquad \beta=2\pi m/k ,
\end{equation}
where $m$ counts the roots in that sector with multiplicity. The
first equality follows by taking the $k$-th power at departure. For
the second, lift \(\arg(\gamma(s)-t)\) continuously and denote
its limiting angles by \(a_i,b_i\) on ray \(i\). The tangent
angle admits a lift with the same end values. Indeed lift the
argument of \((\gamma(s)-\gamma(r))/(s-r)\) on \(s>0,\ r\ge0\),
using \(\gamma'(s)\) on the diagonal. Its values at \(r=s\) and
\(r=0\) differ by an angle tending to zero at each end. Near
departure all chords for \(0\le r\le s\) have positive projection
on the initial direction. For large \(s\), use the positive
terminal projection of the tangent for large \(r\), and the
escape of \(\gamma(s)\) for bounded \(r\). This prevents an
extra turn, and the two limiting directions agree. Thus
\((\gamma-t)(\gamma')^k=Q(\gamma)\) yields
\[
 \sum_\ell\Delta_i(\xi_\ell)=N(b_i-a_i),\qquad
 \Delta_i(w)=\Delta\arg(\gamma_i-w).
\]

For successive rays \(j,i\), choose \(0<a_i-a_j<2\pi\).
Then \(0<b_i-b_j<2\pi\) as well. To see this, lift the
argument of \(\gamma_i(s)-\gamma_j(r)\) for nonnegative
\(s,r\) with \(s+r>0\). Compare its endpoint changes on
\((R,0)\to(R,R)\to(0,R)\) for small and large \(R\).
At either extreme the difference vector has positive projection
on the difference of the two limiting unit directions, uniformly
along these sides. Its angle change is therefore between
\(-\pi\) and \(\pi\). At departure the change tends to
\(\pi-(a_i-a_j)\), so at infinity it tends to
\(\pi-(b_i-b_j)\) with the same choice of lifts. This also
preserves cyclic order.

For \(w\) off the rays, \(\Delta_i(w)-\Delta_j(w)\) is constant
on each complementary component. Its value is \(b_i-b_j-2\pi\)
in the sector from \(j\) to \(i\), and \(b_i-b_j\) elsewhere.
To see this directly, each complementary component has a boundary
point on a ray away from \(t\), since the punctured plane is
connected. Incidence with the component is closed along the open
ray, and open by the local two-sided chart. It therefore persists
out to infinity. In the end coordinate the rays are radial.
Evaluate the difference for a distant point in the corresponding
angular gap. The initial compact parts contribute \(o(1)\).
On a radial tail the change of argument is the angle from the
inward direction of the distant point to the terminal direction,
taken between \(-\pi\) and \(\pi\). In this limit one may use
the end coordinate in place of \(z\), since the coordinate is
asymptotic to \(z\) and the chosen direction is separated from
the rays. The two angles differ by the stated amount. The
exterior points in a single gap are connected, so this value
also identifies the sector.
Subtracting the two sums gives \(N(a_i-a_j)=2\pi m\).
The cone angle is \(N(a_i-a_j)/k\), proving the second equality.
In particular every sector contains a root. A direction determines its ray by the cone chart and ordinary
geodesic uniqueness, so their number is at most $N$.

Figure~\ref{fig:hst-rays} shows how the larger of two local heights
gives $H_Q$. The two panels distinguish the variable $z$ along a ray
from the parameter $t$ that determines the metric.

\begin{lemma}\label{localmax}
If the minimizing rays are $b_1,\ldots,b_d$ at a parameter, then in a
neighborhood in $t$ and the labelled roots,
\[
                 H_Q(t)=\max_{1\le i\le d}H_i(t),\qquad
                 H_i=-\Re A_{b_i}.
\]
The branches in this formula are holomorphic actions continued from
the base point. A continuing ray minimizes exactly when its branch
attains the maximum. Splitting a multiple root is allowed.
\end{lemma}

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (2.78,2.22) {Two shortest rays at $t_0$};
  \fill[hstOcean!6] (3.62,-1.42) rectangle (5.85,1.42);
  \draw[hst guide] (3.62,-1.42)--(3.62,1.42);
  \draw[hst fine] (5.0,-1.42)--(5.0,1.42);
  \node[above] at (5.0,1.42) {$h_{t_0}=L$};
  \node[hst note] at (4.35,0) {end};
  \draw[hst main,->] (0,0) .. controls (1.14,-1.30) and (2.31,-.86) ..
    (3.62,-.86)--(5.80,-.86);
  \draw[hst alt,->] (0,0) .. controls (1.14,1.30) and (2.31,.86) ..
    (3.62,.86)--(5.80,.86);
  \node[hst dot] at (0,0) {};
  \node[left=3pt] at (0,0) {$t_0$};
  \node[text=hstOcean] at (1.76,-1.25) {$b_i$};
  \node[text=hstClay] at (1.76,1.25) {$b_j$};
  \foreach \s in {1,-1}{
    \node[hst dot] at (5,\s*.86) {};
    \draw[hst fine] (4.78,\s*.86)--(4.78,\s*.64)--(5,\s*.64);
  }
  \node at (2.78,-1.94) {$\dist_{ds_{t_0}}(t_0,\{h_{t_0}=L\})=L-H_Q(t_0)$};
  \begin{scope}[xshift=10.35cm]
    \node[hst head] at (0,2.22) {Across the tie};
    \draw[hst fine,->] (-2.66,-1.23)--(2.68,-1.23);
    \draw[hst guide] (0,-1.23)--(0,.21);
    \draw[hst alt,dashed,line width=.85pt] (-2.42,-.86)--(0,.21);
    \draw[hst main,dashed,line width=.85pt] (0,.21)--(2.42,-.86);
    \draw[hst main,line width=1.65pt] (-2.42,1.28)--(0,.21);
    \draw[hst alt,line width=1.65pt] (0,.21)--(2.42,1.28);
    \node[text=hstOcean,above] at (-2.15,1.25) {$H_i$};
    \node[text=hstClay,above] at (2.15,1.25) {$H_j$};
    \node[hst dot] at (0,.21) {};
    \node[below] at (0,-1.23) {$t_0$};
    \node at (0,-1.94) {$H_Q=\max(H_i,H_j)$};
  \end{scope}
\end{tikzpicture}
\caption{An ordinary tie, schematically. Left, the rays in the $z$-plane
meet a high level normally at distinct points. Right, a transverse
slice in the $t$-plane. As $t$ varies, so does the metric. The shorter
continuation gives the higher branch. In the right panel the solid portions trace $H_Q$.}
\label{fig:hst-rays}
\end{figure}

\begin{proof}
Start on a small circle about $t$ using the cone coordinate with the
chosen label in \eqref{gaps}. Continue $dz/ds=1/y$ in a regular tube
up to and just beyond the terminal level. For small perturbations the
crossing remains transverse on the normalized sheet. The length is
$L+\Re A_i$, and the terminal angle is $-\Im A_i\bmod 2\pi$.

Here is how the continuation fixes an integral relative class
throughout a neighborhood. Take a sequence of samples along the
base ray at fixed positive times, ending at a large time \(R\).
Continue the first by keeping its cone coordinate \(U\) fixed.
With \(\kappa=1+a\), normalize \(U\) at the current mark \(s\) by \(U(s)=0\) and
\(\kappa^k U U_z^k=y^k\). On the chosen lift,
\[
 D=\frac{U y}{\kappa U_z},\qquad D^k=U^{k+1},\qquad d_zD=y\,dz .
\]
The last identity follows by differentiating the preceding one
off the tip, and \(D\) tends to zero at the tip. Its value at the
first sample stays fixed since it is continuous with fixed nonzero
\(k\)-th power. In each subsequent regular chart, continue the next
sample by fixing its flat displacement from the previous one.
The implicit function theorem applies at every sample. The
primitive differences telescope, since at an intermediate sample
the two primitives have the same derivative on the same sheet.
This compares the continued samples with the transport in
Section~\ref{sec:band} while keeping the interior of the
base path fixed.

For clarity, let \(g\) denote the last continued sample,
\(z_0\) its base value, and \(p_s\) the end factor of the
differential for the new mark \(s\). Put
\[
 P_s(w)=\int_0^w (p_s(u)-1)\,\frac{du}{u},\qquad
 V_s(z)=\log(z/z_0)-P_s(1/z).
\]
The integral to \(z_0\) is \(R-V_s(g)+V_s(z_0)\). Adding the
regularized tail \(\log(1/z_0)+P_s(1/z_0)\) gives
\[
 \exp(-A_i)=e^{-R} g\exp(-P_s(1/g)).
\]
This is the terminal coefficient of the continued ray.
The two logarithms therefore differ by a single constant
in \(2\pi i\mathbb Z\) on a connected neighborhood.
In particular \(-\partial_s A_i\) is given by a single transported
relative integral even where this branch ceases to minimize.

To see that the list is exhaustive, identify the moving tip by
translation locally and the high level by the end coordinate, using
smooth interpolations converging in $C^1$ to the identity. Off small
disks about the limiting roots the length ratios tend uniformly to
one. A cluster of $m<k$ roots inside a disk of radius $r$ separated
from the other marks has intrinsic diameter $O(r^{1-ma})$ uniformly.
On a chord bound the product of inverse powers by the arithmetic
mean of $|z-\xi_j|^{-ma}$ over the cluster and integrate.
For comparison of distances one may replace the part between first
and last visits to each disk by a chord in the comparison metric.
Doing this successively in disjoint disks costs at most the sum of
the diameter bounds. This proves uniform convergence of distances
on a high truncation by first fixing the disks and then shrinking
them. Proportionally parametrized minimizers thus have uniformly
convergent subsequences with minimizing limit. The limit misses
the roots, and the separated labels in the cone chart force the
sequence eventually to be one of the listed continuations. The
length comparison proves the formula.
\end{proof}

\begin{lemma}\label{outer}
Suppose the roots are bounded and each has multiplicity less than $k$.
For $|t|$ sufficiently large there is a unique shortest ray and it
has the outgoing class in \eqref{band}.
Here $H_Q(t)=\log |t|+c_k+O(|t|^{-1})$ uniformly for such roots.
\end{lemma}
\begin{proof}
Write $\gamma$ for a unit-speed shortest ray from $t$. First
$|\gamma|\ge|t|$ for large $|t|$. Indeed at positive time put
$v=\gamma/\gamma'$. Differentiating the straight-line equation gives
\[
 v'=1+a\left(\frac{\gamma}{\gamma-t}
                   -\frac{\gamma Q'(\gamma)}{Q(\gamma)}\right),
 \qquad (|\gamma|^2)'=2|\gamma'|^2\Re v.
\]
For $R<|\gamma|<|t|$ the real part of the first fraction is less
than $1/2$, while the second is uniformly close to $k+1$ if $R$ is
large. Thus $\Re v'<0$ throughout this region and there can be no
local minimum of $|\gamma|$ there. Reaching $|\gamma|\le R$ would
force a crossing of $R\le|z|\le R+1$ at cost at least $c|t|^a$
before returning to the circle $|z|=|t|$. But any return point on
that circle can be joined to $t$ at bounded cost by two chords via
one of $\pm it$. Choose the sign so the intermediate radius makes
an angle at most $\pi/2$ with the final radius. Both chords then
stay outside $|z|<|t|/2$, where the density on the chords is
$O(|t|^{-1})$. This contradicts minimality and proves the claim.

Set
\[
 F(z)=\prod_j(1-\xi_j/z)^{-a},\qquad
 p(w)=(1-w)^a\prod_j(1-w\xi_j/t)^{-a}.
\]
On $|w+1|<2$ take the powers normalized at $w=0$. For $s>0$ the
point $w=t/\gamma(s)$ lies there, since $|w|\le1$ and $w\ne1$.
The continuous quantity $p(t/\gamma)\gamma'/\gamma$ has $k$-th
power one and equals one at the end. Consequently
\[
 u^{1+a}=\frac{\gamma-t}{\gamma'F(\gamma)},\qquad
 u=1-t/\gamma.
\]
As $s\downarrow0$, $(\gamma-t)/(s\gamma')\to1+a$ by the cone
coordinate. Since $\Re u\ge0$ and $1+a<2$, the principal root
recovers $u$ and fixes a single departure direction. This proves
uniqueness. The path is on the outgoing sheet of \eqref{band}. In the $w$-disk one may straighten it to $[1,0]$ with the same
limiting endpoints.

Finally $D(w)=\int_0^w(p(v)-1)\,dv/v$ is a primitive in that disk
and extends continuously to $|w|\le1$ by radial integration.
Along $\gamma$ the quantity
$\log|\gamma|-\Re D(t/\gamma)-s$ is constant by the phase identity.
Taking the two endpoint limits gives
\[
 H_Q(t)=\log|t|-\Re D(1),\qquad
 D(1)\longrightarrow\int_0^1\frac{(1-v)^a-1}{v}\,dv=-c_k .
\]
Indeed the product in $p$ is $1+O(v/|t|)$ on this interval, uniformly
for bounded roots.
\end{proof}

\subsection{An energy identity with complex weights}
We must separate derivatives on a \emph{fixed} $Q$ slice, where
independence of periods in all variables would not suffice. First we establish
a separate independence fact involving the roots.

\begin{lemma}\label{ray-rows}
For any collection of distinct minimizing rays \(z_i(s)\) from
a nonroot \(t\), the vectors
\[
 \left(\int_0^\infty\frac{ds}{z_i(s)-x_j}\right)_{1\le j\le r}
\]
are linearly independent over \(\C\), where \(x_j\) are the
distinct roots of \(Q\).
\end{lemma}
\begin{proof}
Translate \(t\) to zero, write \(m_j\) for the multiplicities
of \(x_j\), and let \(c_i\) be the coefficients of a linear
relation among the rows. Write
\(y_i\) for the branch on ray \(i\), so that \(y_i\,dz=ds\) in
arclength. Off the rays put
\[
 F(w)=\sum_i c_i\int_i\frac{y_i(z)}{z-w}\,dz .
\]
This is holomorphic there. Indeed a finite portion is separated
from any compact set of such \(w\), and the tail converges locally
uniformly since \(|z(s)|\) grows like \(e^s\). The assumed row relation gives \(F(x_j)=0\).

Integrate \(d(zy_i/(z-w))\) along each ray. The primitive tends to
zero at both ends since \(y_i=O(|z|^a)\) at zero and \(zy_i\to1\)
at infinity. By logarithmic differentiation,
\[
 z y_i'=a y_i\left(1-\sum_j\frac{m_j z}{z-x_j}\right).
\]
Multiplying the integrated identities by \(c_i\), summing and using
partial fractions gives, away from the rays and roots,
\[
 wF'(w)=aF(w)-a\sum_j m_j\frac{w F(w)-x_j F(x_j)}{w-x_j}.
\]
Consequently \(F(w)^k Q(w)/w\) has zero derivative. This function
extends holomorphically through every \(x_j\) in its sector, where
its value is zero. Every sector contains a root by \eqref{gaps}.
Thus \(F\) vanishes off the rays.

Finally \(F\) is locally integrable in the plane. The tail estimate
is unchanged on a bounded disk after increasing the cutoff, while on
a finite portion this follows by Fubini from the local integrability
of \(1/w\). As the rays have area zero, \(F\) is zero as a distribution.
Yet \(\partial_{\bar w}F=-\pi\sum_i c_i\,ds_i\), by the Cauchy
kernel identity tested against compactly supported smooth functions.
For instance on a compact set of test points \(w\), choose a root
\(\xi\). The triangle inequality gives
\[
 \frac{1}{|w-X|}\le
 \frac{1+|w-\xi|/|w-X|}{|X-\xi|}.
\]
The numerator has bounded integral over that compact set uniformly
in \(X\), and \(1/|z_i(s)-\xi|\) is integrable in \(s\).
An interior point of each ray has a disk meeting no other ray, so
testing there forces \(c_i=0\). This proves the row independence.
\end{proof}

Let $\phi_i$ be the departure angles in the flat cone of angle
$L_0=2\pi(1+a)$, and $\theta_i$ the terminal angles. Define
\[
 G(x)=\frac{\cos(x-L_0/2)}{2\sin(L_0/2)}\quad(0\le x\le L_0),
 \qquad G(x+L_0)=G(x).
\]
This even kernel satisfies $G''+G=\delta_0$ on the circle.
For complex numbers $c_i$ of sum zero set
$f(\phi)=\sum_i c_i G(\phi-\phi_i)$ and let $g$ be a periodic solution
of $g''=\sum_i c_i\delta_{\theta_i}$ on the terminal circle.
A subscript $+$ means the derivative taken from increasing angle.

\begin{lemma}\label{energy}
Suppose $\sum_i c_i=0$, the $c_i$ are not all zero, and
$\sum_i c_i C_i=0$. Then
\begin{equation}\label{positive}
 0<\Re\sum_i\bar c_i
       \big[-i g'_+(\theta_i)-f(\phi_i)+i f'_+(\phi_i)\big].
\end{equation}
The expression depends only on the weights, the departure gaps and
the cyclic order.
\end{lemma}
\begin{proof}
Put \(\kappa=1+a\) and let \(z_i(s)\) be the rays in
arclength. In this proof \(\xi_j\) runs over all roots with
multiplicity. Define
\[
 \begin{aligned}
 F(z)&=\sum_i c_i\int_0^\infty\frac{ds}{z-z_i(s)},&
 b(z)&=a\left(\frac{1}{z-t}-\frac{Q'(z)}{Q(z)}\right),\\
 D(z)&=a\left(\sum_j\frac{F(\xi_j)}{z-\xi_j}
                   -\frac{F(t)}{z-t}\right),&
 h(z)&=\left|\frac{Q(z)}{z-t}\right|^{2a}.
 \end{aligned}
\]
The value \(F(t)=-\sum c_i C_i/a\) is zero by hypothesis.
It exists since \(|z_i(s)-t|\asymp s^{1/\kappa}\) at departure.
Some \(F(\xi_j)\ne0\) by Lemma~\ref{ray-rows}, so \(D\) has a
nonzero residue even after repeated roots are grouped together.

Along a ray write \(Y_i=1/z_i'\). Then \(dY_i/ds=b(z_i)\).
The endpoint values of \(Y_i\) are both zero and those of
\(z_iY_i\) are zero and one. Integrate their derivatives and
take the weighted sums. Since \(\sum c_i=0\), we obtain
\[
 \sum_j F(\xi_j)=F(t)=0,\qquad
 \sum_j\xi_j F(\xi_j)=tF(t)=0 .
\]
Thus \(D\) is regular at \(t\) and \(D(z)=O(|z|^{-3})\) at infinity.

On the punctured plane, omitting \(t\) and the roots, we claim
the distributional identity
\[
 \partial_z F=bF+D-\pi\sum_i c_i\,
                \frac{\overline{z_i'}}{z_i'}\,ds_i ,
\]
where \(ds_i\) denotes the pushforward of \(ds\) along the ray.
Indeed, for \(K_i=(z-z_i(s))^{-1}\) we have
\[
 \partial_s K_i=-z_i'\partial_z K_i
                 -\pi\overline{z_i'}\,\delta_{z_i(s)}
\]
by the Cauchy kernel identity. Multiply by \(Y_i\) and integrate
by parts in \(s\). The endpoint terms vanish as above. The
term \(b(z_i)K_i\) gives \(bF+D\) by partial fractions.
The integrals against compactly supported tests are justified by
the same bounds as in Lemma~\ref{ray-rows}, using also
\(\int_0^1 |z_i(s)-t|^{-1}ds<\infty\).

Take a nonnegative smooth cutoff \(\chi\) supported in this
punctured plane. Since \(M=h\overline D\) satisfies
\(\partial_z M=-bM\), testing against \(M\chi\) gives
\[
 \int_{\C}h|D|^2\chi\,dA+\int_{\C}FM\partial_z\chi\,dA
 =\pi\sum_i c_i\int_0^\infty
          \overline{(z_i')^2D(z_i)}\,\chi(z_i)\,ds .
\]
Here \(h(z_i)=|z_i'|^2\). The line integrals converge absolutely
without cutoff. Near \(t\) the integrand is \(O(s^{-2a/\kappa})\),
and at the other end it is \(O(e^{-s})\).

For clarity, take products of cutoffs changing on annuli of scale
\(r\) about the punctures and of scale \(R\) about \(t\) at the
outer end. Each gradient is bounded by a constant divided by its
scale. Send \(r\) to zero and \(R\) to infinity. For a test
\(\psi\) supported on a disk of radius \(u\) about \(x\), with
\(|\psi|\le B/u^2\), one has
\[
 \int\frac{|\psi(z)|}{|z-X|}\,dA(z)
 \le\frac{C B}{\max(u,|X-x|)}.
\]
For \(|X-x|\le 2u\) integrate on the disk of radius \(3u\)
about \(X\). Otherwise use \(|z-X|\ge |X-x|/2\). At \(x=t\)
the test \(M\partial_z\chi\) on the inner annulus has this bound
with \(B=O(r^{1-2a})\), since \(D(t)\) is finite. At a root
of multiplicity \(m\) one has \(B=O(r^{2ma})\). At the outer
end \(B=O(1)\) since \(M=O(1/R)\). In all three cases integrate
the displayed estimate in \(s\) with \(X=z_i(s)\). The dominating
function \(C'/|z_i(s)-x|\) is integrable and each contribution
tends to zero, using \(k\ge3\). Hence the cutoff error vanishes.
The first integral is bounded below by a positive constant on a
fixed disk where \(D\ne0\). We conclude that
\[
 0<\Re\sum_i\bar c_i\int_0^\infty(z_i')^2D(z_i)\,ds.
\]

On each side of an open ray the function \(P=z_i' F/(2\pi)\)
has a trace, with \(P_+-P_-=-ic_i\), left minus right.
Indeed extend the factor \(z_i'\) locally as a branch \(V\) of
\((Q/(z-t))^a\). Off the ray, \((VF)'=VD\), which supplies
holomorphic extensions from both sides. To compute the difference
at \(s=s_0\), approach along the normals
\(z_i(s_0)\pm i\epsilon z_i'(s_0)\). Away from \(s_0\) the
difference tends to zero by dominated convergence. In a small
interval substitute \(s=s_0+\epsilon v\). The difference of the
two kernels, including \(z_i'(s_0)\,ds\), tends to
\(-2i\,dv/(1+v^2)\) and is bounded by \(C\,dv/(1+v^2)\)
by the first-order expansion of the regular arc. This gives
the stated jump. On either side \(dP/ds=(z_i')^2D(z_i)/(2\pi)\).
Write \(p_i,q_i\) for the initial and terminal limits of \(P_+\),
which exist by absolute integrability. The last strict inequality
is \(0<\Re\sum_i\bar c_i(q_i-p_i)\).

For successive rays \(i,j\) in positive order, let
\(\Delta\phi_{ij}\) denote the positive departure gap. Then
\[
 p_j+ic_j=e^{i\Delta\phi_{ij}}p_i,\qquad q_j+ic_j=q_i .
\]
To verify these relations, intersect the rays with small and large
circles centered at \(t\). Each intersection is unique and
transverse near the appropriate end by the radial asymptotics.
Continue \(V\) from \(z_i'\) along the intervening circular arc.
The variation of \(VF\) tends uniformly to zero since
\(|z-t||VD|\) is \(O(|z-t|^{1-a})\) at \(t\) and \(O(1/|z|)\)
at infinity. If the ordinary initial gap is \(\delta\),
the continued \(V\) has limiting ratio \(e^{-ia\delta}\) to
its starting value, whereas the two outward velocities have
limiting ratio \(e^{i\delta}\) at equal radius. Their quotient
gives \(e^{i\kappa\delta}=e^{i\Delta\phi_{ij}}\). At infinity
\(V\sim z\) on the outgoing branch, giving the second relation.

For \(0\le u<L_0\) write
\[
 K(u)=G(u)-iG'_+(u)=e^{iu}\frac{-i}{1-e^{iL_0}} .
\]
Its jump at zero is \(-i\). Therefore \(f(\phi_i)-i f'_+(\phi_i)\)
satisfies the initial relations, and these determine \(p_i\)
uniquely since a homogeneous solution is multiplied by
\(e^{iL_0}\ne1\) in one turn. The terminal relations determine
\(q_i=-i g'_+(\theta_i)\) up to a common constant, which cancels
against the neutral weights. This proves \eqref{positive}.
\end{proof}

\begin{corollary}\label{separation}
Distinct minimizing rays have distinct $C_i$. For a counterclockwise
triple $1,2,3$ start cyclically so that the gap from $1$ to $2$
contains $m\ge2$ roots counted with multiplicity. Then
\[
             R=\frac{C_3-C_1}{C_2-C_1}
                    \quad\text{satisfies}\quad |R|\le B_k
\]
for a constant depending only on $k$.
\end{corollary}
\begin{proof}
For a pair with equal derivatives take real weights $1,-1$.
The right side of \eqref{positive} is $-2[G(0)-G(2\pi m/k)]$ and
\[
 G(0)-G(2\pi m/k)=
       \frac{\sin(m\pi/k)\sin((m-1)\pi/k)}{\sin(\pi/k)}
                  \ge0,\qquad 1\le m\le k .
\]
This is impossible. For a triple the required start exists since
$N\ge4$, and then $2\le m\le k-1$. The weights
$(1-1/R,-1,1/R)$ satisfy both relations in Lemma~\ref{energy}.
If $|R|$ were unbounded, pass to a subsequence with fixed discrete
gaps. The right side tends to the strictly negative value for this
pair, a contradiction.
\end{proof}
\section{Spectral selection in the joint parameter space}\label{sec:selection}

\subsection{The local test from eigenpolynomials}\label{potential-test}

We first record how to identify a compactly supported probability
from its logarithmic potential up to planar null sets. For $r>0$
write $L_r(w)=\log\max(r,|w|)$. The mean of $U^\nu$ on the circle
of center $z$ and radius $r$ is $(L_r*\nu)(z)$ by Jensen's formula.
This remains true for circles through atoms. Indeed, for $x$ in the
support, $\ell=\log|z+re^{i\theta}-x|$ has a uniform upper bound
$C\ge0$ and angular mean at least $\log r$. Its singularities in
$\theta$ are integrable. Thus $|\ell|\le 2C-\ell$ gives a uniform
bound on the angular integral of $|\ell|$, justifying Fubini.

If two potentials agree a.e., translation invariance and Fubini give
equal circle means for a.e.\ center at each fixed radius. Subtract
the means at $r$ and $r/2$. The resulting convolution kernel
$L_r-L_{r/2}$ is continuous, nonnegative, positive at zero and
supported in $|w|\le r$. Dividing by its integral gives an approximate
identity. Testing the equal convolutions against continuous compactly
supported functions and letting $r$ decrease to zero proves equality
of the probabilities.

\begin{proposition}\label{test}
Suppose the monic leading polynomials and all lower coefficients
converge, the limiting multiplicities are less than $k$, and $Q(t)\ne0$.
If spectral points $t_n$ converge to $t$ along any subsequence of degrees
tending to infinity, then \eqref{aux} has a solution. For fixed $Q,t$
under these hypotheses, solvability of \eqref{aux} is equivalent to a
tie at $t$.
\end{proposition}
\begin{proof}[Proof up to the converse]
We first prove the assertion for spectral sequences and the
implication from \eqref{aux} to a tie. The reverse implication
will follow after spectral convergence in \S\ref{det-selection}.

We detail the varying-coefficient argument in the spirit of
\cite[Theorem 3]{HS}. A polynomial eigenvector $S_n$ has degree $n$
eventually, uniformly on compact sets of coefficients. Indeed, a lower
degree $m$ would give $\lambda_m=\lambda_n$ by comparison of leading
terms. Put $D_j=n^{\underline j}-m^{\underline j}$ and
$A=\sum_{j=1}^{k-1}|\Re([z^{j+1}]Q_j)|$. For $n>k+A$ and $1\le j<k$,
\[
 D_{j+1}=(n-j)D_j+(n-m)m^{\underline j}\ge(n-j)D_j\ge D_j>0
\]
by induction from $D_1=n-m$. Thus $(n-k)D_j\le D_k$ and
$\Re(\lambda_n-\lambda_m)\ge D_k(1-A/(n-k))>0$. The bound on $A$
is uniform on each compact set.

The zeros of $S_n$ stay bounded. Otherwise choose a zero $z_0$ of
largest modulus $R\to\infty$. The leading polynomial $Q_{k,n}$ is
nonzero there. If the multiplicity were $m\ge k$, differentiating
the eigenvalue equation $m-k$ times at $z_0$ would leave only
$Q_{k,n}(z_0)S_n^{(m)}(z_0)=0$, a contradiction.
Gauss--Lucas puts the derivative zeros in the same disk.
Once a derivative no longer vanishes at $z_0$, each of its zeros $x$
satisfies $\Re(z_0/(z_0-x))\ge1/2$. Logarithmic differentiation
then shows that every subsequent derivative through order $k$ is
nonzero there and
\[
 \left|\frac{S_n^{(j)}(z_0)}{S_n^{(k)}(z_0)}\right|
      \le\prod_{l=j}^{k-1}\frac{2R}{n-l},\qquad j<k .
\]
The equation at $z_0$ gives $|Q_{k,n}(z_0)|=O(R^{k+1}/n)$, impossible.
The same argument in coordinates centered at \emph{any} fixed point
shows that every limiting root measure of $S_n$ is supported in $K$.
Indeed a subsequence with maximal radius exceeding that of $K$ by
a fixed amount would have a bounded extremal zero separated from
$Z(Q)$, contradicting the same estimate with bounded coefficients.
Intersect the closed disks containing $K$.

After extraction take joint weak limits of the normalized root measures of $S_n^{(j)}$,
$0\le j\le k$. Their Cauchy transforms and log potentials converge
in $L^1_{\rm loc}$, by approximating the locally integrable kernels
by continuous kernels in $L^1$ on bounded sets and using the common
support bound. Pass further to a.e.\ convergence. The successive ratios
$S_n^{(j+1)}/((n-j)S_n^{(j)})$ are exactly these transforms. Dividing
the equation by $n^k S_n$ gives the product of the first $k$ limiting
transforms equal to $(z-t)/Q(z)$ a.e. Indeed $(n-j)/n$ and
$\lambda_n/n^k$ tend to one, and each lower term vanishes in the
limit. Each of the factors is finite and nonzero
a.e. The log modulus of each ratio divided by $n$ tends to zero.
Writing the derivatives in monic form identifies this limit as the
difference of the adjacent limiting potentials. The circle-mean
argument above gives one probability $\sigma_t$ satisfying \eqref{aux}.
In particular $t\in K$, since outside $K$ an analytic $k$-th power
cannot have a simple zero at $t$.

Now suppose \eqref{aux} holds. Write $V$ for the continuous
representative of $U^{\sigma_t}$, constructed as follows.
In a regular flat chart $w=\int\omega$ the weak gradient in complex
notation is $2\partial_w U^{\sigma_t}$ and takes values among the
$k$-th roots of unity a.e. This follows by the chain rule from
$2\partial_z U^{\sigma_t}=C_{\sigma_t}$, or by changing variables
in the test integrals. On smaller disks the mollifications are
therefore 1-Lipschitz. Local $L^1$ convergence gives a 1-Lipschitz
representative, and the representatives agree on overlaps.
On a convex such chart $V$ is a maximum of finitely many affine
functions with these slopes \cite[Lemma 3 and Corollaries 1--2]{BR},
\cite[Lemma 1 and Remark 5]{HS}. To recall why the sign is decisive,
put $F=2\partial_w V$ and choose a slope $c$ and a unit direction
$v$ with $\Re(v(F-c))\le0$ a.e. Mollification preserves both this
inequality and $\partial_{\bar w}F\ge0$ on smaller disks. For a
mollified field $F_\delta$ and $0<\epsilon<1$ set
\[
 L_{\delta,\epsilon}
 =\frac{\log(\epsilon-v(F_\delta-c))}{\log\epsilon}.
\]
Then $\Re(\bar v\,\partial_{\bar w} L_{\delta,\epsilon})\ge0$.
Let $\delta\downarrow0$ and then $\epsilon\downarrow0$ in distributions.
The limit of $L_{\delta,\epsilon}$ is $\mathbf1_{\{F=c\}}$ by
bounded convergence, using the finite set of slopes in the second
limit. Thus this indicator is nondecreasing in direction $v$ in the
distributional sense. This gives the propagation into the cone of
such directions used in the finite-slope lemma.

To extend $V$ across a marked point $c$, write
$m=\operatorname{ord}_c Q<k$. Near $c$ the length density is at most
$C|z-c|^{-m/k}$. A chord of length $d$ missing $c$ thus has length
in the metric at most $2Cd^{1-m/k}/(1-m/k)$, by projection of $c$
onto its line. For a chord through $c$, detour via the quarter-turn
about $c$ of one endpoint, using two chords of length at most $2d$.
The local Lipschitz bound on the punctured disk now gives a unique
continuous extension. To integrate the bound along any path, remove
one exception at a time by composing with
\[
 r\longmapsto\min(r+\epsilon,\max(V(c),r-\epsilon)).
\]
This map is 1-Lipschitz, changes the value by at most $\epsilon$
and makes the composition constant near $c$. Induction on the
finite set of exceptions followed by $\epsilon\downarrow0$ gives
the global length bound. Off the support $V$ agrees with the usual
log potential by continuity. Thus $V=h_t$ high in the end by
\eqref{aux} and the mass and normalization.

We next show that from any point \(c\) one can increase \(V\)
by exactly the distance, for any sufficiently small distance \(r>0\).
At an ordinary point take a direction of steepest ascent of an
active plane. At a mark first pull back by \(z=c+v^k\). The lifted
differential has a primitive vanishing to order \(n=k+1\) at the
moving tip and \(n=k-m\) at a leading root of multiplicity \(m\).
Thus in a local coordinate \(u\) the primitive is \(w=u^n\)
and \(z=c+\psi(u)^k\) with \(\psi\) injective. The lifted slopes
in the \(w\)-coordinate are \(k\)-th roots of unity.

Choose a unit \(p\) opposite to none of the directions \(\bar a\)
for these slopes. For each \(x^n=p\) use the inverse
\(u=x(w/p)^{1/n}\) with the principal power. Along \(w=\rho p\),
take a sequence \(\rho\downarrow0\) on which one fixed slope \(a\)
is active. The segment from \(\rho p\) to \(r\bar a\) misses the
slit and lies in the coordinate disk. The corresponding plane is
a lower support all along that segment, since the lifted potential
is locally convex there and hence convex on the segment. Letting
\(\rho\to0\) gives \(V(z)\ge V(c)+r\) at the image of \(r\bar a\).
The radial path has length \(r\), so equality holds and the distance
is \(r\). The \(n\) resulting values of \(u\) are distinct. Different
slopes give different \(n\)-th powers, and equal slopes give different
multipliers \(x\). At \(c=t\) we have \(k+1\) such values, and the
projection is at most \(k\)-to-one. Thus there are at least two
distinct points of exact increase at distance \(r\).

For any \(R>0\) take a point farthest from \(c\) in the nonempty
compact set
\[
 \{y:d(c,y)\le R,\quad V(y)=V(c)+d(c,y)\}.
\]
An interior distance \(d(c,y)<R\) is impossible. Further local
increase at \(y\), the triangle inequality and the global Lipschitz
bound would give a farther point of the set. Starting at each of
the two points found above, extend in this way to arbitrarily
large distances. Concatenating the two minimizing segments in each
construction gives a minimizing segment from \(t\), since \(V\)
increases by the total length. Passing to limits on compact time
intervals gives two rays, still distinct at time \(r\). Each is
shortest to the high levels since \(V=h_t\) there.

\end{proof}

\subsection{The rank of action differences}
Translate $t$ to $0$. Let $x_1,\ldots,x_r$ be the distinct roots with
fixed multiplicities $m_j<k$, and write $H(x)=H_Q(0)$. Common scaling
by $b\in\C^*$ preserves metric lengths and gives
$H(bx)=H(x)+\log|b|$.

\begin{lemma}\label{rank}
If $d$ rays minimize, the $d-1$ functions $A_i-A_1$ for $2\le i\le d$
have independent complex differentials, also modulo common scaling.
\end{lemma}
\begin{proof}
The variation on a vector \(v\) is the integral on the lifted ray of
\[
 \rho_v=a y\sum_{j=1}^r\frac{m_j v_j}{z-x_j}\,dz,\qquad
 y^k=z/\prod_j(z-x_j)^{m_j}.
\]
Here is a check with moving charts. Let \(z=\gamma(s)\) be the
base ray in arclength and let \(U(x,z)\) be a regular coordinate or
the initial cone coordinate. In the two cases, respectively,
\[
  cU^m U_z^k=z/Q(z),\qquad (c,m)=(1,0)
                    \quad\text{or}\quad ((1+a)^k,1).
\]
Write \(u(s)=U(x,\gamma(s))\), \(M=u'\), and
\(D=(\partial_v U)(x,\gamma(s))\) with the point held fixed.
Then \(cu^m M^k=1\), and logarithmic differentiation in \(s\)
and in the parameters gives
\[
 k(D/M)'=mD/u+k(\partial_v U_z)/U_z
           =\sum_j\frac{m_j v_j}{\gamma(s)-x_j}.
\]
Omit the first term when \(m=0\). At the tip \(D/M\to0\)
since \(D\) is bounded and \(M^{-1}\to0\). In a regular chart
\(M\) is constant. At a moving subdivision point of velocity \(V\)
the total variation of the coordinate divided by \(M\) is
\(D/M+V/\gamma'\). The coordinate increments of a continued
unit-speed arc are fixed, hence these identities telescope with
the same \(V/\gamma'\) at each joint. On the end the normalized
primitive is \(\log z+O(1/z)\). Its parameter variation at fixed
\(z\) tends to zero as \(z\to\infty\), by analyticity in \(1/z\)
and the normalization at zero in Section~\ref{sec:band}.
Thus no endpoint term remains in the integral of \(\rho_v\).
In particular \(\rho_x=-d(zy)\) has integral \(-1\) on each ray,
so the action differences annihilate the scaling direction.

By Lemma~\ref{ray-rows} the row vectors of integrals are
independent. Multiplication of each column by \(a m_j\) preserves
row independence, hence the \(dA_i\) are independent before taking
the quotient. This gives the stated rank for the differences.
\end{proof}

In local holomorphic coordinate boxes the $d$ open regions of a unique
winner are given by strict linear inequalities in the real parts of
these differences. They are connected and their closures contain the
common complex level manifold through the base configuration.

\subsection{A minimum principle and a simplex of flat surfaces}
First let all roots be simple. Set
\[
 P_0(x)=\prod_j x_j\prod_{i<j}(x_i-x_j),\quad D_0=\deg P_0,\qquad
 B(x)=\|P_0(x)x\|_2\exp\big(-(D_0+1)H(x)\big).
\]
Use \(B=0\) on the divisor \(P_0=0\). Off it, maximizing \(B\)
is equivalent to minimizing
\[
 H(x)-\log\|x\|_2-\frac1{D_0+1}
    \log\frac{|P_0(x)|}{\|x\|_2^{D_0}} .
\]
By the scaling law \(B\) is independent of the representative of
each projective point. On \(\|x\|_\infty=1\), \(H\) is bounded
below uniformly off the divisor. Indeed choose a direction separated
from every \(x_j/|x_j|\) by a constant depending only on \(N\).
Fix \(N+1\) distinct trial directions. A disk about each forbidden
direction with radius one third of the minimum separation of the
trial directions excludes at most one of them. On the chosen ray \(|z-x_j|\ge c_N(|z|+|x_j|)\).
One root has modulus one. Thus up to radius \(2\) the metric
density is at most \(C_N |z|^{a-1}\), and beyond it the density is
\(|z|^{-1}+O_N(|z|^{-2})\). This trial path gives the lower bound.
Consequently \(B\) extends continuously by zero on the normalized
divisor.

\begin{lemma}\label{full}
The closure of every component of the simple-root one-ray locus
contains a configuration with \(N\) minimizing rays, called a full tie.
\end{lemma}
\begin{proof}
The component and its closure are invariant under common nonzero
scaling because the scaling orbits are connected. Intersect its
closure with \(\|x\|_\infty=1\). Compactness gives a maximum of
\(B\) there, positive because the component has positive values.
The maximizing configuration \(Y\) is off the divisor, and by
scaling it maximizes \(B\) on the whole closure.

Suppose \(d\) rays minimize at \(Y\). Use all \(d\) local actions
as the first \(d\) coordinates in a holomorphic coordinate box,
by the independence before taking the quotient proved in
Lemma~\ref{rank}. A strict winning region meets the component.
It is connected, so it belongs to that component. Its closure
contains the local fiber with all \(d\) actions fixed at their
values at \(Y\). On that fiber \(H\) is constant, hence
\(W(x)=P_0(x)x\) has a local maximum of its Euclidean norm at
\(Y\). The real part of
\(\sum_j\overline{W_j(Y)}W_j(x)\) has a maximum there too,
so is constant by the maximum principle. Equality in the norm
bound forces \(W(x)=W(Y)\). Since
\(P_0(W(x))=P_0(x)^{D_0+1}\ne0\), first \(P_0(x)\) and then
\(x\) are locally constant on the fiber. Its dimension \(N-d\)
is therefore zero.
\end{proof}

At a full tie every sector has one simple root and angle $2\pi/k$
at the apex. Write $\alpha_0=\pi/k$. Its high strip has width $L_j>0$
and $\sum_{j=0}^{N-1}L_j=2\pi$. The two sides at equal high levels
have the same length from the apex.

\begin{lemma}\label{glue}
As in Figure~\ref{fig:sector}, such a sector is obtained by doubling
the following region along its oblique and upper sides.
\begin{equation}\label{halfstrip}
  0\le Y\le \ell_j\sin\alpha_0,\qquad X\ge Y\cot\alpha_0,\qquad
  \ell_j=L_j/(2\sin\alpha_0).
\end{equation}
The two remaining horizontal sides are its seams. Every positive
width vector of sum $2\pi$ gives a full tie by cyclic gluing along
the seams. The marked surface varies continuously in projective
root coordinates.
\end{lemma}

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (2.55,3.94) {Half-sector in the flat metric};
  \fill[hstOcean!8] (0,0)--(5.52,0)--(5.52,1.85)--(1.85,1.85)--cycle;
  \draw[->,hst fine] (0,0)--(0,2.86) node[above] {$Y$};
  \draw[->,hstInk,line width=.8pt] (0,0)--(5.84,0) node[right] {$X$};
  \draw[hst main,line width=1.65pt] (0,0)--(1.85,1.85)
      node[midway,above left] {$\ell_j$};
  \draw[hst alt,dashed] (1.85,1.85)--(5.52,1.85);
  \node[hst dot] at (0,0) {};
  \node[below=2pt] at (0,0) {$0$};
  \node[hst root] at (1.85,1.85) {};
  \node[above=3pt] at (1.85,1.85) {tip};
  \draw[<->,hst fine] (5.18,.06)--(5.18,1.79) node[midway,left=2pt] {$L_j/2$};
  \draw[hst fine] (.82,0) arc(0:45:.82);
  \node at (1.26,.40) {$\alpha_0$};
  \node[below=2pt] at (3,0) {seam $j$};
  \begin{scope}[xshift=8.5cm]
    \node[hst head] at (2.05,3.94) {Sector cut along its axis};
    \fill[hstOcean!8] (0,0) rectangle (4.85,1.55);
    \fill[hstOcean!4] (0,1.55) rectangle (4.85,3.1);
    \foreach \yy in {0,3.1}{
      \draw[->,hstInk,line width=.8pt] (0,\yy)--(4.85,\yy);
      \node[left=3pt] at (0,\yy) {apex};
      \draw[hst main,line width=1.65pt] (0,\yy)--(0,1.55);
      \draw[hst main,->] (0,\yy)--(0,{.60*1.55+.40*\yy});
      \node[hst dot] at (0,\yy) {};
    }
    \draw[hst alt,dashed] (0,1.55)--(4.85,1.55);
    \draw[<->,hst fine] (4.48,.06)--(4.48,3.04)
       node[pos=.32,left=2pt] {$L_j$};
    \node[hst root] at (0,1.55) {};
    \node[left=3pt] at (0,1.55) {tip};
    \node[below=2pt] at (2.33,0) {seam $j$};
    \node[above=2pt] at (2.33,3.1) {seam $j+1$};
    \node[hst note] at (2.05,2.31) {reflected copy};
    \node[hst note] at (2.05,.77) {first copy};
  \end{scope}
\end{tikzpicture}
\caption{Doubling a half-sector for $k=4$. The dashed sides of the
two copies are glued together. The right panel shows the topology
after cutting the axis. Identify the two thick segments in the
directions of the arrows to recover the sector.}
\label{fig:sector}
\end{figure}

\begin{proof}
Fix one open sector \(U\), with apex zero, root \(q\), width \(L\)
and boundary rays \(\gamma_0,\gamma_1\) in this counterclockwise
order. We first identify its geometry by a single holomorphic
coordinate, including at \(q\). Since the two rays run to infinity,
every component of the complement of \(U\) is unbounded. Indeed
points of any other sector can be joined to infinity inside that
sector. This remains true in the inverse image under \(z=q+u^k\),
by lifting paths to infinity away from \(q\). Thus holomorphic
functions have primitives on both domains, by the Cauchy integral
theorem. Choose the nonvanishing holomorphic factor
\[
 B(z)^k=\frac{z(z-q)}{Q(z)}
\]
on \(U\), canceling at \(q\). On the covering domain take
\(P'(u)=ku^{k-2}B(q+u^k)\), \(P(0)=0\). Rotation by any \(k\)-th
root of unity multiplies \(P\) by that root to the power \(k-1\).
Consequently \(P=u^{k-1}G(z)\) with \(G\) holomorphic on \(U\),
including at \(q\), and
\[
 (k-1)G+k(z-q)G'=kB,\qquad G(q)\ne0.
\]
In particular \(\rho=|z-q|^{1-1/k}|G(z)|\) is the modulus of the
primitive of the lifted flat differential with value zero at \(q\).

Set \(D=(z-q)G/B\). In any regular flat chart \(F\) we have
\(DF'=F+c\), since \(F'\) differs from \(B(z)/u\) by a constant
root of unity. In particular \(|F+c|=\rho\). The functions extend
from the sector side to each open seam by this formula. Taking
\(F(\gamma_i(s))=s\) gives
\[
 \frac{D(\gamma_i(s))}{\gamma_i'(s)}=s+c_i
\]
for a constant \(c_i\) along each seam. At infinity continue the
flat chart from the first seam across the strip, with the two
boundaries at imaginary parts \(0,L\). Equal arclengths reach equal
heights, so \(c_1-c_0=iL\). At the apex the same continuation
gives values \(s,e^{2i\alpha_0}s\) in the cone of angle
\(2\alpha_0\), so \(c_1=e^{-2i\alpha_0}c_0\). It follows that
\[
 c_0=-T_0,\quad c_1=-T_1,\qquad
 T_0=\ell e^{i\alpha_0},\quad T_1=\ell e^{-i\alpha_0},\quad
 \ell=\frac{L}{2\sin\alpha_0}.
\]

We claim that \(\rho\) vanishes only at \(q\). Its boundary values
are \(|s-T_i|\) on the seams and \(\ell\) at the apex. Its closed
sublevel sets in \(\overline U\) are compact since \(\rho\)
tends to infinity in the end chart. At each point of a positive
level \(r\), the interior strict sublevel \(\{\rho<r\}\cap U\)
approaches the point and has just one local component there.
Indeed in a flat chart this amounts to intersecting an open disk
centered at the developed tip with a small disk about the point,
and, at the boundary, with a half-plane or with the apex wedge.
These intersections are convex, and moving toward the developed
tip gives points of the strict sublevel. Here the wedge is convex
even for \(k=2\).

If there were a second zero, let \(r\) be the infimum of the maxima
of \(\rho\) along paths in \(U\) joining it to \(q\). This is positive
by isolation of \(q\). The two zeros lie in distinct components
of the strict sublevel, since a path there has compact image.
The closure of the component containing \(q\) and the closure of
the remaining strict sublevel are disjoint by the local observation.
They cover the closed sublevel, since every point of the level
is approached from below. Disjoint open neighborhoods separating
these compact sets still cover a slightly larger closed sublevel by
compactness. This contradicts the definition of \(r\).
Thus \(G\) never vanishes.

Put \(\nu=k/(k-1)\). Using a logarithm, choose
\[
 \Phi(z)=(z-q)\big(G(z)/(-T_0)\big)^\nu,\qquad \Phi(0)=1,
\]
where the value at the apex means the limit in the cone chart.
Indeed \(\Phi^{k-1}=(F+c)^k/(-T_0)^k\), and the cone chart
gives a continuous root near the apex with limit one.
This coordinate is locally invertible throughout \(U\). At \(q\)
this follows from \(G(q)\ne0\), and elsewhere from
\(D\Phi'=\nu\Phi\). Its boundary values are
\[
 \Phi(\gamma_i(s))=M_i(s),\qquad
 M_i(w)=(1-w/T_i)^\nu ,
\]
with principal powers, by continuation from \(s=0\). Moreover
\(|\Phi|=(\rho/\ell)^\nu\).

Take the closed half-strip \eqref{halfstrip} in the complex \(w\)-plane
for \(i=0\) and its conjugate for \(i=1\). For now omit their real
sides. Their images by \(M_0,M_1\) fit together to form an open
connected set containing zero and avoiding both curves \(M_i(s)\),
\(s\ge0\). Indeed on the upper strip the argument of \(1-w/T_0\)
lies between \(0\) and \(\pi-\alpha_0\). Multiplication by \(\nu\)
opens that angle to \(\pi\), and the lower strip gives its reflection.
The sloping sides map to \([0,1)\) and the outer horizontal sides
to \((-\infty,0]\), matching by arclength. The power is injective
on each strip, with each nonreal interior mapped to its own open
half-plane. These descriptions also give neighborhoods across
the real joins, including at zero.

Each point of this open model has a unique inverse under \(\Phi\).
Indeed the number of inverse images is locally constant away from
the boundary curves by local invertibility and compactness of
closed sublevels. It is one at zero. Thus the two maps
\(\Phi^{-1}M_i\) are defined on the indicated strips. They extend
to the open real sides as \(\gamma_i\) by the local flat charts.
The interior side in those charts is above the first and below the
second seam, as seen at the end and continued along each open seam.
The same inverse formula near the apex in the cone chart gives a
continuous extension there. In each half-strip the coordinates
are flat, since \((F+c)^k=(w-T_i)^k\). In the end and apex charts
the local formulas from the real sides continue into the halves
by the identity theorem.

These two halves exhaust \(U\). Their union there is open by the
open model description. It is also relatively closed, since
\(|M_i(w)|\to\infty\) as \(|w|\to\infty\), and finite points of
the omitted real sides map to the boundary. Connectedness now
gives the assertion.

The models determine the marked configuration up to a similarity.
Indeed a map between corresponding sectors of the same width is
biholomorphic in the \(\Phi\) coordinates. The maps agree by
arclength on the seams and extend holomorphically across them by
the regular flat charts. At zero they are continuous and hence
extend there too. For the resulting entire bijection \(f\) with
inverse \(g\), the function \(h(w)=1/g(1/w)\) extends at zero
with value zero. Thus \(f(z)/z=h(1/f(z))/(1/f(z))\) tends to a
finite limit at infinity and is constant by Liouville's theorem.
Fixing one terminal coefficient makes the constant one. This
identifies the seams, and \(\gamma(\gamma')^k=Q(\gamma)\) then
identifies the monic polynomials.

We show existence by varying the terminal directions. Normalize the
coefficient \(\lim_{s\to\infty}e^{-s}\gamma_0(s)\) of the marked
seam to one. Then \(H=0\) and all the terminal coefficients
\(b_i=\lim_{s\to\infty}e^{-s}\gamma_i(s)\) have modulus one.
Positive widths prescribe distinct \(b_i\) by successive rotations
through \(L_j\). For equally spaced \(b_i\) take the
polynomial with these points as roots. Rotation through
\(2\pi/N\) preserves the metric and the mark. The rotations
of a single minimizing ray have distinct terminal coefficients,
so they give a full tie. A common complex scaling puts the
first coefficient at one. This proves nonemptiness directly,
independently of Lemma~\ref{full}. The set of realizations
in the open width simplex is open by Lemma~\ref{rank}.
Indeed use the \(N\) functions
\(-A_i\) as coordinates and add to each the small logarithm of
the quotient of new and old terminal coefficients. Their real parts
stay equal. Perturbing one real part upwards and taking a limit
gives a minimizing ray with the prescribed coefficient, for each
index separately.

For closedness, let the widths converge to positive widths. The
normalized root vectors \(x\) are bounded by the lower bound for
\(H\) on the unit sphere and the scaling law. Pass to a subsequence
on which \(x\to y\). We must first rule out clusters of at least
\(k\) roots. Let \(M>0\) bound the root moduli. Wherever
\(|\gamma|\ge M\), the unit-speed equation gives
\[
 |\gamma'|\le (|\gamma|+M)^2/|\gamma|\le |\gamma|+3M.
\]
Start this bound at the last crossing of the circle of radius
\(\max(|\gamma(s)|,M)\) after or at \(s\). Integrating and using
the terminal normalization gives \(e^s\le|\gamma(s)|+4M\).
Total collapse to zero is therefore impossible by taking \(s=0\)
and \(M<1/4\).

If at least \(k\) roots lie within \(\rho\) of \(z\ne0\), set
\(\delta=|z|/2\). While \(|\gamma-z|\le\delta\),
\[
 |\gamma'|\le (1+M/\delta)(|\gamma-z|+\rho).
\]
Arrival within \(\rho<\delta\) would occur at a time
\(s\le |z|+\delta+4M\), and integrating backwards to the last
crossing of the larger circle gives
\(\delta\le2\rho\exp((1+M/\delta)s)\). For small \(\rho\) the
disk thus misses every seam. It would put at least two roots in
a single sector, which is impossible.

The only remaining large collision has \(k\) roots at zero and
one at \(\alpha\ne0\). Put
\[
 P_x(u)=\prod_j(1-ux_j),\qquad
 E_x(u)=1+kP_x(u)-\sum_j\prod_{l\ne j}(1-ux_l).
\]
For \(u=1/\gamma\), \(w=\gamma/\gamma'\) we have
\[
 w^k P_x(u)=1,\qquad kw'=1-w^k+w^k E_x(u).
\]
Here \(P_y(u)=1-\alpha u\) and \(E_y=0\). At any sufficiently
late fixed time \(s\), \(w(s)\) remains bounded and
\(\Im w(s)\to0\). To verify this, take the last crossing of a
small circle \(|\gamma|=r<1\) before \(s\), where
\(e^s>1+4M\). By first taking \(r\) small and then \(x\) close to
\(y\), the starting value of \(w\) is arbitrarily small. The
error \(E_x(u)\) is uniformly small up to time \(s\) since
\(|u|\le1/r\). In the rectangle
\(-1/2\le\Re w\le3/2,\ |\Im w|\le\varepsilon\), for all
sufficiently small \(\varepsilon>0\), the velocity on the vertical
sides points strictly inward. Until a first exit we have
\(|w|\le2\) and
\(|\Im w'|\le 2^k(|\Im w|+|E_x(u)|)\).
Gr\"onwall's inequality on this bounded time interval therefore
precludes exit through the horizontal sides as well.

Pass to a limit at this fixed \(s\). The identity
\(w^k(1-\alpha u)=1\) implies \(\alpha u\in\mathbb R\).
But the end coordinate gives
\(e^s u\exp(P^{\rm end}_y(u))=1/b_i\), where
\(P^{\rm end}_y(0)=0\) is the holomorphic correction in
Lemma~\ref{localmax}. The growth bound makes \(u\) uniformly small
as \(s\to\infty\). Hence \(\alpha/b_i\) is real for every limiting
coefficient. There are at most two such directions, whereas
\(N\ge3\).

Now all limiting multiplicities are less than \(k\), so compactness
of minimizing rays and continuity of terminal coefficients realize
the \(N\) distinct limits on the same configuration. If zero were
a root of multiplicity \(m>0\), cancellation would leave at most
\(N-m\) departure directions with at most one ray each, by the
local calculation after \eqref{root:branch}. The sector count now forces
all roots to be simple. This proves closedness,
hence existence on the entire width simplex. The same subsequence
argument and uniqueness give continuity of the normalized
configuration and of its marked seams. Label each root by its sector.
The axes and hence their ordered tips vary continuously by the
compactness argument for \(F^2,F^3\) in Section~\ref{low:section}.1.
It applies for every \(k\ge2\) along any convergent sequence in the
open simplex, using the root bound and continuity of the seams and
axis lengths established above.
This proves the assertion for projective root coordinates.
\end{proof}

\begin{corollary}\label{connected}
The open locus of pairs $(Q,t)$ with $Q$ simple, $Q(t)\ne0$ and
one minimizing ray is connected for monic unlabelled polynomials.
\end{corollary}
\begin{proof}
Translate to $t=0$. Near a full tie, the terminal logarithms
are coordinates by Lemma~\ref{rank}. The region where a specified
ray wins is a nonempty connected wedge in a small coordinate box,
since the inequalities compare real parts. Mark the winning ray
and scale by the inverse of its terminal coefficient at the tie.
This does not change the component, since complex scalings form
a connected group. For normalized ties the ordered terminal angles
starting at the marked ray range over an open simplex. By
Lemma~\ref{glue} the unlabelled coefficients vary continuously
over that simplex. The component of the winning wedge is locally
constant there, by the same coordinate boxes and the local choice
of root labels. Every component arises this way by Lemma~\ref{full},
so there is just one. Translating back connects every marked pair
to this slice.
\end{proof}

\subsection{From the exterior patch to every fixed polynomial}\label{det-selection}
Fix the lower coefficients in the original coordinate. On compact
subsets of the joint one-ray domain the determinants $\det(tI-B_n)$
are eventually zero-free by Proposition~\ref{test}, applied to any
hypothetical sequence of zeros converging within the domain. On an
open exterior patch $U_n=(n+1)^{-1}\log|\det(tI-B_n)|$ converges to
$U=H_Q-c_k$ by \eqref{band}, \eqref{action} and Lemma~\ref{outer},
comparing derivatives and the constant at infinity for each $Q$.

First work with simple roots. Here $U$ is real analytic by
Lemma~\ref{localmax}, since the roots are locally holomorphic in the
coefficients. On an affine complex line in $(Q,t)$, write $p_n(s)$
for the determinant at line parameter $s$. Monicity makes $\lambda_n$
constant on this line. Hence the matrix pencil is affine and $p_n$
has degree at most $d=n+1$. Suppose the closed disk $|s|\le r$ lies
in the domain. Eventually $X^d p_n(1/X)$ has degree $d$ and all its
zeros lie in $|X|\le1/r$. With $\rho_n$ their normalized counting
measure we have, along this line,
\[
 U_n(s)-U_n(0)=\Re\int\log(1-sX)\,d\rho_n(X),\qquad |s|<r,
\]
where the logarithm vanishes at $s=0$. Every subsequence has a further
one on which $\rho_n$ converges weakly. The resulting limit of these
differences is real analytic in the disk by the locally uniformly
convergent logarithmic series. If $U_n\to U$ near the center, that
limit equals $U(s)-U(0)$ throughout the disk by analytic continuation.

Thus the open set of points having a neighborhood of convergence
is relatively closed. Indeed, near a closure point take a ball of
radius $3r$ in the domain. From a point of that open set within
distance $r/2$ of the center, disks of radius $2r$ on complex lines
of unit direction reach every point of the concentric $r$-ball.
Corollary~\ref{connected} gives convergence on the simple-root locus.
The same difference formula gives
$|U_n(s)-U_n(0)|\le2|s|/r$ for $|s|\le r/2$. On smaller balls the
estimate is uniform in center and direction, including near a
multiple-root one-ray configuration by the same zero exclusion.
Arbitrarily small constant perturbations of $Q$ avoid its finitely
many critical values and give simple roots. This density and continuity
of $U$ now give locally uniform convergence there as well.

Fix now any $Q$ with all multiplicities less than $k$, allowing
collinear configurations as well. In particular, the preceding
one-ray argument and the separation of a pair of minimizing rays
require only this multiplicity bound. Away from the roots $H_Q$ is locally
Lipschitz as the maximum of finitely many real analytic branches,
so it is differentiable a.e.\ by Rademacher's theorem. At a point of
differentiability, every active branch has the same derivative as the
maximum by contact from below. Corollary~\ref{separation} therefore
excludes ties at such points. Any subsequential weak limit has potential
$H_Q-c_k$ a.e.\ by local $L^1$ convergence of log potentials and the
one-ray result. The circle means in \S\ref{potential-test} identify all
limits. This proves weak convergence and the potential identity a.e.

Every nonroot tie belongs to the support. Otherwise the potential is
harmonic nearby and agrees everywhere there with the continuous
$H_Q-c_k$, contradicting nondifferentiability at the tie. Conversely,
each one-ray point has a neighborhood eventually free of spectra,
hence of zero limiting mass by the Portmanteau theorem.
Every root \(\xi\) of multiplicity \(m\) belongs to the closure
of the ties. Otherwise the continuous winning direction \(d\)
near \(\xi\) off the root gives an \(N\)-th root of \(Q/|Q|\)
by \eqref{gaps}. Take a local holomorphic \(N\)-th root \(g\) of
\(Q(z)/(z-\xi)^m\). Then \(f=d|Q|^{1/N}/g\) is continuous on a
punctured disk and \(f(z)^N=(z-\xi)^m\). For small \(r>0\),
\(f(\xi+rw^N)/w^m\) on the unit circle is continuous and takes
only finitely many values, so it is constant. Comparing \(w=1\)
and a primitive \(N\)-th root gives \(N\mid m\), a contradiction.
Thus the support is exactly $T_Q$. The upper Hausdorff inclusion and
localization in $K$ follow from Proposition~\ref{test} and its
proof, and the lower inclusion follows by a finite cover of the
support by balls of positive limit mass.

\begin{proof}[Completion of the proof of Proposition~\ref{test}]
At a nonroot tie \(t\), the Hausdorff convergence just proved gives
spectral points \(t_n\to t\) for the fixed operator. The first part
of Proposition~\ref{test} yields a solution of \eqref{aux}. Only
the forward implication was used to exclude spectra on the one-ray
domain. This proves the equivalence for every configuration covered
by the proposition, including repeated roots of multiplicity less
than \(k\).
\end{proof}

Along a two-branch edge with $i$ winning on the left, the jump of
the normal derivative of the continuous potential, together with
\eqref{perioddiff}, gives
\begin{equation}\label{jump}
 \Re\Pi=0,\qquad
 d\mu_Q=\frac{|C_i-C_j|}{2\pi}|dt|
       =\frac{C_j-C_i}{2\pi i}\,dt=\frac{d\Im\Pi}{2\pi}.
\end{equation}

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (0,2.14) {Oriented edge in the $t$-plane};
  \begin{scope}
    \clip (-2.55,-1.54) rectangle (2.55,1.54);
    \fill[hstOcean!8] (-2.55,-1.54)--(-1.03,-1.54)
      .. controls (-.49,-1.10) and (0,-.42) .. (0,0)
      .. controls (0,.42) and (.49,1.10) .. (1.03,1.54)
      --(-2.55,1.54)--cycle;
    \fill[hstClay!7] (2.55,-1.54)--(-1.03,-1.54)
      .. controls (-.49,-1.10) and (0,-.42) .. (0,0)
      .. controls (0,.42) and (.49,1.10) .. (1.03,1.54)
      --(2.55,1.54)--cycle;
  \end{scope}
  \draw[hstInk,line width=1.28pt,->] (-1.03,-1.54)
    .. controls (-.49,-1.10) and (0,-.42) .. (0,0)
    .. controls (0,.42) and (.49,1.10) .. (1.03,1.54);
  \draw[hst main,->] (0,0)--(-1.12,0) node[midway,above=2pt] {$iT$};
  \draw[hst fine,->] (0,0)--(0,1.36) node[left=3pt] {$T$};
  \node[hst dot] at (0,0) {};
  \node[below right] at (.04,-.05) {$t_0$};
  \node[text=hstOcean] at (-1.63,.85) {$C_i$};
  \node[text=hstClay] at (1.65,.85) {$C_j$};
  \node[text=hstOcean] at (-1.76,-.85) {$H_i>H_j$};
  \node[text=hstClay] at (1.49,-.85) {$H_j>H_i$};
  \node at (0,-1.97) {$C_j-C_i=\Pi'$};
  \draw[hst fine,->] (3.05,0)--(5.42,0)
    node[midway,above=3pt] {$t\mapsto \zeta$};
  \begin{scope}[xshift=8.45cm]
    \node[hst head] at (0,2.14) {Action coordinate $\zeta=\Pi(t)-\Pi(t_0)$};
    \fill[hstOcean!8] (-2.55,-1.54) rectangle (0,1.54);
    \fill[hstClay!7] (0,-1.54) rectangle (2.55,1.54);
    \draw[hstInk,line width=1.28pt,->] (0,-1.54)--(0,1.54);
    \node[hst dot] at (0,0) {};
    \node[below right] at (.02,-.04) {$0$};
    \node[above right] at (0,1.01) {$iu$};
    \node[text=hstOcean] at (-1.28,.63) {$\Re\zeta<0$};
    \node[text=hstClay] at (1.33,.63) {$\Re\zeta>0$};
    \node[text=hstOcean] at (-1.28,-.68) {$-A_i'$};
    \node[text=hstClay] at (1.33,-.68) {$-A_j'$};
    \node at (0,-1.97) {$2\pi\,d\mu_Q=du$};
  \end{scope}
\end{tikzpicture}
\caption{The sign of the jump. The unit tangent $T$ points along the
edge and $iT$ points to its left. The action coordinate sends the
oriented edge to the upward imaginary axis. The branch on the left
has smaller real action, and $2\pi$ times the edge mass is the increment of $u=\Im\zeta$.}
\label{fig:hst-jump}
\end{figure}

For a local verification, use the two coordinates in
Figure~\ref{fig:hst-jump}. Center the action difference at a point
\(t_0\) of the edge. The coordinate \(\zeta=\Pi(t)-\Pi(t_0)\) has
a holomorphic inverse \(t=w(\zeta)\) by separation. The left side is
\(\Re \zeta<0\), where the Cauchy transform equals \(-A_i'\)
by differentiation of the potential. On the right it equals
\(-A_j'\). Thus \(w'(\zeta)C_{\mu_Q}(w(\zeta))\) is the sum of
\(-w'(\zeta)A_i'(w(\zeta))\) and the indicator of \(\Re \zeta>0\) a.e.
For a compactly supported real \(C^1\) test \(p\) in the chart,
applying \(\partial_{\bar t} C_{\mu_Q}=\pi\mu_Q\) and changing
variables gives
\[
 2\pi\int p\,d\mu_Q=\int p(w(iu))\,du.
\]
Indeed the holomorphic term vanishes under integration by parts,
while the derivative in the real direction of the step function
is Lebesgue measure on the imaginary axis. These tests identify
the measures on the chart. The curve \(u\mapsto w(iu)\) has
speed \(1/|C_j-C_i|\), proving the density formula.

To check the sign directly let \(V=d w(iu)/du\) and \(T=V/|V|\).
Since \((C_j-C_i)V=i\), one has
\[
      (C_j-C_i)T=i|C_j-C_i|,\qquad
       \Re((C_j-C_i)iT)=-|C_j-C_i|<0.
\]
Thus the left normal points into the region where \(i\) wins.
The analysis so far does not require the complement of the support
to be connected.

\section{The graph at a leading root}\label{root:section}

We analyze the collision of the moving zero with a root of the leading
polynomial. We count the half-arcs of the support at each root.
The global graph construction follows in Section~\ref{sec:transfer}.2.
Throughout this section \(k\geq3\),
\(N=k+1\), \(a=1/k\), and \(Q\) is monic of degree \(N\) with
noncollinear roots.  In particular each multiplicity is less than \(k\).

We use the following facts off \(Z(Q)\).  The height is locally the maximum
of the real functions \(H_i=-\Re A_i\) of the continued minimizing rays,
where \(A_i\) is the action regularized by subtracting \(\log z\) at
infinity.  Distinct minimizing rays have distinct \(C_i=-A_i'\).
Their initial unit directions \(d\) satisfy \(d^N=Q(t)/|Q(t)|\).
The compactly supported limit measure has potential \(H_Q-c_k\) almost
everywhere and has support off \(Z(Q)\) precisely at the ties.  On an
ordinary two-branch edge its density is
\(|C_i-C_j|/(2\pi)\) in arclength.  We do not assume any ordering
of the gradients at a multiple tie.

Here is our convention for the local winding number.  Orient each incident
half-edge \(e\) away from a vertex \(v\).  Write \(i,j\) for the winning
branches on its left and right, respectively.  With
\(\varphi_i=-\Im A_i\bmod 2\pi\) the angle of the ray at the cylindrical
end, put
\begin{equation}\label{root:winding}
 b_e(t)=\frac{(\varphi_i(t)-\varphi_j(t))\bmod 2\pi}{2\pi},
 \qquad b_{ve}=\lim_{\substack{t\to v\\t\in e}} b_e(t),
 \qquad q_v=\sum_{e\ni v} b_{ve}.
\end{equation}
The representative in the numerator lies in \((0,2\pi)\), since distinct
minimizers have distinct terminal points by backward uniqueness.  Each
incidence counts separately.

\begin{theorem}\label{root:theorem}
The height extends continuously across every root of \(Q\), and the
limiting measure has no atoms. For a root \(\xi\), let
\(d_\xi\) be the number of shortest rays from \(\xi\) to the cylindrical
end for the completed metric
\[
    \left|\frac{Q(z)}{z-\xi}\right|^{-1/k}|dz|.
\]
Near \(\xi\), the support \(T_Q\) consists of \(d_\xi\) half-arcs,
real analytic away from their common endpoint \(\xi\). Thus the
local degree (the number of incident half-arcs) and the winding
number satisfy
\[
              \deg_{T_Q}(\xi)=d_\xi,\qquad q_\xi=1 .
\]
In particular every root is in the support.  Among configurations of
distinct roots, those for which all roots are leaves form an open dense
set of full measure.
\end{theorem}

\subsection{Compactness and the two length scales}

First recall a useful uniform estimate for a positive-curvature tip away
from the moving zero.  If \(m<k\) roots, with repetitions allowed, lie in a
disk of radius \(s\) separated from the remaining marked points, the disk
has intrinsic diameter \(O(s^{1-m/k})\), uniformly as the cluster splits.
Indeed, along a chord,
\[
 \prod_{\ell=1}^m |z-x_\ell|^{-a}
 \leq \frac1m\sum_{\ell=1}^m |z-x_\ell|^{-ma}.
\]
Orthogonal projection of each \(x_\ell\) onto the line of the chord
gives the stated integral bound.  The other factors are uniformly
bounded above.  In particular the distance and shortest-path compactness
arguments away from \(t\) apply also to clusters converging to a multiple
root.  A limiting minimizer cannot pass through the resulting positive
tip.  On the regular part of each such path the action therefore continues
in a tube avoiding the whole cluster.

Translate the root under study to zero and use the notation
\begin{equation}\label{root:parameters}
 Q(z)=z^mP(z),\quad P(0)\ne0,\quad b=m/k,\quad
 \lambda=1+a-b,\quad A=|P(0)|^{-a},\quad t=r e^{i\theta}.
\end{equation}
Thus \(0<\lambda\leq 1\), with equality at a simple root.
On a disk containing no other root the density and its limit are
\[
 \rho_t(z)=|z-t|^a|z|^{-b}|P(z)|^{-a},\qquad
 \rho_0(z)=|z|^{\lambda-1}|P(z)|^{-a}.
\]
The latter has cone angle \(2\pi\lambda\) at zero.  A disk
\(|z|\le s\) with \(r\le s\) has diameter \(O(s^\lambda)\) in both
metrics, by integrating along radial segments through zero.

Fix a common sufficiently high truncation, identifying its terminal
circles by the normalized end coordinates.  The distances on this
compact region converge uniformly to those of the canceled metric.
Indeed, outside a fixed small disk about zero the length ratios tend
uniformly to one, also near the other roots upon canceling the common
singular factors.  Between the first and last visits to the disk one
can substitute a connector of cost \(O(s^\lambda)\) in the comparison
metric.  The same comparison covers endpoints inside the disk.  First
let \(t\to0\), then \(s\to0\).  The resulting distance estimate implies
equicontinuity in the limiting metric of shortest paths parametrized
proportionally to length, along any sequence \(t\to0\).  Compactness and
the same comparison on subarcs show that every limit is minimizing.
The regular geodesic equation gives convergence of tangents on compact
regular subarcs.

In particular \(H_Q(t)\) tends to the terminal height minus the distance
from zero in the canceled metric.  This defines its continuous extension.
The potential identity now holds pointwise. Indeed for every center
\(w\) and every radius \(r>0\), the circle mean of \(H_Q-c_k\) equals
\(\int\log\max(r,|w-x|)\,d\mu_Q(x)\). This follows from
\S\ref{potential-test} first for a.e.\ center and then everywhere
by continuity. As \(r\downarrow0\), the means tend to the finite
value \(H_Q(w)-c_k\). Monotone convergence after subtraction from a
fixed upper bound rules out an atom at \(w\) and identifies the
integral of \(\log|w-x|\) with this value.

Write \(\gamma_1,\ldots,\gamma_{d_0}\) for the limiting metric's shortest
rays from zero, with initial unit directions
\(u_j=e^{i\theta_j}\) in cyclic order.  The list is finite.  Indeed, on
each ray the differential calibrated by unit positive velocity has near
zero the form
\begin{equation}\label{root:branch}
 z^{\lambda-1} h_j(z)\,dz,\qquad
 h_j^k=P^{-1},\qquad h_j(0)=A e^{-i\lambda\theta_j},
\end{equation}
where the argument of \(z\) tends to the chosen lift \(\theta_j\).
Raising the last equality to the \(k\)-th power gives
\(u_j^{k+1-m}=P(0)/|P(0)|\).  Uniqueness of a straight departure in
the cone and then of the regular geodesic gives at most one ray per
direction.  Different rays do not meet again, by splicing and shortening.
Their terminal points are distinct and have the same cyclic order as
their departures.

Choose \(s_0>0\) so small that each \(\gamma_j\) crosses \(|z|=s_0\)
once, transversely, on its initial cone segment.  This is possible by the
local cone coordinate and compactness of the rest of each simple arc up
to the terminal circle.  For all small \(r\) every minimizing ray from
\(t\) also crosses this circle once, and its outer part lies in a thin
regular tube about one of the \(\gamma_j\).  Otherwise compactness and
tangent convergence in a collar of the circle would give a contradiction.
Call \(j\) its outer label.

There is also a uniform radial comparison. Along a ray \(\gamma\)
put \(B=\gamma/\gamma'\). The equation of the ray gives
\begin{equation}\label{root:radial}
 kB'=k\lambda+\frac{t}{\gamma-t}
               -\gamma\frac{P'(\gamma)}{P(\gamma)},\qquad
 (|\gamma|^2)'=2|\gamma'|^2\Re B .
\end{equation}
For \(3r<|\gamma|\le s_0\), with \(s_0\) small enough, the real
part of \(B'\) is strictly positive. At a first outward crossing
of any circle in this range we have \(\Re B\ge0\). Equality there
would give a strict local minimum of the radius, contrary to arrival
from inside. Thus the radius increases strictly through the annulus
until the exit at \(s_0\). Since that circle is crossed only once,
none of the smaller circles in this range is crossed again.

In the coordinate \(w=z/t\), divide lengths by \(A r^\lambda\).
The metrics on fixed disks then have ratios converging uniformly to
one relative to
\begin{equation}\label{root:inner}
                  |w-1|^a|w|^{-b}|dw| .
\end{equation}
The portions up to any fixed large radius are minimizing to their own
endpoints and have bounded rescaled lengths, by the disk diameter
estimate.  Applying compactness on successive disks yields, after a
subsequence, an infinite ray from \(1\) minimizing to each of its points.
Indeed \eqref{root:radial} makes the successive exits compatible, and
escape to infinity costs infinite length since \(\lambda>0\).
The ray misses the positive tip \(0\).  Initial directions converge in
the local cone chart at \(1\).  If two different minimizers are taken at
the same parameters, their limiting inner directions stay distinct,
since their initial Euclidean angles differ by nonzero multiples of
\(2\pi/N\) modulo \(2\pi\).

\subsection{Signed inner directions and transported actions}

In the upper half-plane use the primitive
\[
 F(w)=\int_1^w (v-1)^a v^{-b}\,dv
\]
with positive derivative on \((1,\infty)\), and use the conjugate
primitive below.  Integrating the series at infinity gives, uniformly
in either closed half-plane with the corresponding logarithm,
\begin{equation}\label{root:primitive}
 F(w)=
 \begin{cases}
    w^\lambda/\lambda-D+O(|w|^{\lambda-1}),&\lambda<1,\\
    w-a\log w+D_1+O(|w|^{-1}),&\lambda=1,
 \end{cases}
\end{equation}
where \(D_1\) is real and, for \(\lambda<1\),
\[
 D=\frac1\lambda+\int_1^\infty
              x^{\lambda-1}\big[1-(1-1/x)^a\big]\,dx>0 .
\]

\begin{lemma}\label{root:lifts}
Let \(t\to0\) on a sequence with \(\theta\to\theta_*\) and with outer
label \(j\).  After taking a subsequence, the limiting inner ray has a
signed angle at infinity \(\delta\in[-\pi,\pi]\) with
\[
       e^{i\delta}=u_j e^{-i\theta_*}.
\]
For each signed angle there is at most one possible limiting inner ray.
Its initial unit direction in the \(w\)-plane is
\(\exp(i\lambda\delta/(1+a))\).
\end{lemma}

\begin{proof}
An inner ray is either the positive ray from \(1\) or stays strictly in
one open half-plane.  At a transverse intersection with the real axis,
reflection of the prefix would give an equally short path with a corner
to a later point.  A tangency at a regular point forces agreement with
the real axis by uniqueness, and the ray aimed along \((0,1)\) cannot
continue through \(0\).  In the upper half-plane \(F\) sends the ray to
\(s e^{i\psi}\) in its metric arclength \(s\), with initial developed
angle \(\psi\in[0,(1+a)\pi]\).  By \eqref{root:primitive} the limiting
angle \(\delta\in[0,\pi]\) exists and \(\psi=\lambda\delta\).
There is no ambiguity modulo \(2\pi\) in these intervals.  The lower
half-plane gives the reflected statement.  The expansion at \(1\) now
gives the claimed initial direction and uniqueness.

To match the angles put \(\sigma=A r^\lambda\) and consider
intermediate times \(s\to0\) with \(s/\sigma\to\infty\).
Then \(\gamma(s)\to0\) by outer compactness, and
\(|\gamma(s)|/r\to\infty\) by the diameter bound and minimality.
Consequently \(B(s)/s\to\lambda\). Indeed the crossing of a
circle of radius \(Mr\), for fixed \(M>3\), takes place by time
\(O_M(\sigma)\), and there \(B=O_M(\sigma)\) by the speed
equation. Integrate \eqref{root:radial} from that crossing to \(s\).
The error in \(B'\) on this interval is \(O(1/M+|\gamma(s)|)\),
and we can then let \(M\to\infty\). Since
\[
 B^k=\frac{\gamma^{k+1-m}(1-t/\gamma)}{P(\gamma)},
\]
the \((k+1-m)\)-st power of the direction of \(\gamma(s)\)
tends to \(P(0)/|P(0)|\). This convergence holds uniformly between
\(M'\sigma\) and a small fixed time \(\varepsilon\), in the sense
that any prescribed accuracy holds for all large \(M'\), all small
\(\varepsilon\) and finally all small \(r\). Otherwise a diagonal
sequence would contradict the intermediate-time limit. Separate the
finitely many possible directions by disjoint small neighborhoods.
Continuity puts the entire passage in just one of them. At the
outer end take the limit of the original rays and then let
\(\varepsilon\downarrow0\). At the inner end take the rescaled
limit and then let \(M'\to\infty\). The directions so obtained
are \(u_j\) and \(e^{i(\theta_*+\delta)}\), proving the assertion.
\end{proof}

We give the local action calculation explicitly.  Besides controlling
the derivatives, it distinguishes the two paths with the same outer
label at an antipodal approach. Near a fixed parameter direction
\(\theta_*\), fix a single lift \(\theta_j\) in \eqref{root:branch}
for each outer label. For each permitted signed angle \(\delta\)
choose a separate lift of the argument of \(t\), with limit
\(\theta_j-\delta\). Put \(\delta_j(\theta)=\theta_j-\theta\) on
that lift, continuing locally even past \(\pi\) or \(-\pi\).
Thus two antipodal choices for one label keep \(h_j\) fixed.

\begin{lemma}\label{root:actions}
In a sufficiently small angular neighborhood of \(\theta_*\) all
minimizing actions, modulo terminal periods \(2\pi i\mathbb Z\), are
drawn from a finite list with one germ for each permitted signed lift.
For \(0<\lambda<1\) these germs satisfy
\begin{align}
 H_j(t)&=H_Q(0)+AD r^\lambda\cos(\lambda\delta_j(\theta))+O(r),
      \label{root:heightpower}\\
 \partial_\theta H_j(t)
   &=AD\lambda r^\lambda\sin(\lambda\delta_j(\theta))+O(r).
      \label{root:derpower}
\end{align}
For \(\lambda=1\), putting \(L_r=\log(1/r)\), they satisfy
\begin{align}
 H_j(t)&=H_Q(0)+a\Re(t h_j(0))L_r+O(r),\label{root:heightlog}\\
 C_j(t)&=a h_j(0)L_r+O(1).\label{root:derlog}
\end{align}
In either case \(|C_j(t)|=O(r^{\lambda-1}(1+L_r))\) with
\(L_r=\log(1/r)\).  For a simple root and an antipodal label, the
actions on the lifts \(+\pi\) and \(-\pi\), in this order, satisfy
\begin{equation}\label{root:residue}
 A_+(t)-A_-(t)=2\pi i\,B(t)\pmod {2\pi i\mathbb Z},\qquad
 B(t)=[z^{-1}]\,h_j(z)(1-t/z)^a=-a h_j(0)t+O(t^2).
\end{equation}
The coefficient is taken on a fixed small circle about zero.
\end{lemma}

\begin{proof}
Write \(d=h_j(0)\), \(h_j(z)=dH(z)\), with the common analytic
unit \(H(z)=(P(0)/P(z))^a\) equal to one at zero.
We need an annular primitive and a primitive at the inner scale.
Here are useful formulas which retain the dependence on the
logarithm. Write \(u=t/z\), \(Z=\log z\), and
\[
 f(z,u)=H(z)(1-u)^a,\qquad
 Y(s)=e^{2\pi i\lambda s}f(e^{2\pi is}z,e^{-2\pi is}u).
\]
For \(\lambda<1\) set \(R=0\) and
\(V=2\pi i\int_0^1Y(s)\,ds/(e^{2\pi i\lambda}-1)\).
For \(\lambda=1\) use
\[
     R=\int_0^1Y(s)\,ds,\qquad
     V=2\pi i\int_0^1sY(s)\,ds.
\]
These functions are analytic in \((z,u)\) on a small disk times
\(|u|<1\). With \(E=\lambda+z\partial_z-u\partial_u\),
differentiation along the rotations gives \(ER=0\),
\(EV=f-R\), by integration by parts. Thus
\[
 U_t(Z)=e^{\lambda Z}(V(z,u)+Z R(z,u))
\]
is a primitive of \(z^{\lambda-1}H(z)(1-t/z)^a\,dz\) on the
logarithmic cover. Also \(e^{\lambda Z}R(z,u)\) is independent
of \(Z\) with \(t\) fixed.

Let \(F_t(1)=0\) and \(F_t'(w)=(w-1)^a w^{-b}H(tw)\) on
a large fixed disk cut along the real axis to the left of \(1\).
Then \(F_0=F\), and the primitives depend holomorphically on \(t\)
by integration near \(1\) and continuation on compact paths.
For \(L=\log t\) the two primitives satisfy
\begin{equation}\label{root:path}
 e^{\lambda L}F_t(w)
 = U_t(L+\log w)+e^{\lambda L}\bigl(D_*(t)-L C_*(t)\bigr)
\end{equation}
on the overlap with \(|w|>1\), using the signed inner argument.
Indeed \(C_*=w^\lambda R(tw,1/w)\) is constant in \(w\), and
differentiation shows the same for
\[
 D_*=F_t(w)-w^\lambda(V(tw,1/w)+\log w\,R(tw,1/w)).
\]
Evaluation at a fixed \(w>1\) shows analyticity of both functions
at zero. For \(\lambda<1\), \(C_*=0\), and \(D_*(0)=-D\)
by \eqref{root:primitive}, since \(V(0,u)=1/\lambda+O(u)\).
For \(\lambda=1\), \(R(0,u)=-au\) by the rotation average,
so \(C_*(0)=-a\). In this case \(tC_*(t)\) is exactly the residue
of \(H(z)(1-t/z)^a\) on a small fixed circle, since the change
in \(U_t\) in one turn is \(2\pi i\,tC_*(t)\).

We next identify the terminal coefficient on the actual ray.
Fix one lift \(\theta_j\) for the outer direction and take \(L\)
with limiting imaginary part \(\theta_j-\delta\). In the outer tube,
at arclength \(s\), the terminal coefficient \(\beta\) satisfies
\[
  \beta=\exp\bigl(K_j(t)+dU_t(Z)-s\bigr).
\]
Here \(K_j\) is analytic at zero and depends only on the outer
label and lift. Indeed continue the logarithm of the outgoing
coordinate asymptotic to \(z\) back through the fixed outer tube.
Its difference from \(dU_t\) on the common regular chart is
constant in the spatial variable, and evaluation at a fixed point
gives \(K_j\). The sign is fixed by increasing time on the ray.
In particular \(\Re K_j(0)=H_Q(0)\), since \(U_0\) tends to
zero at departure.

In the inner chart \(d e^{\lambda L}F_t(w)=cs\) along the ray
for a constant \(c\) of modulus one. Compare at the two times
\(s=\sigma M,2\sigma M\), with \(\sigma=A r^\lambda\).
Both comparisons use the same logarithms and the same \(c\).
Indeed first take \(M\) large so the inner limit is in the
overlap, then take the inner disk large enough for the limiting
arc up to time \(3M\), and finally take \(r\) small. Convergence
at the initial cone and along the regular inner arc keeps the
lift on the prescribed side of the cut. The intermediate-time
comparison of Lemma~\ref{root:lifts} keeps the outer argument in
a small interval about \(\theta_j\) down to both samples, so
\(Z=L+\log w\) there. For a signed angle \(\pm\pi\) the inner
ray at finite positive times is on the specified open side.
Substitution of \eqref{root:path} gives
\[
 \beta=\exp(J_j(t)+s(c-1)),\qquad
 J_j(t)=K_j(t)-d e^{\lambda L}\bigl(D_*(t)-L C_*(t)\bigr).
\]
Dividing the identity at \(2\sigma M\) by that at \(\sigma M\)
gives \(\exp(\sigma M(c-1))=1\). The first sample now gives
\(\beta=\exp J_j(t)\). These calculations use regular chart
overlaps and the departure chart,
so they persist for the continued branch near the given nonzero
parameter. Thus \(-A_j=J_j\) up to a constant in \(2\pi i\mathbb Z\).
The list is exhaustive locally since any sequence escaping it
would admit the inner and outer limits just used.

Taking real parts and differentiating the analytic coefficients
gives \eqref{root:heightpower}--\eqref{root:derlog}. For
\(\lambda=1\) the same fixed outer lift works for both antipodal
branches and \(L_+-L_-=-2\pi i\). Hence
\(A_+-A_-=2\pi i\,d t C_*(t)\) modulo \(2\pi i\mathbb Z\),
as asserted in \eqref{root:residue}.
\end{proof}

\subsection{Comparison with paths of every outer label}

An action computed on a transported path need not itself come from a
minimizer.  To determine the winning labels we need a lower bound for
the height for every canceled departure.

\begin{lemma}\label{root:trial}
For every \(j\) the right side of \eqref{root:heightlog} without the
error term is a lower bound for \(H_Q(t)\) up to \(O(r)\) when
\(\lambda=1\).  For \(0<\lambda<1\) use a shortest signed angular
difference \(\delta\in[-\pi,\pi]\) from \(e^{i\theta}\) to \(u_j\).
Then
\[
      H_Q(t)\ge H_Q(0)+AD r^\lambda\cos(\lambda\delta)
                          -o(r^\lambda)
\]
uniformly in the parameter direction.
\end{lemma}

\begin{proof}
At a simple root join \(t\) to the old ray \(\gamma_j\) at
arclength \(r\) for a cost \(O(r)\) by the small-disk bound.
Write \(v=\gamma_j'(0+)=1/h_j(0)\).
Since \(\gamma_j'(s)^k=P(\gamma_j(s))\) and \(v\ne0\), division
of the difference of the two \(k\)-th powers gives
\(\gamma_j'(s)=v+O(s)\) and hence
\(\gamma_j(s)=vs+O(s^2)\). On the remaining old ray use
\[
 |1-u|^{1/k}\le 1-\Re(u)/k+|u|^2/(2k),
 \qquad u=t/\gamma_j(s),
\]
by concavity of the power \(1/(2k)\). Integrating from \(r\) to
a fixed small positive time gives a length correction bounded by
\(-a\Re(t h_j(0))L_r+O(r)\), since
\(\int_r^\infty r^2s^{-2}\,ds=r\). On the outer part the
correction is \(O(r)\) by exponential escape, and the two end
normalizations differ by \(o(1)\) at infinity. This proves the
simple-root estimate.

For \(\lambda<1\) write \(d_{\rm in}\) for the distance in
\eqref{root:inner}. A shortest segment from \(1\) to a nonreal
point \(w\) exists by properness and misses the positive tip \(0\).
Its interior stays in one open half-plane. Indeed, at a real
interior point the segment and its reflection would meet at
the same time. Splicing their initial parts preserves the length,
so the tangents must agree and uniqueness would force the endpoint
to be real. The primitive \(F\) therefore maps the segment to a
straight segment from zero. Consequently \(d_{\rm in}(1,w)=|F(w)|\),
also on the boundary by continuity. Uniformly for
\(-\pi\le\delta\le\pi\), \eqref{root:primitive} now gives
\[
 d_{\rm in}(1,R e^{i\delta})=R^\lambda/\lambda
 -D\cos(\lambda\delta)+o(1)\qquad (R\to\infty).
\]

Let \(\sigma=A r^\lambda\) and join the old unit-speed ray
\(\gamma_j\) at time \(s_R=\sigma R^\lambda/\lambda\).
For fixed \(R\), the difference between the scaled endpoint
and \(R e^{i\delta}\) tends uniformly to zero by the initial
direction and \(|\gamma_j(s)|^\lambda\sim \lambda s/A\).
The relevant inner segments lie in a common compact disk by
properness. The joining cost is thus at most
\(\sigma(d_{\rm in}(1,R e^{i\delta})+o(1))\) as \(r\to0\).
On the remaining old ray we have
\(1/|\gamma_j(s)|\le C s^{-1/\lambda}\) by the same initial
estimate and exponential escape at infinity. Hence, for large \(R\),
the change of length there is at most
\[
 C r\int_{s_R}^{\infty}s^{-1/\lambda}\,ds
     =O(\sigma R^{\lambda-1}).
\]
Subtract the discarded length \(s_R\), let \(r\to0\) for fixed
\(R\), then let \(R\to\infty\). This proves the asserted bound.
\end{proof}

\subsection{Counting the incident arcs}

Figure~\ref{fig:hst-root} compares a transition between signed lifts
of one label with transitions between adjacent labels.

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (0,2.30) {One direction, $d_0=1$};
  \draw[hst fine] (0,0) circle(1.50);
  \draw[hstInk,line width=.94pt,->] (0,0)--(1.50,0);
  \node[right=2pt] at (1.50,0) {$u_1$};
  \draw[hst main,dashed] (0,0)--(-1.50,0);
  \fill[hstOcean] (-1.50,0) circle(2.4pt);
  \node[left=3pt,text=hstOcean] at (-1.50,0) {$-u_1$};
  \draw[hst alt,->] (160:1.08) arc(160:20:1.08);
  \draw[hst alt,->] (-160:1.08) arc(-160:-20:1.08);
  \node at (0,.68) {$-\pi$};
  \node at (0,-.68) {$+\pi$};
  \node[hst root] at (0,0) {};
  \node[hst note] at (0,-2.11) {One transition at the antipode};
  \begin{scope}[xshift=7.30cm]
    \node[hst head] at (0,2.30) {Three directions, $d_0=3$};
    \draw[hst fine] (0,0) circle(1.50);
    \foreach \a/\j in {60/1,180/2,300/3}{
      \draw[hstInk,line width=.94pt,->] (0,0)--(\a:1.50);
      \node at (\a:1.87) {$u_\j$};
      \draw[hst main,dashed] (0,0)--({\a-60}:1.50);
      \fill[hstOcean] ({\a-60}:1.50) circle(2.4pt);
    }
    \draw[hst alt,->] (5:1.11) arc(5:57:1.11);
    \draw[hst alt,->] (-5:1.11) arc(-5:-57:1.11);
    \node[right=3pt,text=hstOcean] at (1.50,0) {midpoint};
    \node[hst root] at (0,0) {};
    \node[hst note] at (0,-2.11) {One transition per gap};
  \end{scope}
\end{tikzpicture}
\caption{Limiting directions at a leading root translated to $0$.
Radial arrows give the initial directions of the shortest rays after
cancellation. Dots mark limiting directions of incident half-arcs.
Curved arrows show signed angles from a transition direction to
the competing ray directions. When $d_0=1$, the two signed lifts at the antipode share
one outer label. For $d_0>1$, adjacent labels compete at each gap midpoint.}
\label{fig:hst-root}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{root:theorem}]
We have already proved continuity and the absence of atoms.
For \(d_0\ge2\), Lemmas~\ref{root:actions} and~\ref{root:trial} imply
that a limiting winning label minimizes circular distance from
\(e^{i\theta_*}\) to the \(u_j\).  Indeed both \(\cos(\lambda s)\)
and \(\cos s\) decrease strictly on \(0\le s\le\pi\).  At a simple root
one uses \(rL_r\) as the comparison scale.  Each direction wins on an
interval of positive length.  The transition directions are exactly
the midpoints of the circular gaps between consecutive directions.
At each midpoint only the two adjacent labels compete, at equal
distance strictly less than \(\pi\).  The description includes the
two gaps when \(d_0=2\).

Two distinct minimizers with the same outer label along a sequence
would require two distinct signed lifts by Lemma~\ref{root:lifts}
and separation of the inner directions.  This is possible only at
the antipode, where that label loses strictly to another label.
Thus for all sufficiently small \(r\) no such pair occurs.  Outside
fixed narrow disjoint transition intervals the winning label is
unique and agrees with the closest direction.  Within each interval
only its two adjacent labels are possible.  These uniform statements
follow by taking convergent subsequences of any contrary examples.

Near a transition let \(i\) precede \(j\) counterclockwise.  At the
midpoint, the signed differences for \(i,j\) are respectively
negative and positive.  Formula \eqref{root:derpower} gives
\(\partial_\theta(H_j-H_i)>0\) in a sufficiently small interval for
all small \(r\).  For \(\lambda=1\) the same sign follows from
\eqref{root:derlog} and \(\partial_\theta H_j=\Re(i t C_j)\).
When the minimizer is unique its outer label is locally constant by
continuity in the regular tubes. At a tie the local maximum rule therefore switches from \(i\) to
\(j\) as \(\theta\) increases.  There is precisely one switch, since
the labels on the two sides differ and a reverse switch is impossible.
The nonzero angular derivative and the real analytic implicit function
theorem give a single analytic arc parametrized by the radius on
\(0<r<r_0\) for some \(r_0>0\).  Its direction tends to the midpoint.

Suppose instead that \(d_0=1\).  All ties near zero must approach the
antipodal direction by Lemma~\ref{root:lifts}.  In a small interval
about this direction there are just two possible lifted labels,
with signed differences near \(+\pi\) and \(-\pi\).  These are
separated by their distinct initial directions.  More explicitly,
choose disjoint neighborhoods of the two limiting directions at
\(w=1\), each of angular diameter less than \(2\pi/N\).  Compactness
and Lemma~\ref{root:lifts} place every minimizer in one of these
neighborhoods after shrinking the interval and \(r_0\), with at most
one minimizer in each. A unique winner keeps its signed label locally
by separation of these direction neighborhoods. For \(\lambda<1\),
\(\partial_\theta(H_+-H_-)\) has strictly positive leading
coefficient at the antipode by \(\sin(\lambda\pi)>0\) in
\eqref{root:derpower}.  For \(\lambda=1\), \eqref{root:residue} gives
\[
    \partial_\theta(H_+-H_-)
           =-2\pi a\Re(t h_1(0))+O(r^2)>0
\]
there and throughout a sufficiently small angular interval.  Hence at
most one switch is possible on a small circle.  There must be one.
Indeed the initial direction divided by \(t/|t|\) has
imaginary part of opposite signs at the two ends of the interval
by Lemma~\ref{root:lifts}. Shrink the interval first, and then
the radius, so that neither possible neighborhood of directions
meets the real axis. Uniqueness throughout would now contradict
continuity of the initial direction. Again the implicit function theorem
gives one analytic half-arc with the stated limiting direction.  In
the simple-root case \eqref{root:residue} also gives limiting density
\(a|P(0)|^{-a}\) on that arc.

It follows in both cases that exactly \(d_0\) arcs reach zero and
there are no other ties in a sufficiently small punctured disk.
This proves that each leading root belongs to the support, with
local degree given by the number of rays after cancellation.
Each root arc meets every sufficiently small circle
once, and the total variation of the terminal angle on the regular
portions of that circle is \(O(r^\lambda(1+L_r))=o(1)\) by
Lemma~\ref{root:actions}.

Finally, if \(d_0\ge2\), the winning labels on increasing the parameter
angle follow the cyclic order of the canceled rays.  The corresponding
terminal angles converge to the distinct terminal angles of those rays.
Each outward incidence in \eqref{root:winding} therefore contributes
the positive gap from one such terminal angle to the next divided by
\(2\pi\).  These contributions sum to one.  For \(d_0=1\) the terminal
angles coalesce.  On the outgoing edge, \(db_e=-d\mu_Q\) by the
ordinary jump formula, since
\(b_e=-\Im(A_i-A_j)/(2\pi)\) modulo integers.  Hence the initial limit
is positive and at most one.  Coalescence forces it to be one.
This proves \(q_\xi=1\) in every case.

For the generic assertion, fix the other \(k\) distinct roots
with monic polynomial \(P\), and put \(Q_t=(z-t)P\).
Cancellation leaves the fixed density \(|P|^{-1/k}\).
The value assigned at a single point does not affect length,
since an absolutely continuous curve has velocity zero almost
everywhere on a given level set. The normalized height at the
end is fixed too. Hence \(H(t)=H_{Q_t}(t)\) is 1-Lipschitz for
this distance by the triangle inequality. Off the roots of \(P\)
it is locally Lipschitz in Euclidean coordinates. At a point of
differentiability, comparison along straight segments gives
\(\|dH_t\|\le |P(t)|^{-1/k}\). Along any minimizing ray
\(H(\gamma(s))=H(t)+s\). Its initial velocity \(v\) therefore
satisfies \(dH_t(v)=1\) and \(v^k=P(t)\). Two distinct such
velocities would have a midpoint of strictly smaller norm with
the same derivative value. Thus the initial velocity, and hence
the ray, is unique almost everywhere by Rademacher's theorem.

Uniqueness also persists as all the distinct roots move.
For a common short time the rays stay near the regular start
and \((\gamma')^k=P(\gamma)\). Choose one local \(k\)-th root
near the original value of \(P(t)\). The ratio of the velocity
to this branch evaluated along the ray is a constant root of
unity. Distinct initial rays have distinct constants. Compactness
and convergence of velocities at a fixed short positive time
therefore prevent two such rays from converging to the same ray.
Fubini's theorem and a finite union over the distinguished label
give an open set of full measure, hence a dense one, on which
all the leading roots are leaves.
\end{proof}
\section{From local branching to a polygon of periods}\label{sec:transfer}

\subsection{A criterion for connectedness}
\begin{lemma}\label{mass}
Let a finite graph have vertex set $V$ and edge set $E$, initially
allowing loops and parallel edges. Assign a nonnegative number to each
end of each edge, counting both ends of a loop. Suppose the numbers
at each vertex sum to one and those on an edge $e$ sum to $1+m_e$,
where $m_e>0$ and $\sum_e m_e=1$. Then the graph is a tree.
\end{lemma}
\begin{proof}
Summing over all ends gives $|V|=|E|+1$. For a nonempty subset
$S\subseteq V$, write $E(S)$ for the edges with both ends in $S$.
If $E(S)$ is nonempty, then
\[
 |E(S)|<\sum_{e\in E(S)}(1+m_e)\le |S|.
\]
The last inequality counts the ends in $S$ and discards the
nonnegative contributions from edges leaving $S$. Thus $|E(S)|<|S|$
even when $E(S)$ is empty. Taking the vertices of a cycle would
contradict this inequality, including for a loop or two parallel
edges. If a partition into two nonempty sets had no crossing edge,
applying the inequality to both sets would give $|E|\le |V|-2$.
Hence the graph is connected.
\end{proof}

\subsection{The cycle count}
At a nonroot tie order the rays counterclockwise in the flat cone.
The sign we need is
\begin{equation}\label{orientation}
     \Im\big(\overline{C_j-C_i}(C_l-C_i)\big)<0
                  \qquad\text{for every cyclic triple }i,j,l .
\end{equation}
Here complex derivatives represent the \emph{conjugates} of planar
gradients. Suppose for the moment that \eqref{orientation} holds.
Let \(F_i=-A_i\) so \(F_i'=C_i\). For each ordered pair use
\[
 w=F_i-F_j-(F_i-F_j)(t),\qquad z=G(w)
\]
as a chart and its inverse by Corollary~\ref{separation}.
The locus of equal real parts is \(z=G(is)\) for real \(s\).
The derivative at zero of \(\Re(F_l-F_i)(G(is))\) is
\[
            \Im\frac{C_l-C_i}{C_j-C_i}.
\]
For \(s>0\) small all other branches lie strictly below the pair
exactly when \(j\) immediately follows \(i\) in cyclic order.
Indeed each other label in the gap from \(i\) to \(j\) gives a
positive derivative and each label in the complementary gap a
negative one by \eqref{orientation}. For \(s<0\) interchange
\(i,j\). This gives one analytic half-arc for each directed
adjacency, including two half-arcs when \(d=2\).
There are only finitely many pairs, so the same neighborhood
works for them all.

These charts and those of Theorem~\ref{root:theorem} cover the compact
support by neighborhoods consisting of finitely many arms meeting
at their center. Truncate each arm at an ordinary point in its chart.
The center and the arms without their outer endpoints still form a
relative neighborhood of the center. Choose a finite subcover.
Mark the centers and outer endpoints of these charts and cut
each arm at every marked point on it. Each resulting open subarc is
connected and relatively open in the support minus the marks. It is
also closed there because its only missing endpoints are marked.
Thus two such subarcs coincide or are disjoint. They form the open
edges of a finite embedded graph, and every point of an open edge
is an ordinary two-branch point.

The terminal angles have the same counterclockwise order as the
departures. As one crosses each outward incidence counterclockwise,
the winner changes from the right branch to the left branch. The
positive limiting gaps in \eqref{root:winding} therefore add to one
in units of $2\pi$, including at an ordinary subdivision point.
Together with Theorem~\ref{root:theorem} this gives $q_v=1$ at every
vertex. For an edge $e$ from $v$ to $w$ we have
\[
 db_e=-d\mu_Q\quad\text{by \eqref{jump}},\qquad
 b_{ve}+b_{we}=1+\mu_Q(e)
\]
because reversal replaces $b_e$ by $1-b_e$. Both limits exist by
monotonicity and are nonnegative. Every open edge has positive mass by
\eqref{jump}, and the masses sum to one since the vertices have no
atoms. Lemma~\ref{mass} now gives connectedness and rules out cycles.
In particular
\begin{equation}\label{count}
   |V|=\sum_v q_v=|E|+1,\qquad
       \dim H_1(T_Q;\R)=|E|-|V|+1=0 .
\end{equation}
As a consequence, any simple polygonal loop in the complement encloses
either all $N$ roots counted with multiplicity and mass one, or no
roots and mass zero. Indeed its interior and exterior cannot separate
the connected support, which contains all roots. This completes the
reduction of the tree assertion to \eqref{orientation}.

\subsection{Why a strict test on full ties suffices}
\begin{proposition}\label{transfer}
If \eqref{orientation} holds at every full tie with simple roots,
it holds at every nonroot tie of a noncollinear configuration.
\end{proposition}
\begin{proof}
First use the simple-root projective space from Lemma~\ref{full}.
Mark three minimizing rays in cyclic order starting with a gap of
at least two roots, counted up to the second marked ray. The marking
has finitely many choices locally and is closed over compact sets
off the divisor by Lemma~\ref{localmax} and separation of the initial
labels. The ratio $R$ in Corollary~\ref{separation} is invariant under
scaling and locally a restriction of a holomorphic function. Its
imaginary part has the sign in \eqref{orientation}, unchanged by
cyclically reordering the triple.

Suppose a marked point satisfies \(\Im R\ge0\). On all such
points maximize
\[
                 B(x)\exp(M\Im R)
\]
with \(B\) from Lemma~\ref{full}. On the normalized sphere
\(\|x\|_\infty=1\) we can compactify the marked set by admitting
all ratios of modulus at most \(B_k\) and nonnegative imaginary
part on the divisor. The objective vanishes there, hence the
maximum is attained off the divisor. If \(\Im R>0\) somewhere,
choose \(M\) so large that the value there exceeds
\(\max B\). Then \(\Im R>0\) at the maximum. Otherwise take
\(M=0\).

On the local complex fiber where all \(d\) active actions are fixed,
the marks persist by Lemma~\ref{localmax} and \(H\) is constant.
In the first case the strict inequality persists near the maximum.
In the second, \(\Im R\le0\) on the fiber and equality at the center
forces equality locally by the maximum principle. In both cases
the holomorphic vector
\(e^{-iMR(x)}P_0(x)x\) attains a local maximum of its norm on
the fiber, so is locally constant. All points of the fiber near
the maximum are thus proportional. By scaling invariance \(B\) is
constant there, and with \(H\) fixed so is \(\|P_0(x)x\|_2\).
The argument of Lemma~\ref{full} gives \(d=N\), contradicting
strictness at a full tie.

For repeated roots take an initial velocity distinct at every
label in each cluster. Add a common correction in each cluster
so that all active action differentials vanish. Such corrections
exist by the rank calculation in the center variables before
taking the scaling quotient. All actions are holomorphic in the
individual root positions in their regular tubes.
By the holomorphic implicit function theorem there is a disk in
the common level fiber with this velocity. At every sufficiently
small nonzero parameter the roots are simple, and the marks
persist along the disk. Thus \(\Im R<0\) off the center and
the maximum principle gives the same strict sign at the center.
\end{proof}

\subsection{The two integrals at a full tie}
Translate the apex to $0$ and use any uniformizing coordinate $z$
with the end at infinity. Number seams $0,\ldots,N-1$ counterclockwise,
sector $j$ between seams $j$ and $j+1$. Its axis $\gamma_j$ is the
oblique side of \eqref{halfstrip} from the apex to the tip. Put
\begin{equation}\label{seam}
 S_j=\int_{\text{seam }j}\frac{ds}{z},\qquad
 I_j=\int_{\gamma_j}\frac{ds}{z},\qquad
 S_{j+1}-S_j=-2i\sin(\pi/k)\,I_j .
\end{equation}
All integrals converge. At the apex $1/z=O(s^{-k/N})$, and at the
end it decreases exponentially. To prove the identity deform the
bottom seam in each half-sector to the axis followed by the upper
horizontal side, integrating $(1/z)\,dw$ in the oriented Euclidean
coordinate $w$ pointing along that seam. Truncate at a large common
\(X\). In each chart cut off the apex along the chord from
\(\varepsilon\) to \(\varepsilon\ell_j e^{\pm i\pi/k}\).
Its integral tends to zero by the same apex bound, and
\(1/z\) is regular at the tip in the interior of each half-sector
and continuous up to that corner. The far vertical integral tends to zero,
and the two upper horizontal integrals cancel on subtraction. The
axis factors are $e^{i\pi/k}$ and $e^{-i\pi/k}$, respectively.
This proves the sign in \eqref{seam}. In the original translated
coordinate $C_j=a S_j$ by \eqref{action}. Changing the common scale
multiplies the list by a single nonzero complex number and preserves
all orientations. The next two sections therefore prove precisely
the full-tie hypothesis of Proposition~\ref{transfer}.

Figure~\ref{fig:hst-polygon} shows the order of the seams and the
required order of the period vertices.

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (0,2.44) {Seams in the $z$-plane};
  \fill[hstOcean!8] (0,0)--(0:1.65) arc(0:72:1.65)--cycle;
  \foreach \n in {0,...,4}{
    \draw[->,hst fine] (0,0)--({72*\n}:1.69);
    \node at ({72*\n}:1.97) {$\n$};
  }
  \draw[hst main] (0,0)--(36:1.30);
  \node[hst root] at (36:1.30) {};
  \node[text=hstOcean] at (54:1.12) {$\gamma_0$};
  \node[hst dot] at (0,0) {};
  \draw[hst alt,->] (105:1.28) arc(105:136:1.28);
  \node[hst note] at (0,-2.43) {Counterclockwise labels};
  \node at (4.29,.42) {$S_1-S_0=-2i\sin(\pi/k)\,I_0$};
  \node at (4.29,-.39) {$C_j=a S_j$};
  \begin{scope}[xshift=8.59cm]
    \node[hst head] at (0,2.44) {Seam periods};
    \foreach \n in {0,...,4} {
      \coordinate (V\n) at ({-72*\n}:1.64);
      \node at ({-72*\n}:2.045) {$S_{\n}$};
    }
    \fill[hstSlate!5] (V0)--(V1)--(V2)--(V3)--(V4)--cycle;
    \foreach \m/\n in {1/2,2/3,3/4,4/0}{
      \draw[draw=hstInk,line width=.80pt,->,shorten >=3pt] (V\m)--(V\n);
    }
    \draw[hst main,line width=1.7pt,->,shorten >=3pt] (V0)--(V1);
    \foreach \n in {0,...,4} \node[hst dot] at (V\n) {};
    \draw[hst alt,->] (-105:1.00) arc(-105:-136:1.00);
    \node[hst note] at (0,-2.43) {Clockwise vertices};
  \end{scope}
\end{tikzpicture}
\caption{The orientation test at a full tie, drawn schematically for
$k=4$. The axis $\gamma_0$ between seams $0$ and $1$ determines the
directed side from $S_0$ to $S_1$. The formula $C_j=aS_j$ uses the original
translated coordinate. Regular spacing is for illustration only.}
\label{fig:hst-polygon}
\end{figure}

In both sections we may prescribe the length ratios arbitrarily.
Indeed \(L_j=2\ell_j\sin(\pi/k)\) by \eqref{halfstrip}. Normalize
the widths to sum to \(2\pi\) and apply Lemma~\ref{glue}.
Reversing this normalization multiplies all the arclength integrals
by a common positive factor, leaving signs and turns unchanged.
We use normalized lengths in the proofs.
\begingroup
\section{The full-tie polygon in orders three and four}
\label{low:section}

Let $k\in\{3,4\}$, $N=k+1$, $a=1/k$, $\alpha=\pi/k$ and
$\lambda=e^{2i\alpha}$. Consider the glued sectors of positive axis
lengths $\ell_j$. Their tips in the uniformizing plane are denoted by
$X_j$, the common apex is at $0$ and the cylindrical end is at infinity.
Number the sectors counterclockwise, with sector $j$ between seams $j$
and $j+1$.

\begin{theorem}\label{low:main}
For every choice of the lengths,
\[
                  \Im(\overline{I_j}I_{j+1})<0
                  \qquad (j\bmod N).
\]
The vertices $S_0,\ldots,S_{N-1}$ form a strictly convex polygon in
clockwise order. In particular
$\Im(\overline{S_j-S_i}(S_l-S_i))<0$ for every cyclically ordered
triple $i,j,l$.
\end{theorem}

The two differentials
\begin{equation}\label{low:forms}
 \omega=z^a\prod_{j=0}^{N-1}(1-z/X_j)^{-a}\,dz,
            \qquad \eta=\omega/z
\end{equation}
play different roles. The periods of $\omega$ constrain how an axis
can move relative to the radial segments in the uniformizing plane.
The desired signs are then obtained from the periods of $\eta$ on
those segments, allowing a change of cuts in order four.

\subsection{The axes, their periods and variation of the lengths}

The metric is a constant multiple of $|\omega|$. Indeed, in the
uniformizing plane its density is $|y|$ with
$y^k=z/\prod_j(z-X_j)$, whereas
$(\omega/dz)^k=\bigl(\prod_j(-X_j)\bigr)y^k$ by \eqref{low:forms}.
Choose the factors in the
product to be one at zero and lift the initial arguments of the axes
in cyclic order. If $W_j,F_j$ are the integrals of $\omega,\eta$ on
the axes from the apex to the tips, then for some common $c\ne0$,
\begin{equation}\label{low:actual}
        W_j=c\lambda^j\ell_j,\qquad F_j=c\lambda^j I_j .
\end{equation}
In fact the axes are straight in the developed cone and successive
initial directions there differ by $2\alpha$. Increasing the initial
argument lift by $2\pi$ multiplies each integral by $\lambda$, in
agreement with $\lambda^N=\lambda$.

\begin{lemma}\label{low:hull}
The origin lies in the interior of the convex hull of the tips.
In particular no gap in their radial order is as large as $\pi$.
\end{lemma}

\begin{proof}
Parametrize each axis by the fraction \(s\) of its length and put
\[
 F(z)=\sum_j\ell_j\int_0^1\frac{ds}{z-\gamma_j(s)}.
\]
For an interior point \(z=A(w)\) of any half-sector in the
uniformizing plane we have
\[
             F(z)=\frac{\pi}{\sin\alpha}\frac1{A'(w)}.
\]
Indeed, integrate \(d\xi/(A(\xi)-z)\) around all the half-sectors,
with the corresponding map in each. Truncation at a common large
abscissa has vanishing cost at the end. The paired horizontal
segments cancel. The sloping sides give \(2i\sin\alpha\, F(z)\),
since they are traversed with factors \(-e^{i\alpha}\) and
\(e^{-i\alpha}\) and the kernel has the opposite sign. The only
residue is \(1/A'(w)\).

If an axis leaves the convex hull of the tips, a disk contains
all the tips and misses a point on an axis, by strict separation.
Enlarge it concentrically until it contains all axes and choose a
contact \(p\). It is neither a tip nor the apex. Indeed the equally
spaced initial directions at zero have a positive projection in
every nonzero direction for at least one axis. Thus
\(p=\gamma_j(t)\), \(0<t<1\). With center \(c\), \(n=p-c\) and
\(v=\gamma_j'(t)\), tangency gives \(\Re(n/v)=0\).
The two maps extend conformally at the open sloping sides.
Writing \(T=\ell_j e^{i\alpha}\), their derivatives there are
\(v/T\) and \(v/\bar T\). Consequently the two normal limits of
\(F\) are \(\pi T/(v\sin\alpha)\) and \(\pi\bar T/(v\sin\alpha)\).
It follows that
\[
        \lim_{\varepsilon\downarrow0}
        \Re\{n[F(p+\varepsilon n)+F(p-\varepsilon n)]\}=0.
\]

On the other hand, set \(d=p-\gamma_i(s)\), \(D=|d|^2\),
\(x=\Re(\bar n d)\) and \(N_0=|n|^2\). Disk containment gives
\(2x\ge D\). Also \(|x|\le CD\) on the axes by compactness and
the second-order Taylor estimate at the contact, where the
velocity is nonzero and tangent. The paired real kernel is
\[
 \frac{2x(D-\varepsilon^2 N_0)}
 {(D+\varepsilon^2N_0)^2-4\varepsilon^2x^2}.
\]
For \(4\varepsilon C\le1\) both denominator factors are at least
\((D+\varepsilon^2 N_0)/2\), so its modulus is bounded by \(8C\).
The limit is \(2x/D\ge1\) where \(d\ne0\), including near every
initial point, and zero where \(d=0\). Dominated convergence gives
a strictly positive limit, a contradiction. Thus the hull contains
all axes, and their initial directions put zero in its interior.
\end{proof}

We interpolate linearly from equal lengths, rescaling at each
parameter \(t\in[0,1]\) by a common positive factor to keep the sum
of the widths \(2\pi\). Denote the resulting lengths by \(L_j(t)\).
To see the dependence of the marked seams, first fix the initial
terminal coefficient at one and prescribe the successive angle
gaps \(2\sin(\alpha)L_j(t)\). Lemma~\ref{glue} realizes the
resulting distinct terminal points continuously in the polynomial
coefficients. For any sequence of parameters tending to a limit,
compactness gives subsequential limits of the corresponding rays.
Continuity of the terminal coefficient identifies each limiting ray
uniquely. Thus the seams are jointly continuous in the parameter
and arclength, without a separate choice of labels for the roots.

At equal lengths, rotation by \(2\pi/N\) and cyclic relabelling
produce the same normalized fan by uniqueness in Lemma~\ref{glue}.
The axes and tips rotate accordingly, so the polynomial in the
uniformizing plane is \(Q(z)=z^N-X_0^N\).
For an axis \(u(s)\) parametrized by the fraction of its length
\(\ell\), the straight side in the flat coordinate gives
\(u(u')^k=-\ell^k Q(u)\). Thus \(p=u/u'\) tends to zero at the
apex, and differentiation gives
\[
                        p'=\frac{k+1}{k}(1+\ell^k p^k).
\]
By uniqueness for this polynomial equation, \(p=\bar p\).
It follows that \(\bar u/u\) is constant, and continuity and
nonvanishing give \(u(s)/u(1)>0\) for \(0<s<1\). All the axes
are therefore radial with the same fractional parametrization.

Here is why the axes also vary continuously, up to both ends.
Divide an upper half-sector by \(L_j(t)\) and intersect its interior
with the disk of radius two about zero. This gives a fixed bounded
convex domain. Write \(F\) for the inverse flat coordinate on it at
parameter \(t\), including the rescaling. Thus \(F(0)=0\), and
\[
 |F||F'|^k=L_j(t)^k\prod_i|F-X_i|.
\]
For \(m=2,3\) this implies
\(|(F^m)'|\le C(1+|F^m|)\) with a uniform \(C\). Integrate along
chords from points near zero where \(|F|\le1\). Gr\"onwall's
inequality gives a uniform bound, hence a uniform Lipschitz bound
for each power up to the boundary. Along any convergent sequence
of parameters take a subsequence converging uniformly for both
powers. The limiting functions are holomorphic inside and agree
with the two powers at the limiting parameter on the open lower
side, by seam continuity. The differences extend by zero across
that side, hence vanish by the identity theorem. This proves joint
continuity of the two powers, and therefore of \(F\), by division
where \(F^2\ne0\) and by the modulus where \(F^2=0\). In particular the tips vary
continuously. We can now rescale to \(X_0=1\) along the path.

For the axis \(g(t,s)=F(se^{i\alpha})\) let \(V=\partial_s g\)
on \(0<s<1\). The equation for the inverse chart continues to the
open oblique side and makes \(V^k\) jointly continuous and nonzero.
Choose a continuous \(k\)-th root \(R\) on the parameter strip.
At each time \(V/R\) is constant along the axis. For fixed
\(0<c<d<1\) it equals
\[
 \frac{g(t,d)-g(t,c)}{\int_c^d R(t,s)\,ds},
\]
with nonzero denominator by injectivity. Thus the velocities and
the lifts of the differential, determined by the constant
developed velocities divided by \(V\), are jointly continuous
away from the endpoints.

\begin{lemma}\label{low:contacts}
There are only finitely many parameters on this path at which two
tips have the same direction from zero.
\end{lemma}

\begin{proof}
For this proof take \(y^k=z/\prod_j(z-X_j)\). The periods of
\(y\,dz\) differ from those of \(\omega\) by a common factor.
At any fixed configuration on the path write \(W(c)\) for the vector
of these periods when the arms and tips move together by
\[
 m_c(z)=z+\sum_{n=0}^k c_n z^{n+1}.
\]
The tip positions are local coordinates in \(c\) by the Vandermonde
determinant and \(X_j\ne0\). On a disk containing the arms the
pullback of the new form is the old form multiplied by
\[
 m_c'(z)\left(\frac{m_c(z)}{z}\right)^a
 \prod_j\left(\frac{m_c(z)-m_c(X_j)}{z-X_j}\right)^{-a}.
\]
All quotients extend polynomially, and the factors are close to one
on the closed disk for small \(c\). Thus \(W(c)\) is holomorphic,
with differentiation valid up to the tips. These are the periods of
the nearby transported arms by continuity of the marked star and
local exactness at the endpoints.

We claim that \(W(0)\) and the image of \(W'(0)\) span
\(\mathbb C^N\). Suppose a linear functional \(L\) kills all these
vectors. For the variation \(z\mapsto z+\tau z^{n+1}\), differentiation
multiplies the old form by
\[
 P_n(z)=(n+1)z^n+a\left(z^n-\sum_j\sum_{r=0}^n z^r X_j^{n-r}\right).
\]
This holds for every \(n\ge0\). For \(n>k\) interpolate \(z^{n+1}\)
at the tips by a polynomial of degree at most \(k+1\) vanishing
at zero. The difference fixes all tips and hence has zero period
variation. Thus \(L\) kills the vectors of integrals of
\(P_n y\,dz\) for every \(n\). Since \(P_0=0\) and \(P_n\) has
leading term \(n z^n\) for \(n>0\), it also kills all vectors
of integrals of \(z^n y\,dz\).

This last relation for all \(n\) is closed along the path by
continuity. It is open as well. In the pullback formula multiply
the holomorphic factor by \(m_c(z)^n\) and approximate uniformly
on the arms by Taylor polynomials. The same \(L\) still annihilates
each resulting vector. A common change of sheet does not affect
this conclusion. At equal lengths the moment vectors have entries
\(b_n d_j X_j^n\) with \(b_n>0\) and \(d_j\ne0\), by radial symmetry.
The first \(N\) vectors form a basis by Vandermonde, proving the claim.

Finally set \(H(c)=m_c(1)W(c)/W_0(c)\). Scaling leaves \(W\)
unchanged, so the derivative in the \(c_0\) direction is
\(W(0)/W_0(0)\). A functional annihilating \(H'(0)\) therefore
kills both \(W(0)\) and the image of \(W'(0)\). Hence \(H'(0)\)
is invertible. For nearby configurations normalized by \(X_0=1\),
the entries of \(H\) are \(\lambda^j\ell_j/\ell_0\) by
\eqref{low:actual}. Applying the local inverse and evaluating
\(m_c(X_j)\) proves real analytic dependence, including at the
endpoints of the interpolation. Each
function $|X_j/|X_j|-X_l/|X_l||^2$ for $j\ne l$ is real analytic
and initially positive. Its zeros on the compact interval are finite.
\end{proof}

\subsection{An angular inequality for radial periods}

For now consider arbitrary distinct nonzero points of strictly
increasing lifted arguments $\vartheta_j$ in one turn. Let
$W_j^r,F_j^r$ be the straight radial integrals of \eqref{low:forms},
with $z^a$ determined by the chosen lift. Set
$R_j=\lambda^{-j}F_j^r$. This is cyclic up to a common factor on
changing the starting label. On any consecutive pair define
\begin{equation}\label{low:exchange}
 \begin{aligned}
       T^+(v,w)&=(\lambda w,\ v+(1-\lambda)w),\\
       T^-(v,w)&=((1-\lambda^{-1})v+w,\ \lambda^{-1}v).
 \end{aligned}
\end{equation}
These operations are inverse to one another and preserve the pair sum.

\begin{lemma}\label{low:angular}
Suppose every gap between successive directions is at most $\pi$.
In orders three and four every adjacent pair $(v,w)$ in $R$ satisfies
$\Im(\bar v w)<0$. In order four the same is true after applying
either operation in \eqref{low:exchange} at any one position.
Coincident directions are allowed as limits with a specified order
of approach and distinct points.
\end{lemma}

\begin{proof}
We first bound the allowable branch of the turn angle. On a closed
list $V$ put
\[
        \mathcal D(V)=-2\Im\sum_{j<l}\bar V_j V_l
                        -\cot\alpha\sum_j |V_j|^2 .
\]
For the radial list we have
\begin{equation}\label{low:area}
       \sum_j R_j=0,\qquad
       \sin^2\alpha\,\mathcal D(R)
               =\int_{\mathbb C}|\eta/dz|^2\,dx\,dy>0.
\end{equation}
Use the sectors between consecutive rays, separating the shores
even when two angles coincide. In the logarithmic coordinate
\(\zeta=x+iy\), write \(\eta=F(\zeta)d\zeta\) and
\(S(\zeta)=-\int_x^\infty F(t+iy)\,dt\).
Then \(S'=F\) in the interior. On \(c<y<d\) Green's formula gives
\[
 2\int_{c<y<d}|F|^2\,dx\,dy
  =\Im\left(\int_{y=c}\bar S F\,dx-\int_{y=d}\bar S F\,dx\right)
\]
with both lines oriented to the right. Apply it first on rectangles
with \(x=\pm n\) and the horizontal sides at distance
\((d-c)/(n+3)\) from the boundaries. The tails of \(F\) are
uniformly \(O(e^{x/k})\) at the left and \(O(e^{-x})\) at the
right. On bounded intervals each point has at most one singular
factor, and \(|1-e^{\zeta-q_j}|\ge |1-e^{x-\Re q_j}|\) with
\(q_j=\log|X_j|+i\vartheta_j\). A constant times
\(1+\sum_j|x-\Re q_j|^{-1/k}\) thus dominates \(|F|\) up to
a null set in \(x\). This bounds \(S\) and justifies passage to the
shore integrals. A sector of width zero has equal boundary terms.

Let \(P_j\) be the value of the primitive at the copy of the
origin clockwise of cut \(j\). Its increments from the origin
on the two shores are \(J_j\) and \(\lambda^{-1}J_j\), with
\(J_j\) ending at \(R_j\). Indeed the two determinations coincide
beyond the tip and the turn around it has exponent \(-a\).
Thus \(P_{j+1}-P_j=(1-\lambda^{-1})R_j\), giving closure.
In summing the area integrals the clockwise shore is traversed
backwards. The terms containing \(\bar J_j\,dJ_j\) cancel and
the remaining area is
\[
     \tfrac12\Im\sum_j(-\bar P_j+\lambda^{-1}\bar P_{j+1})R_j
            =\sin^2\alpha\,\mathcal D(R),
\]
by substitution of the differences of the \(P_j\).

Subtracting the value after merging adjacent entries $v,w$ into
$v+w$ from the original form gives
\[
        2\cot\alpha\,\Re(\bar v w)-2\Im(\bar v w)
           =\frac{2}{\sin\alpha}\Re(e^{i\alpha}\bar v w).
\]
This difference and the merged list are invariant under
\eqref{low:exchange}, so the sign of the form is preserved.
Here closure ensures invariance under cyclic shifts. The merged list
is closed and has length $k$. Its form is nonpositive in both orders,
as direct expansion gives
\[
\begin{aligned}
 -4\sin(\pi/3)\,\mathcal D(u,v,-u-v)
    &= |2u+(1-i\sqrt3)v|^2 &&(k=3),\\
 -\mathcal D(u,v,w,-u-v-w)
    &= |u+w|^2+|u+v-i(v+w)|^2 &&(k=4).
\end{aligned}
\]
Since the original form is positive, the merging difference is
positive. It follows that $v,w\ne0$ and $\Re(e^{i\alpha}w/v)>0$.
Thus $-\arg(w/v)$ has a single branch in
$(\alpha-\pi/2,\alpha+\pi/2)$.

Now put $q_j=\log|X_j|+i\vartheta_j$ and consider the polytope
of gaps $g_j=\vartheta_{j+1}-\vartheta_j$ with
$\vartheta_N=\vartheta_0+2\pi$,
\[
               0\le g_j\le\pi,\qquad \sum_j g_j=2\pi .
\]
Substitute \(z=e^{q_i}t\), \(0<t<1\), in the radial integrals.
On the open tube the factors after removal of the integrable
weight \(t^{a-1}(1-t)^{-a}\) are analytic with locally bounded
parameter derivatives up to both ends. Thus the integrals are
holomorphic. For a limit with coincident directions but distinct
tips use the prescribed order. Specifically, if
\(2\phi=\Im(q_i-q_j)+2\pi{\bf1}_{i<j}-\pi\), the factor
\(1-t\exp(q_i-q_j)\) rotated through \(-\phi\) has real part
\(\cos\phi(1+t\exp(\Re(q_i-q_j)))\ge0\). Take its principal
power and restore the phase. This agrees with the interior
branch and fixes the shore on a coincident ray.

Near such a configuration, at most one factor at a given
integration point can approach zero. For a sequence of integrands
\(f_n\) converging almost everywhere to \(f\), a common constant
times
\[
       t^{a-1}+\sum_j |t-\min(1,|X_j/X_i|)|^{-a}
\]
with the current tips gives a majorant \(B_n\). Its integral
converges to that of the limiting majorant \(B\) by direct
integration. Apply dominated convergence to
\(\max(-B,|f_n-f|-B_n)\), bounded in modulus by \(B\) and tending
to \(-B\), to obtain \(L^1\) convergence. Thus the periods vary
continuously. The area formula above applies directly at the
boundary, including zero-width sectors, so the bounded angle
branch persists there.

It suffices to prove strict positivity at the vertices.
Induct on the number of gaps strictly between \(0\) and \(\pi\).
If two such gaps have indices \(i<j\), add \(\zeta\) to exactly
the \(q_l\) with \(i<l\le j\). The two gaps become
\(g_i+\Im\zeta\) and \(g_j-\Im\zeta\). Let
\(a_0<\Im\zeta<b_0\) be the maximal strip on which both are free.
The prescribed order and relative radii of tied points are unchanged.
The angle is bounded and harmonic there, as one sees by replacing
\(q_l(\zeta)\) by
\((1-\epsilon)q_l(\zeta)+\epsilon\,2\pi i l/N\)
and passing to the locally uniform limit. On each boundary line
there are fewer free gaps. A new directional coincidence gives a
collision at most at one value of \(\Re\zeta\) per pair.
The boundary values are therefore positive except at finitely
many points.

For each exception \(p\), put \(p'=\Re p+i(2b_0-a_0)\).
The nonnegative harmonic function
\(\log|\zeta-p'|-\log|\zeta-p|\) tends to infinity at \(p\).
Add \(\epsilon\) times the sum of these functions and
\(\epsilon(\Re(\zeta^2)+2a_0^2+2b_0^2+1)\) to the angle.
A negative minimum would be attained in the interior, contrary
to the minimum principle. Letting \(\epsilon\downarrow0\) gives
nonnegativity. A positive boundary value rules out the constant
zero, so the angle is strictly positive throughout.

At a vertex precisely two gaps are $\pi$, all others being zero.
Indeed two free coordinates would allow variation, and a single free
coordinate is fixed at an endpoint by the sum. Rotate and choose the
cyclic start so that $m$ consecutive labels lie on the positive ray
and $n=N-m$ on the negative ray, with lifts $0,\pi$. Let $w_j^+$
for $0\le j\le m$ be the integrals of $|\eta|$ over successive
intervals in increasing radius on the positive ray, beginning at
zero and ending at infinity. Define $w_j^-$ analogously on the
negative ray. Integrating on a horizontal line in the upper half-plane and
letting its height tend to zero gives
\[
       \sum_{j=0}^m w_j^+ e^{ij\alpha}
        =\sum_{j=0}^n w_j^- e^{i(1-j)\alpha}.
\]
The initial phases are zero and $\alpha$, with successive changes
$+\alpha$ above the positive ray and $-\alpha$ above the negative
ray. The horizontal integral is zero by closing the line at height
\(R\) with vertical sides at \(\pm R\), since the density is
\(O(|z|^{-2})\). As the lower height tends to zero, the integrable
function \(|x|^{a-1}\prod_j|1-x/X_j|^{-a}\) dominates the
integrands because all \(X_j\) are real.
Set $w_j=w_j^+$ for $j<m$, $w_{N-j}=w_j^-$ for $j<n$ and
$w_m=w_m^++w_n^-$. The identity says
$\sum_{j=0}^{N}w_j e^{ij\alpha}=0$, or equivalently
\begin{equation}\label{low:weights}
       w_0=\sum_{j=1}^k s_{j-1}w_j,\qquad
       w_N=\sum_{j=1}^k s_j w_j,\qquad
       s_j=\frac{\sin(j\alpha)}{\sin\alpha}.
\end{equation}

For clarity we specify the finite calculation completing this proof.
On either ray use the prescribed angular order to label the points
and choose independently their order in increasing radius. To form
$R_l$, start at phase index $-2l$ on the positive ray or $1-2l$
on the negative ray. Add each interval weight up to the target with
multiplier $e^{it\alpha}$ at current index $t$. At an earlier
crossing increment $t$ by one if the crossed label precedes the
target in the angular cluster, and decrement it by one otherwise.
This is the one-sided argument of $(1-z/X)^{-a}$ at the crossing.
No target uses a terminal interval to infinity.

Substitute \eqref{low:weights} and treat $w_1,\ldots,w_k$ as
arbitrary positive real variables. For each required pair write
$v=\sum v_jw_j$, $w=\sum b_jw_j$. The certificate
\texttt{lowcheck.py} verifies that
\[
       H_{jl}=-\frac{\Im(\bar v_j b_l+\bar v_l b_j)}{\sin\alpha}
\]
has nonnegative entries with at least one positive entry in every
form. Each coefficient is a sum of terms $s_j e^{it\alpha}$. The
negative imaginary product of two terms, divided by $\sin\alpha$,
is $s_j s_l s_{t-u}$ for indices $t,u$, with the first term
conjugated. The recurrence $s_{j+1}=2\cos\alpha\,s_j-s_{j-1}$
starts from $0,1$ and uses respectively $2\cos\alpha=1,\sqrt2$.
The script uses integer pairs for $A+B\sqrt2$, comparing
$A^2$ with $2B^2$ for summands of opposite signs.
There are $\sum_{m=1}^{N-1}m!(N-m)!$ radius-order choices.
For each, the script checks all $N$ adjacent pairs of the radial
list and, for $k=4$, also those of each of its $2N$ single exchanges.
The totals over ordered matrix entries are
\[
 \begin{array}{c|r|rrr}
    k&\text{forms}&\text{positive}&\text{zero}&\text{negative}\\ \hline
    3&64&512&64&0\\
    4&3960&60256&3104&0 .
 \end{array}
\]
Since $-\Im(\bar v w)=\tfrac12\sin\alpha\sum H_{jl}w_jw_l$,
this proves the required strict inequality at the vertices and
completes the proof of the lemma.
\end{proof}

\subsection{Radial cuts at the first contact}

We return to the interpolation of lengths. We compare the axes
with the radial segments by transporting all moments
\(\int z^n y\,dz\), \(n\ge0\), where \(P(z)=\prod_j(z-X_j)\)
and \(y^k=z/P(z)\). The normalization in \eqref{low:forms} differs
by a common nonzero factor. At equal lengths the two lists agree
with the initial lifts. A linear relation between the two lists
valid for every \(n\) persists as long as the arms continue on
the prescribed sheets.

Here are the details of this last assertion. For a small movement
of the marked tips, pull the paths back by the polynomial \(m_c\)
used in Lemma~\ref{low:contacts}. It is injective on a disk containing
the paths for small \(c\), since its polynomial divided difference
\((m_c(z)-m_c(x))/(z-x)\) is uniformly close to one on the product
of the closed disk with itself.
Integrals on the pulled-back paths agree with those on the old paths
for the same pulled-back differential. To see this, subdivide the
old path into finitely many pieces in charts with local primitives.
At a branch point use the coordinate \((z-b)^{1/k}\). The differential
is regular in this coordinate and the primitives extend to the
center. Match the lifts at subdivision points away from the branch
points by short connectors in overlapping charts. The endpoint
corrections cancel in pairs. This also works for a one-sided limit
with intermediate tips on a radial segment. Isolate the finitely
many such passages in separate chart pieces. The lifts on either
side specify the limiting shores, and the primitive at the center
is independent of the approach. The pullback is the old \(y\,dz\)
times a function holomorphic on a disk containing all the paths,
as in the proof of Lemma~\ref{low:contacts}. Uniform polynomial
approximation there transfers the relation for all moments.
The same relations hold for the integrals of \(y\,dz/z\), since
\[
 k\,d(yP)=y\left(\frac{P(0)}{z}
       +\frac{P(z)-P(0)}{z}+(k-1)P'(z)\right)dz,
\]
\(P(0)\ne0\), and \(yP\) vanishes at both ends.

Suppose consecutive labels \(A,B\) meet in direction, with \(A\)
nearer, and \(B\) moves from just after \(A\) to just before it.
Write \(J\) for either \(W\) or \(F\). On the new side the
continued old radial integrals satisfy
\begin{equation}\label{low:bypass}
       J_A^{\rm old}=J_A^r,\qquad
       J_B^{\rm old}=J_A^r+\lambda(J_B^r-J_A^r).
\end{equation}
At contact split the radial path to \(B\) at \(A\), as in
Figure~\ref{fig:hst-bypass}.
The first part is common, while beyond \(A\) just one factor
changes, from phase \(+\alpha\) on the old side to \(-\alpha\)
on the new side. This proves the relation for every moment at
contact, so the transport argument proves it on the new side.
In radial order \(B,A\), applying \(T^+\) to the weighted pair
gives the continued entries in order \(A,B\). Reversing the move
uses \(T^-\). At the cyclic boundary the extra factor \(\lambda\)
from the lift is canceled by the weight, since \(\lambda^N=\lambda\).

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \foreach \dx/\a/\name in {0/17/{Before contact},5/0/{At contact},10/-17/{After contact}} {
    \begin{scope}[xshift=\dx cm]
      \node[hst head] at (1.75,2.04) {\name};
      \coordinate (O) at (0,0);
      \coordinate (A) at (1.55,0);
      \coordinate (B) at (\a:3.50);
      \draw[hst guide] (0,0)--(3.92,0);
      \draw[hstInk,line width=1.1pt] (O)--(A);
      \ifnum\a=0
        \draw[hst main,->,shorten >=4pt] (A)..controls(1.95,.42) and (3.10,.42)..(B);
        \draw[hst alt,dashed,->,shorten >=4pt] (A)..controls(1.95,-.42) and (3.10,-.42)..(B);
        \node[text=hstOcean] at (2.50,.65) {$+\alpha$};
        \node[text=hstClay] at (2.50,-.65) {$-\alpha$};
        \node[above left=1pt] at (A) {$A$};
        \node[right=3pt] at (B) {$B$};
        \node[hst note] at (1.75,-1.66) {One-sided phases on $AB$};
      \else
        \ifnum\a>0
          \draw[hst main] (O)--(B);
          \node[above=2pt] at (B) {$B$};
          \node[below=2pt] at (A) {$A$};
          \draw[hst fine,->] (0:2.5) arc(0:17:2.5);
          \node[hst note] at (1.75,-1.66) {Radial order $A,B$};
        \else
          \draw[hst alt,dashed] (O)--(B);
          \node[right=2pt] at (B) {$B$};
          \node[above=2pt] at (A) {$A$};
          \draw[hst fine,->] (-17:2.5) arc(-17:0:2.5);
          \node[hst note] at (1.75,-1.66) {Radial order $B,A$};
        \fi
      \fi
      \node[hst dot] at (O) {};
      \node[left=3pt] at (O) {$0$};
      \node[hst root] at (A) {};
      \node[hst root] at (B) {};
    \end{scope}
  }
\end{tikzpicture}
\caption{An exchange of radial order in the fourth-order argument.
At contact the part from $0$ to $A$ is common. The sides of $AB$ are drawn apart.
Beyond $A$ the limiting phases of $(1-z/A)^{-a}$ are $+\alpha$ and
$-\alpha$. The ratio of the old phase factor to the new one is
$\lambda=e^{2i\alpha}$.}
\label{fig:hst-bypass}
\end{figure}

For the rest of this proof ordinary arguments are in units of $\pi$
and arguments of integrals in units of $\alpha$. Write
$\theta_J=\vartheta_J/\pi$. For a radial target $J$ we have a real
lift of the phase
\begin{equation}\label{low:lift}
 \frac{\arg W_J^r}{\alpha}=(k+1)\theta_J+E_J,\qquad
 \delta_P(z)=-\frac{1}{\pi}\operatorname{Arg}(1-z/P).
\end{equation}
Beyond an aligned tip, use the one-sided value of
$\operatorname{Arg}$ specified by the angular order in
Section~\ref{low:section}.2. Here $E_J$ is the phase in integral
units of a positive weighted
average of the directions with phases $\sum_{P\ne J}\delta_P(z)$
on the segment to $J$. A root at direction $\theta_J-b$, $0<b<1$,
gives an increasing contribution in $[0,1-b]$ and a root at
$\theta_J+b$ gives a decreasing contribution in $[-(1-b),0]$.
These statements follow by taking the argument of
$1-r e^{\pm i\pi b}/|P|$ as $r$ increases. A root in the opposite
direction contributes zero. An aligned root contributes a signed
unit step on passing its radius. Each single radial integrand has
its phases in an interval of length less than $k$, including the
limits, since other directions occur. The integral is nonzero and
its lifted phase lies in the same interval. The interval contains
zero after removal of the initial phase, so this lift is continuous
up to the specified one-sided contacts. We use repeatedly the fact
that a positive average of directions in an open semicircle lies
between their extreme arguments. If all phases in a second part
of an integral are at most $c>0$ above every phase in the first
part, the increase from the first part to their sum is strictly
less than $c$ whenever the combined phases lie in an open semicircle
and the first part is nonzero.

On the initial interval where the original radial formulas persist,
successive lifted $W$ phases differ by two units. This holds at
equal lengths by symmetry, and then
by continuity and \eqref{low:actual}, which fix the differences
modulo $2k$. On adding a turn to the list, the lift in
\eqref{low:lift} increases by $2(k+1)$. On a later return to the
original order we use only congruences modulo $2k$ and local phase
bounds.

For $k=3$ no two consecutive targets can coincide in direction.
Three on one ray violate Lemma~\ref{low:hull}. For a pair, let
$a,b$ be the adjacent gaps on the two sides, in units of $\pi$.
The remaining gap is less than one, so $a+b>1$. The two outside
factors together have phase range at most $2-a-b<1$. The two
prefixes on the ray differ by at most one additional step.
Their phases therefore lie in a common interval of length less
than two, contrary to the prescribed difference of two modulo six.
Thus Lemma~\ref{low:angular} applies throughout in order three.

From now on $k=4$. First work with the original radial formulas,
allowing arbitrary coincidences of directions. There are at most
three tips on one ray. For three, the two outside factors again
have combined range less than one. The steps across the three
aligned tips contribute a total range at most three. Indeed each
tip contributes either zero or a step, and only the farthest
prefix can encounter two steps. Thus all three phases are in a
common open semicircle, whereas the prescribed directions for
three consecutive labels include an opposite pair.

For a contacting pair choose $A$ nearer and $B$ farther. Reflect
if necessary so that the cyclic order is $A,B,Z,Y,X$. Rotate the
common ray to the positive real axis. The integral to $B$ is that
to $A$ followed by a tail with a positive unit step. The integrands
are in a common phase interval of length less than four, since
each of the other three factors has range less than one. Hence
the prescribed increase is exactly two. Write $\theta_Z=u$,
$\theta_X=-x$, $\theta_Y=-y$ with $0<x\le y$, $0<u<1$,
$x<1$ and $u+y>1$ by the angular gaps. In comparing the tail
with the prefix, $Z$ contributes no increase. The other two tips
contribute at most $1-x$ and $\max(0,1-y)$. Consequently
$2<1+(1-x)+\max(0,1-y)$ by the strict average bound above.
We have proved
\begin{equation}\label{low:entry}
 \theta_X=-x,\quad\theta_Y=-y,\quad\theta_Z=u,\qquad
 0<x\le y<1,\quad 0<u<1,\quad u+y>1,\quad x+y<1 .
\end{equation}

We rule out two disjoint pairs before considering an exchange.
List the tips cyclically as $T_1,T_2,S_1,S_2,Z$, with each
subscripted pair aligned. Let $a$ be the gap from the $T$ ray
to the $S$ ray. The preceding bound, applied to the $T$ pair,
forces $a<1/2$. Indeed the two tips on the side contributing
the increase must be the $S$ pair. Within each pair the second
$E$ exceeds the first by two, whether the nearer or farther tip
comes first. Across the intervening gap,
\[
                   E_{S_1}-E_{T_2}=2-5a .
\]
To check the lift, $T_2$ has a nonnegative bypass step, two
nonpositive contributions from the $S$ pair and one positive
contribution of size less than one from $Z$.
Thus $-2<E_{T_2}<2$. Reversing the signs gives
$-2<E_{S_1}<2$. Congruence modulo eight now suffices.

On the other hand, in comparing a point on $S_2$ with one on
$T_1$, their aligned factors contribute at most two in total.
The difference due to $Z$ is nonpositive. The factors for $T_2$
on $S_2$ and $S_1$ on $T_1$ each cost at most $1-a$.
The mutual contributions of $T_1,S_2$ together cost at most
$1-a$, by the triangle estimate \eqref{low:reciprocal} proved
below. Passing to the averages gives
\[
      6-5a=E_{S_2}-E_{T_1}\le 2+3(1-a)=5-3a,
\]
contradicting $a<1/2$. In particular $x<y$ at entry.

\subsection{Control of a single exchange in order four}

Use the radial order $Y,X,B,A,Z$ on the exchanged side, keeping $A$
positive real. Denote the lifted ordinary arguments by
$-y,-x,-d,0,u$ respectively. At entry take $d=0$ with the new
bypass convention.
Use the letters also for the tip coordinates. From
\eqref{low:actual} and \eqref{low:bypass} we have
\begin{equation}\label{low:after}
 \begin{gathered}
 W_A^r=C\ell_A,\quad W_X^r=-iC\ell_X,\quad
 W_Y^r=-C\ell_Y,\quad W_Z^r=-C\ell_Z,\\
 W_B^r=C\big(\ell_B+(1+i)\ell_A\big),\qquad
 D=W_B^r-W_A^r=C(\ell_B+i\ell_A)
 \end{gathered}
\end{equation}
for some $C\ne0$. Let $h$ and $\beta$ be the principal
phases of $D/W_A^r$ and $W_B^r/W_A^r$ in integral units. Then
$0<h<2$ and $0<\beta<1$. The phase relations, initially modulo eight, are
\begin{equation}\label{low:relations}
 \begin{aligned}
 E_X&=E_A-2+5x,& E_Y&=E_A-4+5y,\\
 E_Z&=E_A+4-5u,& E_B&=E_A+\beta+5d .
 \end{aligned}
\end{equation}
We will fix their real lifts by range estimates, including
at the entry point.

Set $B-A=|B-A|e^{-i\pi\gamma}$ with $\gamma=0$ at entry.
In the tip plane, $d$ and $\gamma$ are the clockwise angles from the
positive real axis to the ray $0B$ and the directed chord $AB$,
respectively, in units of $\pi$. The period angles $h,\beta$ are
measured in units of $\pi/4$.
We claim the following bounds persist until a return to the original
order or the end of the path,
\begin{equation}\label{low:strict}
                     x+y+d<1,\qquad \gamma<1/2 .
\end{equation}
They hold strictly at entry. Work with their weak versions up to a
possible first equality, including any limiting alignments. Thus
$0\le d\le x\le y$, $d\le1/3$, $x\le1/2$, $0\le u<1$ and
$u+y>1$ by the angular gaps. While $d>0$ the chord has negative
imaginary part, so $0<\gamma\le1/2$ on this branch. Every point
of the chord has modulus at least $|A|$, $|B|>|A|$ and
$\gamma\ge d$ by addition of the positive real number $A$ to $B-A$.

We shall need the reciprocal estimate for two points $P,Q$ separated
by a smaller ordinary angle $b\in(0,1)$,
\begin{equation}\label{low:reciprocal}
 |\delta_P(tQ)|+|\delta_Q(sP)|\le1-b\qquad(0\le s,t\le1).
\end{equation}
At $s=t=1$ these are the two remaining angles of the triangle $0,P,Q$.
Use monotonicity for the other points.

On the positive radius, the bounds on the four factors give
\[
  u-1\le E_A\le3-x-y-d.
\]
At entry the factor for \(B\) contributes zero up to \(A\).
For \(d>0\), on the ray to \(Z\) the contribution from \(A\)
is nonnegative and each of the other three is at least \(-u\).
Indeed a tip of argument \(-\pi v\) with \(u+v\le1\)
contributes nonnegatively, while for \(u+v>1\) the lower bound is
\(-(u+v-1)\ge-u\). Thus \(-3u\le E_Z\le4\).
The difference \(5u+E_Z-E_A-4\) has modulus less than eight,
so the relation for \(E_Z\) in \eqref{low:relations} is exact.

First suppose $d>0$. We have $u\ge1/2$. Otherwise
$u+x\le1$, $u+d\le1$. Compare the integrands giving $E_Z$ and
$E_A$. The combined contribution of $A,Z$ to the difference is
at most $1-u$ by \eqref{low:reciprocal}. The only other possible
positive contributions come from $B,X$ on the ray to $Z$, since
$u+y>1$ and the factors of $B,X,Y$ on the ray to $A$ are
nonnegative. Hence
$4-5u\le3-3u-d-x$, which is impossible.

The difference $D$ can be integrated on the chord
$p=A+t(B-A)$ by deformation through the triangle $0,A,B$.
No other root is inside it. If there is a boundary alignment take
the one-sided limit of this deformation. Write
$\arg p=-\pi\psi$, $0\le\psi\le d$. The lifted integrand phase is
\begin{equation}\label{low:chord}
       \Psi(p)=-1-2\gamma-d-\psi+
                    \delta_X(p)+\delta_Y(p)+\delta_Z(p).
\end{equation}
Indeed $dp$ contributes $-4\gamma$, $p^a$ contributes $-\psi$,
and the arguments of $1-p/A$ and $1-p/B$ in ordinary units are
$1-\gamma$ and $d-\gamma$. These are their branches inside the
triangle. At entry the first is the limiting value $1$.

On this chord the phase belongs to the interval
\[
 [-1-2\gamma-2d-(1-u),\,1-2\gamma-d+\max(0,u+d-1)] .
\]
In fact the contributions from \(X,Y\) are nonnegative and
at most one each, and that from \(Z\) lies between
\(-(1-u)\) and \(\max(0,u+d-1)\). The interval has length less
than four, so the integral has a phase there. Its difference
from \(E_A+h\) is less than eight in absolute value, using
the bounds on \(E_A\), \(0<h<2\), \(u+y>1\) and
\(2\gamma\le1\). Thus its lift is exactly \(E_A+h\).
These bounds also apply to the negative bypass at entry
\(d=\gamma=0\), where \(D\) is the tail from \(A\) to \(B\).

For $q\in[0,A]$ one has $\delta_Z(p)-\delta_Z(q)\le\psi$.
At direction zero the contribution decreases with the radius, and
$|p|\ge |A|$. To estimate the clockwise rotation at fixed
radius let \(r=|p|/|Z|\), \(z=r e^{-i\pi u}\),
\(w=r e^{-i\pi(u+\psi)}\) and \(E=e^{i\pi\psi}\). Since
\(1/2\le u\le u+\psi\le4/3\) and \(u<1\),
\(\Re z,\Re w,\Im z\le0\). We have \((1-w)E=E-z\) and
\[
 \Im\big(\overline{1-z}\,(E-z)\big)
 =(1-\Re z)\sin(\pi\psi)+\Im z\,(\cos(\pi\psi)-1)\ge0 .
\]
Both \(1-z,1-w\) lie in the right half-plane,
\(\arg(1-z)\ge0\), and \(0\le\psi\le1/3\).
Thus \(\arg(1-w)+\pi\psi-\arg(1-z)\) lies strictly between
\(-\pi\) and \(\pi\). Its sine is nonnegative, which proves
the claimed estimate. At $q$ the factors of $B,X,Y$
have nonnegative contributions. At $p$ those of $X,Y$ are at most
$1-x+\psi$, $1-y+\psi$. Comparing every chord phase with every
radial phase gives
\[
       0<h\le1-x-y-2\gamma-d+2d=1-x-y-2\gamma+d .
\]
Since $\gamma\ge d$, this proves $x+y+d<1$ and
$2\gamma<1-x-y+d\le1$. Thus neither bound in \eqref{low:strict}
can first fail at $d>0$. Another useful estimate follows directly
from \eqref{low:chord} and
$\delta_Z(p)\le\max(0,u+d-1)$,
\begin{equation}\label{low:short}
         E_A+h\le1-x-y-2d+\max(0,u+d-1).
\end{equation}

This last estimate also holds at entry, by the same bounds on the
negative bypass. As \(\max(0,u+d-1)\le d\) we now have
\[
 -y<u-1\le E_A<1-x-y-d .
\]
Using \(0\le d\le x\le y\), \(x\le1/2\), \(d\le1/3\)
and \(0<\beta<1\), the four right sides of \eqref{low:relations}
all lie strictly between \(-4\) and \(4\). Each therefore gives
the indicated principal lift, including at entry.

\subsection{Exclusion of further contacts}

At $d>0$ the only remaining directional coincidences are $y=x$ or
$x=d$. Indeed $u+y>1$ and $y<1$ imply $u>0$, while $u+y<2$.
The triple $y=x=d$ is impossible. Relative to $A$ the three
integral phases by \eqref{low:after} are $-4,-2,\beta$ in
integral units. Each circular gap between them is less than four,
contradicting the common open semicircle proved for three aligned
targets.

\paragraph{A contact of $Y$ and $X$.}
Suppose $y=x>d>0$.
Then $u+x>1$ and $2x+d<1$. If $Y$ is nearer than $X$, the tail
to $X$ gains a positive step at $Y$. The only possible additional
increase comes from $Z$ and is at most $u+x-1<1$, since the
factors of $A,B$ decrease. The required two-unit increase is
impossible.

Suppose instead $X$ is nearer. At $q$ on the ray up to $Y$ the
integrand phase is
\[
       -5x+\delta_A(q)+\delta_B(q)+\delta_Z(q)-\sigma ,
\]
where $\sigma=0$ up to $X$ and $\sigma=1$ beyond.
Here $-\delta_A(q)\le1-x$ and $\delta_Z(q)\ge0$. On the chord
we have $\delta_X(p)\le1-x+\psi$ and $\delta_Z(p)\le\psi$.
We claim that
\begin{equation}\label{low:joint}
       \delta_Y(p)-\delta_B(q)\le1-x+d+(\gamma-x)_+ ,
       \qquad s_+=\max(s,0).
\end{equation}
Indeed
$1-p/Y=(1-B/Y)+(B-p)/Y$. The first summand has nonpositive
argument and the second, when nonzero, has argument
$\pi(x-\gamma)$. Their angular separation is less than $\pi$.
For $x\ge\gamma$ this uses
$\delta_Y(B)<1-x+d$ and $\gamma\ge d$, and for $x<\gamma$
both arguments are in $(-\pi,0]$. Hence
$\delta_Y(p)\le\delta_Y(B)+(\gamma-x)_+$, which gives
\eqref{low:joint} by \eqref{low:reciprocal}.
Subtracting the phase at $q$ from \eqref{low:chord} now gives at most
\[
       3+2x-2\gamma+\psi+(\gamma-x)_+\le3+2x<4 .
\]
This holds for every pair of integration points and hence for the
lifted integral phases. Their difference by \eqref{low:relations}
is $4+h$, a contradiction.

\paragraph{A contact of $X$ and $B$.}
Let $x=d>0$ and $y>x$. If $B$ is nearer than $X$, then
$\delta_X(p)\le\gamma-d$ on the chord. In fact $1-B/X$ is positive
real and $(B-p)/X$ has argument $\pi(d-\gamma)$ when nonzero.
Using $\delta_Y(p)\le1-y+\psi$ and $\delta_Z(p)\le\psi$ in
\eqref{low:chord} yields
$E_A+h\le-\gamma-2d-y+d\le-y$.
But $E_A\ge-(1-u)>-y$ by the gap across the negative axis.

If $X$ is nearer, the phase increase from the integral to $X$ to
the integral to $B$ is $2+\beta$. The integrands agree up to $X$.
On the tail to $B$ the bypass of $X$ adds one, and the factor from
$A$ decreases. There must be a tail point $q$ with
\begin{equation}\label{low:tailpoint}
       u+x>1,\qquad b_Y+b_Z>1,\qquad
       b_Y=\delta_Y(q),\quad b_Z=\delta_Z(q).
\end{equation}
Indeed if $u+x\le1$ the factor from $Z$ cannot increase and $Y$
gains less than one. Otherwise both contributions are nonnegative
and increasing. If their sum never exceeds one, every tail phase is
at most two above every prefix phase, again a contradiction.

By \eqref{low:short}, $E_A<u-2x-y$. On the ray to $Y$ bound the
negative contributions from $A,X,B$, improving the last one by
\eqref{low:reciprocal} with the point $q$ on the ray to $B$. The
contribution from $Z$ is nonnegative. On the ray to $Z$ use the
negative contributions from $X,B,Y$, again improving that of $B$.
We obtain
\[
 \begin{aligned}
   E_A-4+5y=E_Y&\ge -(1-y)-2(1-y+x)+b_Y,\\
   E_A+4-5u=E_Z&\ge -2(u+x-1)-(u+y-1)+b_Z .
 \end{aligned}
\]
Therefore $b_Y\le E_A-1+2y+2x<u+y-1$ and
$b_Z\le E_A+1-2u+2x+y<1-u$. Their sum is less than $y<1$,
contrary to \eqref{low:tailpoint}.

\begin{proof}[Proof of Theorem~\ref{low:main}]
In order three the original radial order was proved to persist.
In order four, follow the path through the finitely many contacts
of Lemma~\ref{low:contacts}. Whenever the original order and
radial formulas hold, the preceding first-contact argument shows
that a contact consists of just one pair. By \eqref{low:bypass}
the formulas immediately afterwards are either unchanged or given
by a single exchange. In the latter case \eqref{low:strict} holds
at entry and cannot fail at a positive value of $d$. We have
excluded every further contact at $d>0$.

At a return to $d=0$ the weak bound $\gamma\le1/2$ and distinctness
of the tips imply that $B$ remains farther than $A$. Undoing the
bypass therefore restores the original radial formulas on the
original side. This assertion at the limiting configuration still
holds if other labels are provisionally allowed to align. Indeed
split all the radial integrals at the distinct radii on a common ray.
Since $A,B$ are adjacent, every third label has the same order
relative to both and the sole change is the step at $A$ in the
integral to $B$. The original-order argument leading to
\eqref{low:entry} and the subsequent comparison for two disjoint
pairs used only the radial formulas and the angular gaps. Thus
neither a triple nor a second pair can occur on return. A tangential contact preserves the same
description on both sides, since the local detour can be kept fixed
and the two tip radii remain distinct near contact. This completes
the induction, also when the prescribed lengths end at a contact.

By \eqref{low:actual} the vector $(I_j)$ is therefore, up to one
common nonzero factor, a radial vector or one of its permitted
exchanges, allowing the one-sided values. Lemma~\ref{low:angular}
proves all the strict adjacent signs. The seam edges satisfy
$S_{j+1}-S_j=-2i\sin\alpha\,I_j$ by deformation through the two
half-sectors. Thus all successive turns of the seam polygon are
strictly clockwise, of size less than $\pi$. Their sum is an
integer multiple of $2\pi$, continuous along the interpolation
and equal to $2\pi$ at equal lengths when counted clockwise.
Projecting the remaining edges onto the right normal of any one
edge now gives positive increments followed by negative increments,
with a possible zero between them. The first and last increments
are strict, and their total is zero by closure. Every vertex other than its endpoints
lies strictly on the right of that edge. This proves strict convexity
and the stated orientation of every cyclic triple.
\end{proof}
\endgroup
\begingroup
\newcommand{\havg}[1]{\langle #1\rangle}
\newcommand{\hprof}{\widehat H}
\newcommand{\hsinc}{\operatorname{sinc}}
\newcommand{\hwt}{\mathcal W}
\newcommand{\hres}{\mathcal R}
\newcommand{\herr}{\mathcal E}
\newcommand{\hint}{\mathcal J}
\newcommand{\hnum}{\mathcal C}
\newcommand{\hpi}{\pi_{\mathrm{up}}}
\newcommand{\hdif}{\,\mathrm d}
\section{Orientation at a full tie in orders five and higher}
\label{high:section}

\begin{theorem}[Orientation of adjacent axis integrals]\label{high:turn}
Let \(k\ge5\), \(N=k+1\), and take any positive lengths
\(\ell_0,\ldots,\ell_{N-1}\) on the flat sector surface.
Number the axes counterclockwise and read indices modulo \(N\).
For \(f=1/z\), where the uniformizing coordinate sends the apex to zero
and the cylindrical end to infinity, let \(I_j\) be the integral of
\(f\) in flat arclength from the apex to the \(j\)-th tip.
Then
\[
 \Im(\overline{I_j}I_{j+1})<0,\qquad
 \tau_j=-\operatorname{Arg}(I_{j+1}/I_j)>\frac{0.01}{N},
 \qquad \sum_{j=0}^{N-1}\tau_j=2\pi .
\]
Here \(\operatorname{Arg}\) is the principal argument.
The seam polygon is strictly convex clockwise, and for every
cyclically ordered triple \(i,j,l\),
\(\Im(\overline{S_j-S_i}(S_l-S_i))<0\).
\end{theorem}

The difficulty is to control the difference between two periods even
when the corresponding axes have very different lengths. We replace
each period by an angular average on a common family of circles.
The first Fourier mode follows the motion of the averaging interval.
The decrease of a signed area integral bounds the higher modes. A weighted version of this estimate allows the
circle parameter to range over the whole real line. The proof uses
finite rational inequalities, proved in Section~\ref{high:verification}.
Every decimal in an inequality denotes an exact rational number.

\subsection{A common parameter for the sectors}\label{high:coordinates}

Write
\[
 \alpha=\pi/k,\qquad P=N/k,\qquad \kappa=1/P,\qquad
 \theta_0=\pi/N,\qquad r_j=\ell_j\sin\alpha/\alpha .
\]
In the \(j\)-th sector use the strip coordinate
\(\chi+i\phi\), \(0<\phi<2\alpha\), with
\(w=\exp(k(\chi+i\phi)/2)\). The map of the first quadrant to the
first half-sector is the primitive \(U_j\), vanishing at zero, with
\[
 U_j'(w)=\frac{2r_j}{k}\,w^{2/k-1}(1+w^2)^{-1/k}
\]
and positive derivative on the positive real axis.
Indeed the substitution \(w^2\) gives the Schwarz--Christoffel
formula with vertices \(0,-1,\infty\). The boundary directions are
\(0\) on the positive real axis, \(\alpha\) on \([0,i]\) and \(0\)
on \(i[1,\infty)\), traversed away from zero. The logarithmic
coefficient \(2r_j/k\) gives height \(\alpha r_j=\ell_j\sin\alpha\)
at infinity. Reflection gives the other half. At \(w=i\) the
translated primitive to the power \(k/(k-1)\) is a regular conformal
coordinate, as required by the angle at the tip.

Let \(s=U_j(\exp(k\chi/2))\), independently of \(\phi\).
On both seams \(s\) is flat arclength measured from the apex, so
this defines a continuous parameter on the glued surface.
Differentiation gives
\begin{equation}\label{high:profiles}
 \rho_j=\frac{ds}{d\chi}=r_j(1+e^{-k\chi})^{-1/k},
 \qquad A_j=\frac{d\rho_j}{ds}=1-(\rho_j/r_j)^k,\qquad
 u_j=\rho_j/s .
\end{equation}
Thus \(A_j\) decreases strictly from one to zero, and
\(0<A_j<u_j<1\) for \(0<s<\infty\), since \(u_j\) is the average of
\(A_j\) on \([0,s]\). Holomorphicity gives \(f_\phi=i\rho_j f_s\).
Put \(J_j(s)=\int_0^{2\alpha} f(s,\phi)\hdif\phi\). The seam
difference at fixed \(s\) is \(i\rho_j J_j'(s)\).
Integrating by parts in \(s\) and using \eqref{seam} gives
\begin{equation}\label{high:average}
 -2i\sin\alpha\,I_j=S_{j+1}-S_j
    =-i\int_0^\infty A_j(s)J_j(s)\hdif s .
\end{equation}
Indeed \(|J_j|\le C e^{-x}\) by the uniform estimates below.
They imply absolute convergence and \(\rho_j J_j\to0\)
at both ends. The sign here uses sector \(j\) between seams \(j\) and \(j+1\)
in the counterclockwise order.

Fix the seam between the two sectors in question. Define
\[
 p=k^{-1}\sum_j u_j,\qquad b=k^{-1}\sum_j A_j,\qquad
 q=p-b,\qquad \frac{dx}{ds}=\frac1{sp},\qquad
 \lim_{s\downarrow0}(x-\kappa\log s)=0.
\]
At fixed \(s\), give sector \(j\) angular length \(2\pi\delta_j\)
with \(\delta_j=u_j/(kp)\), interpolating linearly in \(\phi\).
The resulting angle \(\Theta\) starts at the fixed seam.
Primes on profiles henceforth denote \(x\)-derivatives.
In particular \(p'=-pq\). Set \(g=e^x f\) and
\(v=-(\partial_x\Theta)_\phi\). Since \(\Theta_\phi=\rho_j/(sp)\)
and \((sp)'/(sp)=b\), we have
\begin{equation}\label{high:transport}
 g_x=g+(v-i)g_\Theta,\qquad v_\Theta=b-p A_j/u_j\in[-q,b].
\end{equation}
The field \(v\) is real, continuous and piecewise linear in
\(\Theta\), with \(v(x,0)=0\).

Here are the regularity and endpoint estimates used below.
We may take \(\sum_j2\alpha r_j=2\pi\), as the circumference of
the end in the normalized metric is \(2\pi\). Thus
\(c=\sum_j r_j/k=1\). Write \(Z=\chi+i\phi\) and
\(V_j(Z)=U_j(\exp(k Z/2))\) on the first half-strip. Then
\[
 V_j'=r_j e^Z(1+e^{kZ})^{-1/k}.
\]
As \(\chi\to-\infty\), both \(V_j/(r_j e^Z)\) and
\(V_j'/(r_j e^Z)\) tend uniformly to one. This follows first for
the derivative and then by integrating along horizontal lines.
As \(\chi\to+\infty\), \(V_j'\to r_j\) uniformly and vertical
integration gives \(V_j(Z)-s-i r_j\phi\to0\) uniformly.
Reflection supplies the corresponding estimates in the other
half-strip. The inverse chart to the physical plane is conformal
in the interior, including the tip in the regular coordinate above.
It continues across each open horizontal side in the local flat
coordinate. The traces on adjacent sectors coincide along their
seam. On a compact band \(s\) stays between two positive finite
bounds and \(\rho_j,\delta_j\) stay bounded away from zero.
Thus \(g\) is locally Lipschitz with bounded first derivatives
in each open sector on the band. The moving edges introduce no
jump of the function. The one-sided bounds and matching traces
give uniform Lipschitz bounds on compact bands by subdivision.

Near the apex \(\rho_j/s\to1\) and
\(1-A_j=(\rho_j/r_j)^k\le(s/r_j)^k\), so
\(x=\kappa\log s+O(s^k)\) by integration. At the other end
\(\rho_j\to r_j\) exponentially in \(\chi\), hence also in \(s\)
since \(ds/d\chi\le r_j\). Thus \(sp=\sum_j\rho_j/k\to c\)
and \(x-s/c\) tends to a constant. We have
\(\delta_j\to1/N\) and \(\delta_j\to r_j/(kc)\), respectively.
In particular \(q=p-b\to0\) at both ends. Since \(v(x,0)=0\),
the bound \eqref{high:velocity} below, which uses only the slopes,
gives \(|v|\le2\pi q\) and hence \(v\to0\) uniformly.

The cone coordinate has exponent \(\kappa\) at the apex. At the
outer end the coordinate vanishing at infinity is an analytic
unit times the exponential of the negative developed coordinate.
Applying these two local formulas to \(f=1/z\) and using the
estimates for \(V_j,V_j'\), we obtain, uniformly in the open
sectors,
\[
 -\frac{\partial_\chi f}{f}\longrightarrow\kappa,\ r_j,
 \qquad \Theta_\phi=\frac{\rho_j}{sp}\longrightarrow\kappa,\ r_j
\]
at the inner and outer ends, respectively. Here
\(\partial_\chi\) holds \(\phi\) fixed. On the chosen seam,
after scaling \(z\), \(g\to 1,c_\infty\) with \(c_\infty\ne0\).
Since \(f_\phi=i\partial_\chi f\), the angular derivative of
\(e^{i\Theta}g\) is bounded by \(o(1)|g|\) on each sector.
Integration around the circle gives uniform convergence of
\(e^{i\Theta}g\) to the same constants. It also gives
\(g_\Theta+ig\to0\) uniformly, using \(-ig\) as the representative
of \(g_\Theta\) at the finitely many seams on each circle.
Equation~\eqref{high:transport} then gives \(g_x\to0\) within
the pieces. In particular \(\rho_j f\to0\) at the two ends,
since \(f=O(s^{-\kappa})\) at zero with \(\kappa<1\), and
\(f=O(e^{-s/c})\) at infinity. These bounds also justify
absolute integration in \eqref{high:average}.

\subsection{Two energy identities}\label{high:energy}

Write \(\havg{\cdot}\) for the mean in \(d\Theta/(2\pi)\),
\(v_0=\havg v\), \(\sigma_v^2=\havg{(v-v_0)^2}\), \(u=q/p\), and
\(C=1.814>\pi/\sqrt{3}\). We use
\begin{equation}\label{high:velocity}
 \lvert v-v_0\rvert\le\pi q(1-u),\qquad
 \sigma_v\le\sigma:=Cq(1-u).
\end{equation}
Put \(f(t)=v(2\pi t)\), with period one. Its slopes lie between
\(-B\) and \(A\), where \(A=2\pi b,\ B=2\pi q\). Set
\(h=AB/(2(A+B))=\pi q(1-u)\). For \(0\le s\le1\),
\[
 f(t+s)-f(t)\le\min(As,B(1-s)).
\]
Integrating in \(s\), and interchanging \(A,B\) for the opposite
difference, gives \(|f(t)-v_0|\le h\). For the variance, write
\([c-r,c+r]\) for the range. Put \(g_*(y)=r^2-(y-c)^2\)
and take \(G_*'=g_*\). From a minimum to a subsequent maximum,
\((G_*\circ f)'\le A g_*(f)\). On the way back to the minimum
use \(-(G_*\circ f)'\le B g_*(f)\). Integrating the two inequalities
over one period gives
\[
 \int_0^1 g_*(f)\ge\frac{4r^3}{3}\left(\frac1A+\frac1B\right).
\]
Thus \(\sigma_v^2\le r^2-2r^3/(3h)\le h^2/3\), since
\((h-r)^2(h+2r)\ge0\). This includes \(r=0\).

Unless otherwise specified, integrals of profiles are taken over
\(\mathbb R\) in \(dx\). Define
\[
 g=\sum_{n\in\mathbb Z}g_n e^{-in\Theta},\quad m=g_1,\quad
 A=\sum_n n|g_n|^2,\qquad E=\sum_n n(n-1)|g_n|^2 .
\]
Parseval's identity for the piecewise smooth periodic trace gives
\[
 A=-\Im\havg{\bar g g_\Theta},\qquad
 E=\havg{|g_\Theta|^2}-A\ge0 ,
\]
where nonnegativity follows from \(n(n-1)\ge0\) on the integers.
Differentiating the signed area integral and using
\eqref{high:transport} gives
\begin{equation}\label{high:area}
 A'=-2E,\qquad 0<A\le A(-\infty)=1,\qquad |m|^2\le A+E/2 .
\end{equation}
Indeed \(A'=-2\Im\havg{\overline{g_x}g_\Theta}\), in which the
real transport coefficient drops out. The uniform limits give
\(A(-\infty)=1\) and \(A(+\infty)=|c_\infty|^2>0\).
Since \(E\ge0\), monotonicity gives both bounds on \(A\).
The last inequality follows
by retaining only the negative frequencies in \(|m|^2-A\) and using
\(|n|\le n(n-1)/2\) there.

For a second identity take \(D=D_1+iD_2=\log z-x-i\Theta\).
Indeed lift the nonvanishing \(g\) to a continuous logarithm \(W\)
on the unwrapped cylinder and put \(D=-W-i\Theta\). At each end
\(g e^{i\Theta}\) tends uniformly to a nonzero constant \(c\).
There \(-D\) differs from the principal logarithm of
\(g e^{i\Theta}/c\) by a constant. Thus \(D\) is periodic at the
ends, and hence everywhere since its increment over a turn is
continuous and in \(2\pi i\mathbb Z\). Normalize \(D\) to tend to
zero at the inner end. It tends to a constant at the outer end.
Put \(a_i=(D_i)_\Theta\). Then
\[
 D_{1,x}=v a_1+a_2,\qquad D_{2,x}=v(1+a_2)-a_1,\qquad
 \havg{a_1D_2}'=\havg{v a_1-a_1^2-a_2^2}.
\]
Here is a justification at the moving interfaces. For periodic
Lipschitz profiles \(F,G\) let a superscript \(+\) denote evaluation
at \(x+h\). Integrating by parts in angle gives
\[
 \havg{F_\Theta^+G^+}-\havg{F_\Theta G}
 =\havg{F_\Theta^+(G^+-G)}-\havg{(F^+-F)G_\Theta}.
\]
The profiles used above are uniformly Lipschitz on compact bands,
including the logarithm since \(g\) stays away from zero there.
Away from the finitely many interfaces the derivatives are continuous.
Divide by \(h\) and pass to the limit by dominated convergence.
The end limits of \(D\) and \(g_\Theta+ig\to0\) imply
\(\havg{a_1D_2}\to0\) at both ends. Integrate the averaged
first equation and the last identity on finite intervals,
then take limits. The term \(\havg{v a_1}\) is
\(\havg{(v-v_0)a_1}\) by periodicity. Cauchy--Schwarz gives
\[
 D_1(+\infty)=\int\havg{a_1^2+a_2^2}
   =\int\havg{(v-v_0)a_1}\le\int\sigma^2 .
\]
Since \(A(+\infty)=e^{-2D_1(+\infty)}\), it follows that
\begin{equation}\label{high:log}
 Z^2:=\int E\le \frac{1-e^{-2\mathcal I}}2,\qquad
 \mathcal I=C^2\int q^2(1-u)^2\le 4C^2P/27.
\end{equation}
Here \(-dp=pq\hdif x\), \(u(1-u)^2\le4/27\), and \(p\) decreases
from \(P\) to zero.

We will also need the projections of \eqref{high:transport} onto
the first mode and the mean,
\begin{equation}\label{high:low}
 m'=-iv_0m+\hres,\qquad |\hres|\le\sigma\sqrt E,\qquad
 |g_0'-g_0|\le\sigma\sqrt{\tfrac8{13}A+\tfrac{64}{39}E}.
\end{equation}
For the first bound use Cauchy--Schwarz with weights \(n(n-1)\)
on \(n\ne0,1\). The other squared factor is
\(\sum_{n\ne0,1}n|v_{1-n}|^2/(n-1)=\sigma_v^2\le\sigma^2\), by pairing
\(n=1\pm j\) and using \(v_{-j}=\overline{v_j}\).
Here \(v_j\) denotes the Fourier coefficient in the same convention.
For the mean, separate the term in \(m\). The pair \(n=\pm j\),
\(j\ge2\), contributes factor \(2j^2/(j^2-1)\le8/3\), and \(n=-1\)
alone contributes \(1/2\). The resulting bound is
\[
 |v_1|\sqrt{A+E/2}+
 \sqrt{(4\sigma^2/3-13|v_1|^2/6)E}.
\]
One more Cauchy--Schwarz inequality with first vector
\((\sqrt{13/6}\,|v_1|,\sqrt{4\sigma^2/3-13|v_1|^2/6})\)
proves \eqref{high:low}.

\subsection{A probability measure from the integrated profile}
\label{high:tails}

In the rest of this section \(D\) denotes the real quantity \(\hprof+R/N\), replacing
the logarithmic profile of Section~\ref{high:energy}. Set
\[
 \begin{gathered}
 H=s e^{-x},\qquad M_0=\int Hp,\qquad \hprof=NH/M_0,\\
 h=p\hprof,\qquad R(x)=\int_x^\infty h,\qquad \rho=h/R,\qquad y=1-p .
 \end{gathered}
\]
Since \(Hp\,dx=e^{-x}\,ds\), the asymptotics of \(x\) at
both ends give \(0<M_0<\infty\). We have
\(\hprof'=-y\hprof\le h/N\), \(h'=(b-1)h\), and consequently
\[
 \begin{gathered}
 \int h=\int\hprof=N,\qquad D:=\hprof+R/N\le1,\\
 1-b\le\rho\le1,\qquad h\le H_0(R):=\min\{R,P(1-R/N)\}.
 \end{gathered}
\]
Indeed \(h(x+t)\ge e^{-t}h(x)\) for \(t\ge0\). For \(b(x)<1\),
monotonicity of \(b\) gives the other comparison
\(h(x+t)\le e^{-(1-b(x))t}h(x)\).

Define \(F=Ru\) and \(G=\hprof-Ry/p\). Direct differentiation yields
\begin{equation}\label{high:probability}
 G'=-F,\quad G(-\infty)=1,\quad G(+\infty)=0,\qquad
 0<F\le G\le D\le1,\qquad \int F=1 .
\end{equation}
For the outer limit use \(R\le 2h\) once \(b<1/2\).
The inequalities follow from \(G=R(\rho-y)/p\) and \(y/p\ge-1/N\).
We reduce the estimates to the four bounded variables
\(p,\zeta,D,\nu\) by setting
\begin{equation}\label{high:vars}
 \begin{gathered}
 \zeta=G/R,\qquad \nu=F/G,\qquad
 0<\zeta,\nu\le1,\quad \rho=1-p+p\zeta,\quad u=\zeta\nu,\\
 t_*=\rho+p/N\ge1/N,\qquad R=Dp/t_*,\qquad
 \hprof=D\rho/t_* .
 \end{gathered}
\end{equation}
Here \(\zeta\le1\) uses \(\rho\le1\).
If \(p\ge1\) the lower bound on \(t_*\) is immediate, and for
\(p\le1\) use \(t_*\ge1-\kappa p\).

\subsection{A simultaneous estimate for two adjacent sectors}
\label{high:test}

Use the signs \(+,-\) for the sectors at positive and negative
angles from the selected seam. Let \(\mathcal L_\pm\) denote the mean
in \(\Theta\) on the interval with endpoints \(0,\pm2\pi\delta_\pm\).
For either \(j=+,-\), put
\[
 m_j=N^{-1}\int hA_j,\qquad a_j=hA_j/m_j,\qquad
 W_j=\int a_j\mathcal L_j g .
\]
Thus \(\int a_j=N\) and, by \eqref{high:average},
\[
 W_j=\frac{N\sin\alpha}{\alpha M_0 m_j}\, I_j,\qquad
 W_\pm^0=N\hsinc(\theta_0)e^{\mp i\theta_0}.
\]
We use \(\hsinc t=\sin(t)/t\) with value one at zero.
For \(0\le\lambda_\pm\le1\) we shall prove
\begin{equation}\label{high:target}
 \herr:=\left|\lambda_+(W_+-W_+^0)-\lambda_-(W_--W_-^0)\right|
 < N\hsinc(\theta_0)\sin(2\theta_0)-0.02 .
\end{equation}
Estimating the two periods
together is essential when their nominal directions are close.

Figure~\ref{fig:hst-turn} shows the geometry of the comparison
when one of the two coefficients is one.

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (.20,2.31) {Adjacent angular averages};
  \draw[hst guide] (0,0) circle(1.66);
  \fill[hstOcean!9] (0,0)--(0:1.66) arc(0:66:1.66)--cycle;
  \fill[hstClay!8] (0,0)--(0:1.66) arc(0:-40:1.66)--cycle;
  \draw[hst fine] (66:1.66)--(0,0)--(-40:1.66);
  \draw[hst main,->] (0:1.66) arc(0:66:1.66);
  \draw[hst alt,->] (0:1.66) arc(0:-40:1.66);
  \draw[hstInk,line width=.9pt] (0,0)--(1.94,0) node[right] {$\Theta=0$};
  \node[hst dot] at (0,0) {};
  \node[text=hstOcean] at (34:.93) {$+$};
  \node[text=hstClay] at (-20:.96) {$-$};
  \node[right,text=hstOcean] at (.93,1.53) {$2\pi\delta_+$};
  \node[right,text=hstClay] at (1.56,-1.10) {$-2\pi\delta_-$};
  \node[hst note] at (.20,-2.17) {Intervals at a fixed level};
  \begin{scope}[xshift=5.82cm]
    \node[hst head] at (2.78,2.31) {Nominal directions};
    \coordinate (O) at (0,0);
    \coordinate (M) at (20:4.47);
    \coordinate (P) at (-20:4.47);
    \coordinate (F) at (20:{4.47*cos(40)});
    \draw[hst guide,->] (0,0)--(5.35,0);
    \draw[hst alt,->] (O)--(M) node[right=3pt] {$W_-^0$};
    \draw[hst main,->] (O)--(P) node[right=3pt] {$W_+^0$};
    \draw[hst fine] (20:1.22) arc(20:-20:1.22);
    \node[fill=white] at (1.83,0) {$2\theta_0$};
    \node[hst dot] at (O) {};
    \node[left=2pt] at (O) {$0$};
    \draw[hstInk,densely dashed,line width=.81pt] (F)--(P);
    \draw[hst fine] (F) ++(-70:.23)--++(20:.23)--++(110:.23);
    \node[hst note,anchor=west,fill=white] at (4.15,-.34) {distance};
    \node at (2.78,-2.17) {$|W_+^0|\sin(2\theta_0)$};
  \end{scope}
\end{tikzpicture}
\caption{The two sectors share the seam $\Theta=0$ (schematic). The nominal
vectors have arguments $\mp\theta_0$ for the $+$ and $-$ sectors,
respectively. For $\lambda_+=1$ and $0\le\lambda_-\le1$, the dashed perpendicular gives
a lower bound for $|W_+^0-\lambda_-W_-^0|$. Reflection gives the case
$\lambda_-=1$.}
\label{fig:hst-turn}
\end{figure}

For the mean mode we use the convolution
\begin{equation}\label{high:conv}
 P_j(x)=\int_{-\infty}^x e^{v-x}a_j(v)\hdif v
      =\hprof u_j/m_j\le D .
\end{equation}
Indeed, \((e^x\hprof u_j)'=e^xhA_j\) and
\(e^x\hprof u_j=N\rho_j/M_0\to0\) at the inner end.
For the bound put \(B_j(x)=\int_{-\infty}^x hA_j\).
The difference \(B_j-u_j(N-R)\) vanishes at the inner end and has
derivative \(p(u_j-A_j)(N-R-\hprof)\ge0\), since
\(\hprof\le1-R/N\). Thus \(Nm_j\ge B_j\ge u_j(N-R)\), giving
\begin{equation}\label{high:mass}
 m_j\ge u_j(1-R/N)\ge u_j\hprof.
\end{equation}
Now \(D(1-R/N)-\hprof=(R/N)(1-D)\ge0\), giving \(0<P_j\le D\).
Put \(a_j^*=\lambda_j a_j\), \(\xi=g_0'-g_0\) and
\(P^*=\lambda_+P_+-\lambda_-P_-\). Since \(P_j'=a_j-P_j\),
\[
 (P^*g_0)'=(a_+^*-a_-^*)g_0+P^*\xi .
\]
The product vanishes at both ends. Integration gives
\begin{equation}\label{high:mean}
 \left|\int(a_+^*-a_-^*)g_0\right|
 \le \int D\sigma\sqrt{\tfrac8{13}A+\tfrac{64}{39}E},
\end{equation}
by \(|P^*|\le D\) and \eqref{high:low}. Indeed \(g_0\) is bounded,
and \(P^*\xi\) is integrable since \(D\sigma=CF(1-u)t_*\),
\(t_*\le1+P/N\) and \(\int F(1+E)<\infty\).

Write \(\omega_j^\circ=\mathcal L_j(e^{-i\Theta})\) and
\(R_j^*(x)=\int_x^\infty a_j^*\). We have \(R_j^*\le R\).
If \(A_j(x)\le m_j\), then \(a_j\le h\) on the tail. Otherwise
\(\int_{-\infty}^x a_j=B_j/m_j\ge u_j(N-R)/m_j\ge N-R\),
which gives the same bound by subtraction from \(N\).
At a fixed fraction of the angular interval, \(\Theta'=-v\).
Consequently
\begin{equation}\label{high:moving}
 (m\omega_j^\circ)'=-i m\,\mathcal L_j((v_0-v)e^{-i\Theta})
                       +\hres\omega_j^\circ .
\end{equation}
Put \(S_j=m\omega_j^\circ\), \(H_j=\mathcal L_jg-g_0-S_j\) and
\(K_j=R_j^*S_j-\lambda_j P_jg_0\). Then
\[
 K_j'=a_j^*H_j+R_j^*S_j'-\lambda_j P_j\xi-a_j^*\mathcal L_jg .
\]
At the inner end \(S_j\to W_j^0/N\) and \(R_j^*\to\lambda_jN\),
so \(K_j\to\lambda_j W_j^0\). At the outer end \(K_j\to0\).
Subtract the two identities and integrate first on a finite interval.
The estimates below give an integrable bound for the difference of
the first three terms, using \(Rq(1-u)=Fb\), \(|m|^2\le1+E/2\)
and \(\int F(1+E)<\infty\). Thus the integral of this difference
over the line is
\(\lambda_+(W_+-W_+^0)-\lambda_-(W_--W_-^0)\).

\begin{lemma}[Two moving intervals]\label{high:phase}
At each level, the absolute values of the two differences
\[
 R_+^*\mathcal L_+((v_0-v)e^{-i\Theta})
 -R_-^*\mathcal L_-((v_0-v)e^{-i\Theta}),\qquad
 R_+^*\omega_+^\circ-R_-^*\omega_-^\circ
\]
are bounded, respectively, by \(R\pi q(1-u)U\) and \(RV\), where
\[
 V=\min\{1.45,\max\{1,2\pi/(kp)\}\},\qquad
 \begin{array}{c|cccc}
 k&5&6,7&8,9,10&\ge11\\\hline
 U&.837&.896&.950&1.050 .
 \end{array}
\]
For \(k=5\) and \(p\le1.05\) one can take \(U=.823\).
\end{lemma}
In all subsequent estimates set \(U=.823\) when \(k=5\) and
\(p\le1.05\), and use the tabulated value otherwise.

The proof in Section~\ref{high:phaseproof} uses an integral bound on
\(v_0-v\) over arbitrary arcs and the linearity of \(v\) on each
of the two sectors. The improvement in low orders also uses
\eqref{high:mass} to bound the two tails separately.

\begin{lemma}[Spatial norm]\label{high:spatial}
On the modes \(n\ne0,1\) with squared norm
\(\sum n(n-1)|g_n|^2\), let \(\hwt\) be the dual norm of
\(a_+^*\mathcal L_+-a_-^*\mathcal L_-\).
Then \(\hwt\le\hwt_*:=1.526\,pD\). For \(B=2.3\), \(J=.52\),
\(e=d/2\) with \(d\) from Table~\ref{high:constants}, put
\begin{equation}\label{high:space}
 \hint_e=\int\frac{\hwt^2}{B+JR(R-h/2)+eG}.
\end{equation}
The first numeric column in Table~\ref{high:totals} bounds
\(\hint_e/4\) from above.
\end{lemma}

Section~\ref{high:spaceproof} proves the lemma by computing the
angular kernel and expressing each weight as a mixture of cutoffs.

\subsection{Using both energy estimates}\label{high:virial}

Define
\[
 \begin{gathered}
 T=\sqrt{A+\tfrac32 E},\qquad \hpi=3.141593,\qquad
 L=\hpi b U,\qquad M=C(1-u)t_*,\\
 L_*=\max\{L+.785 M,\tfrac23L+1.092 M\}.
 \end{gathered}
\]
Equations \eqref{high:low}, \eqref{high:mean}, \eqref{high:moving}
and Lemmas~\ref{high:phase}--\ref{high:spatial} imply
\begin{equation}\label{high:basic}
 \herr\le\int F L_* T+\int (\hwt+CFbV)\sqrt E .
\end{equation}
Indeed \(R q(1-u)=Fb\), \(Dq(1-u)=F(1-u)t_*\), and
\[
 L\sqrt{A+E/2}+.785 M\sqrt{A+8E/3}\le L_* T .
\]
By Cauchy--Schwarz the square on the left is bounded by
\((L+.785M)[(L+.785M)A+(L/2+8\cdot.785M/3)E]\).
Dividing the coefficient of \(E\) by \(3/2\) and bounding the
geometric mean of the two factors by their arithmetic mean gives
the claim since \(.785\cdot25/18<1.092\).
The spatial term is integrable by Lemma~\ref{high:spatial} and
\(\int E<\infty\), since the denominator in \eqref{high:space}
is bounded for fixed \(N\).

Keep both integrations by parts on finite intervals.
By \eqref{high:area} and \eqref{high:probability},
\begin{equation}\label{high:FT}
 (-GA)'=FA+2GE=F T^2+G(2-\tfrac32\nu)E .
\end{equation}
For the other derivative the term \(-iv_0m\) in
\eqref{high:low} has zero real pairing with \(m\). Hence
\begin{equation}\label{high:Renergy}
 \begin{aligned}
 \left[\tfrac12 R^2(|m|^2-A)\right]'
   &= R^2(E+\Re(\bar m\hres))-Rh(|m|^2-A)\\
   &\ge R(R-h/2)E-CRFbT\sqrt E .
 \end{aligned}
\end{equation}
Here \(|m|^2-A\le E/2\), \(|m|\le T\) and \(R\sigma\le CFb\).
With \(B,J\) as in Lemma~\ref{high:spatial}, put
\[
 V_*=-dGA+\tfrac12 JR^2(|m|^2-A),\qquad
 Y=B+JR(R-h/2)+dG(2-\tfrac32\nu).
\]
The limits of \(V_*\) at the two ends are \(-d,0\), respectively,
since \(G(-\infty)=A(-\infty)=m(-\infty)=1\) and
\(G(+\infty)=R(+\infty)=0\). By \eqref{high:FT} and
\eqref{high:Renergy}, the integrand on the right in
\eqref{high:basic} is pointwise at most
\[
 BE+V_*'+F(L_*T-dT^2)+[\hwt+CFb(V+JRT)]\sqrt E-YE .
\]
For fixed \(T\) maximize the last two terms over \(\sqrt E\)
by completing the square. Since \(2-\tfrac32\nu\ge1/2\), the integral
of the resulting \(\hwt^2/(4Y)\) is at most \(\hint_{d/2}/4\).
Use \(\hwt\le\hwt_*\) in the mixed terms. With
\[
 m_*=\tfrac12 Cb\hwt_*,\qquad q_*=\tfrac14 C^2b^2F,
\]
set
\begin{equation}\label{high:rs}
 r_0=\frac{m_*V+q_*V^2}{Y},\qquad
 r_1=L_*+\frac{JR}{Y}(m_*+2q_*V),\qquad
 r_2=\frac{(JR)^2q_*}{Y}.
\end{equation}
The remaining terms, apart from \(BE+V_*'\) and the spatial
square, are bounded by \(F[r_0+r_1T-(d-r_2)T^2]\).
Lemma~\ref{high:box} below proves \(r_2<d\). Maximize over \(T\),
integrate on a finite interval and then send its endpoints to
infinity. The left integrand is nonnegative, the correction
contributes \(d\) by its endpoint values, and the remaining upper
bounds are integrable by \eqref{high:log}, Lemma~\ref{high:spatial}
and the estimate for \(\int F\hnum\) below. This gives
\begin{equation}\label{high:reduce}
 \herr\le BZ^2+d+\frac{\hint_{d/2}}4+\int F\hnum,\qquad
 \hnum=r_0+\frac{r_1^2}{4(d-r_2)} .
\end{equation}
Both maximizations are upper bounds, valid irrespective of the
dependence between \(T\) and \(E\).

The last use of the logarithmic identity is quantitative. Put
\(\lambda_0=e^{-.76}\) and \(a_0=BC^2\lambda_0\).
The concave function in \eqref{high:log} lies below its tangent
at \(\mathcal I=.38\). Thus
\[
 BZ^2\le B(1/2-.88\lambda_0)+a_0\int p^2u^2(1-u)^2 .
\]
Since \(-p'=p^2u=Fpt_*/D\), subtracting from \(4/27\) the function
\(u(1-u)^2\) gives
\begin{equation}\label{high:loss}
 BZ^2\le B(1/2-.88\lambda_0)+\tfrac4{27}a_0P-a_0\int F\Lambda,
 \qquad
 \Lambda=\frac{pt_*}{D}(u-\tfrac13)^2(\tfrac43-u)\ge0 .
\end{equation}

\subsection{The four-variable inequality and the turn}
\label{high:certificate}

For each row of Table~\ref{high:constants} define
\begin{equation}\label{high:Phi}
 \begin{aligned}
 f_i(p)&=\sum_{j=0}^2 c_{3(i-1)+j}p^j\quad (i=1,2),\\
 \Phi&=G f_1(p)+G^2f_2(p)+\hprof y(P-p)(c_6+c_7G).
 \end{aligned}
\end{equation}
This polynomial will replace the integral of a pointwise bound by
the difference of two endpoint values.

\begin{table}[htbp]
\centering\small
\caption{Coefficients in \eqref{high:Phi} and the multiplier \(d\).
All entries after the order column are multiplied by \(1000\).}
\label{high:constants}
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{c|r|rrr|rrr|rr}
\(k\)&\(d\)&\(c_0\)&\(c_1\)&\(c_2\)&\(c_3\)&\(c_4\)&\(c_5\)&\(c_6\)&\(c_7\)\\\hline
5&1650&\(-190\)&2600&\(-797\)&1110&\(-1480\)&653&109&1064\\
6--7&1700&2200&\(-1463\)&1044&\(-1263\)&2561&\(-1091\)&0&0\\
8--10&1750&990&1151&\(-189\)&1017&\(-1763\)&954&0&0\\
11--15&1750&1030&2302&\(-1082\)&843&\(-2396\)&1740&0&0\\
16--31&1750&1060&2149&\(-1067\)&228&\(-1355\)&1355&0&0\\
\(\ge32\)&1750&1320&1995&\(-985\)&548&\(-1986\)&1690&0&0
\end{tabular}
\end{table}

\begin{lemma}[Pointwise certificate]\label{high:box}
Let \(a_{\rm lo}=BC^2\cdot.46766\). With \(r=P-p\), set
\begin{equation}\label{high:deriv}
 \begin{aligned}
 \mathcal P={}&\sum_{i=1}^2G^{i-1}
             [i f_i(p)+p^2\zeta f_i'(p)]\\
 &+\rho(c_6+c_7G)\left[\frac{y^2 r}{pu}-p(r+y)\right]
      +c_7\hprof y r .
 \end{aligned}
\end{equation}
For \(0<p\le P\), \(0<\zeta,D,\nu\le1\) and
\(\rho=1-p+p\zeta\ge0\), evaluate the quantities using
\eqref{high:vars}, \(G=R\zeta\), \(F=G\nu\), \(b=p(1-u)\),
\(h=R\rho\) and the constants of Lemma~\ref{high:phase},
with \(U=.823\) for \(k=5,\ p\le1.05\).
Then \(r_2<d\) and \(\hnum\le\mathcal P+a_{\rm lo}\Lambda\).
\end{lemma}

Section~\ref{high:boxproof} proves the lemma by integer interval
arithmetic. Along the actual profiles, \(p'=-p^2u\) and \(F=Ru\)
give \(p'/F=-p^2/R\) and \(Gp'/F=-p^2\zeta\). Using \(G'=-F\),
\(\hprof'=-y\hprof\) and \(\hprof/F=\rho/(pu)\) when differentiating
\eqref{high:Phi} therefore gives \(\mathcal P=-\Phi'/F\).
The limits of \(\Phi\) at the inner and outer ends are respectively
\(f_1(P)+f_2(P)\) and zero. Since \(a_{\rm lo}<a_0\), combining
\eqref{high:reduce}, \eqref{high:loss} and Lemma~\ref{high:box}
gives
\begin{equation}\label{high:final}
 \herr\le f_1(P)+f_2(P)+d+B(1/2-.88\lambda_0)
                  +\tfrac4{27}a_0P+\frac{\hint_{d/2}}4 .
\end{equation}
One may first integrate the pointwise inequality on finite intervals
and then take limits, since \(\int F\Lambda\le4P/27\).
The bounds in Table~\ref{high:totals}, justified in
Section~\ref{high:totalsproof}, give \eqref{high:target} with a
strict gap greater than \(0.02\) in every row.

\begin{table}[htbp]
\centering\small
\caption[Verification of the turn estimate]{Bounds for the spatial term, the right side of
\eqref{high:final}, the target \(N\hsinc(\theta_0)\sin(2\theta_0)\),
and the difference between target and error. Each column is rounded
separately in the indicated direction.}
\label{high:totals}
\begin{tabular}{c|rrrr}
\(k\)&\(\hint_{d/2}/4\) upper&Error upper&Target lower&Gap lower\\\hline
5&.392842&4.932165&4.961936&.029771\\
6--7&.422431&5.091663&5.290931&.199269\\
8--10&.459001&5.289059&5.668318&.379259\\
11--15&.501756&5.580764&5.931695&.350932\\
16--31&.565365&5.532697&6.106213&.573516\\
\(\ge32\)&.920000&6.041229&6.235861&.194633
\end{tabular}
\end{table}

\begin{proof}[Conclusion of the proof of Theorem~\ref{high:turn}]
Interpolate linearly from \(W_j^0\) to \(W_j\) at common time
\(s_0\in[0,1]\). The estimate \eqref{high:target} with one weight
zero puts both interpolants in the open right half-plane, since
\(\sin(2\theta_0)\le\cos\theta_0\) for \(N\ge6\).
For \(\max(\lambda_+,\lambda_-)=1\),
\[
 |\lambda_+ W_+^0-\lambda_- W_-^0|
 \ge N\hsinc(\theta_0)\sin(2\theta_0)
\]
by distance to the line through the other nominal direction.
Equation~\eqref{high:target} therefore excludes positive real
alignment throughout the interpolation. The imaginary part of the
product of the conjugate negative-side interpolant with the
positive-side interpolant starts strictly negative and cannot vanish.
This proves the orientation assertion for \(I_-,I_+\).

The normalization of \(f\) changes by \(e^{2\pi i/N}\) when the selected
seam advances one place, by the apex expansion. The normalizations
of the positive real factors \(N\sin\alpha/(\alpha M_0m_j)\) are
independent of that choice. Thus in a single fixed coordinate the
local interpolations agree on shared axes, and begin at the vertices
of a regular \(N\)-gon taken clockwise. Each turn remains in
\((0,\pi)\), so their sum is a continuous multiple of \(2\pi\)
and stays equal to \(2\pi\). By the seam identity these are the
turns of the closed seam polygon. Project onto the right normal
of a fixed directed side. The projections of the subsequent edge
vectors have positive sign followed by negative sign, with at
most one zero in between, since the directions turn once.
Their sum is zero and the first and last projections are nonzero.
Every other vertex is therefore strictly on the right of the
directed line. This proves strict clockwise convexity and the
claimed triple sign.

Finally choose the two weights so that the longer of \(W_+\) and
\(W_-\) is scaled to the length of the shorter, leaving the shorter
unchanged. The strict gap in \eqref{high:target} implies
\(2\min(|W_+|,|W_-|)\sin(\tau_j/2)>0.02\).
Since both moduli are below \(2N\) by the individual estimates, this
gives \(\tau_j>0.01/N\).
\end{proof}
\endgroup
\section{Completion of the proof and consequences}\label{sec:finish}

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{periodmain}]
Theorems~\ref{low:main} and~\ref{high:turn} give the strict clockwise
orientation of the seam polygon for every positive width vector.
By \eqref{seam} and Proposition~\ref{transfer} this yields
\eqref{orientation} on every required slice. Section~\ref{sec:transfer}.2
therefore gives the finite embedded graph, using the root charts of
Theorem~\ref{root:theorem} and the nonroot charts obtained from
\eqref{orientation}. The count \eqref{count} makes it a tree with
the stated local degrees. The circle-mean argument in
Section~\ref{root:section}.1 gives the potential identity everywhere.
This proves the convergence and density assertions.

For the mother body comparison, translate a chosen leading root to
zero as in \cite{S}. Translation conjugates the differential problem
and translates the spectral parameters. The averaged frozen Toeplitz
probability has moments \eqref{moments}, by the constant-band trace
argument of \cite[Proposition 5]{S}. In fact any measurable
choice of subsequential frozen limits suffices. For fixed $\tau$
the matrices have a common spectral bound, uniform for
$0\le\tau\le1$, and each normalized trace converges to the constant
term of the corresponding power of the symbol. Such a choice exists.
Metrize weak convergence on the compact space of probabilities
on the bounding disk. Start with all indices. At stage $j$ choose
the least index whose measure lies within $2^{-j}$ of infinitely
many of the retained terms, and keep just these nearby terms.
Compactness guarantees a choice, and the infinite-visit test is
Borel since the finite-matrix measures depend continuously on $\tau$.
Picking successively larger surviving indices gives a measurable
Cauchy subsequence and hence a measurable limit. Integration gives \eqref{moments}
for the average. Its potential and that of $\mu_Q$ therefore agree
near infinity and by harmonic continuation on the unbounded component
of the complement of the union of the two supports.
The support of $\mu_Q$ has Hausdorff dimension at most one even
before the tree argument. Away from the finitely many roots each tie lies on
a regular level of the difference of two local heights by
Corollary~\ref{separation}. The local lists are finite, and a countable
cover by charts and compact subarcs suffices.
This is the exterior mother body assertion of \cite[Definition 1]{S}.
It requires no inclusion of the frozen support in $K$.

For completeness we verify that the complement of this finite
planar tree is connected, without requiring regularity of the arcs
at the vertices. Suppose \(x\) belongs to a bounded complementary
component \(V\). On each oriented edge take a continuous argument
of \(z-x\). Fix its value at one vertex, and propagate the
increments along the tree. There is no conflicting prescription,
since there is a unique path from that vertex to every other one.
By shifting each lift by an integral multiple of \(2\pi\), we thus
obtain a continuous argument on the whole tree. Extend it to a
continuous real function \(\theta\) on the plane by the Tietze
extension theorem. On a neighborhood \(U\) of the tree avoiding
\(x\), the function
\[
 L(z)=i\theta(z)+\log((z-x)e^{-i\theta(z)})
\]
is well defined with the principal logarithm. As a continuous lift
it is locally holomorphic and \(L'(z)=1/(z-x)\).
Take a smooth real function \(f\) compactly supported in \(V\)
and equal to one near the compact set
\(\overline V\setminus U\), which contains \(x\).
The derivatives of \(f\) have compact support in \(U\).
Using \(\partial_{\bar z}(1/(z-x))=\pi\delta_x\) and writing
\(u=\Re z\), integration by parts gives
\[
 -\pi=\int\frac{\partial_{\bar z}f}{z-x}\,dA
     =\int_U (\partial_u L)\,\partial_{\bar z}f\,dA
     =-\int_U L\,\partial_{\bar z}(\partial_u f)\,dA=0 .
\]
This excludes bounded components, and compactness leaves only
one unbounded component.

Thus the germ
\eqref{band} continues throughout it by the one-ray formula. Its
jumps are \eqref{perioddiff} and \eqref{jump}. By Proposition~\ref{test}
the class of Definition~\ref{admissible} contains $\mu_Q$ and places
the support of every candidate inside $T_Q$. Proposition~\ref{prop:pf}
fixes its transform germ, hence every holomorphic moment including
the mass. More generally, two finite positive measures supported on
a common compact set of area zero with connected complement are
equal if their exterior germs agree. Indeed both transforms are
holomorphic on the complement and hence agree there by continuation.
The common mass $M$ is the limit of $tC_\nu(t)$ at infinity.
Off the set, differentiation under the integral gives
$dU^\nu=\Re(C_\nu\,dt)$, so the potentials differ by a constant.
This constant vanishes since $U^\nu(t)-M\log|t|\to0$ there, by
uniform convergence of $\log|1-x/t|$ to zero on the support. The
potentials therefore agree a.e.\ in the plane. If $M>0$, divide by
$M$ and apply the circle-mean argument of \S\ref{potential-test}.
For $M=0$ both measures vanish. The tree has area zero by the
dimension bound above, so this applies to $\mu_Q$ and each admissible
candidate solving \eqref{pf}.

Finally the recovery of the support also works when only the order
and the germ are supplied. Write $C_Q(t)=\sum M_m t^{-m-1}$ and put
\[
    B(X)=\sum_{m=0}^{N}\frac{(1+a)_m}{m!}M_m X^m,\qquad
    Q(z)=z^N\big[B(X)^{-k}\big]_{\le N}\big|_{X=1/z}.
\]
The brackets truncate at degree $N$. By \eqref{moment2}, $B$ agrees
with $P^{-a}$ through degree $N$, so $B^{-k}$ agrees with $P$ to
the same order. The triangular nature of this recovery also follows
directly from \eqref{moments}. If $P$ and $\widetilde P$ have constant
term one and agree below degree $m\ge1$, then
\[
 [w^m]\big((1-\tau^kP)^m-(1-\tau^k\widetilde P)^m\big)
   =-m\tau^k(1-\tau^k)^{m-1}[w^m](P-\widetilde P).
\]
Indeed in the difference of powers, only the constant term of the
factor multiplying $P-\widetilde P$ contributes. The multiplier
has strictly negative integral. Thus the moments determine the
coefficients in succession for $1\le m\le N$. Apply \eqref{tree},
or equivalently adjoin to the roots all nonroots satisfying
\eqref{aux}. This selects the relevant period equalities. Only pairs
of shortest rays contribute.
\end{proof}

\subsection{Periods as limits of Stieltjes zero counts}

The probabilities in the local test have a direct spectral meaning.
In this subsection $S_n$ denotes an eigenpolynomial. All the domains
below lie in the $z$-plane. We use the two sides of a sector in the
order in which they occur around the moving point.
Figure~\ref{fig:hst-mass} compares the two complementary angular
gaps in the ordinary two-ray case.

\begin{theorem}\label{counts}
Let $Q$ have noncollinear roots, $t\in T_Q$, and choose any sequence
of spectral parameters $t_n\to t$, allowing a subsequence of degrees.
For any associated eigenpolynomials and any fixed derivative order
$0\le l\le k$, the normalized zero measures of $S_n^{(l)}$ converge
weakly to the same probability $\sigma_t$. It is the unique compactly
supported probability solving \eqref{aux}, with the common factor
canceled at a leading root. Its potential is
\[
 U^{\sigma_t}(z)=B_t(z)=
 L-\dist_{ds_t}(z,\{h_t=L\})
\]
below a high level and equals $h_t$ above it.

Suppose $Q(t)\ne0$ and let $\Omega_{ij}$ be the open sector swept
counterclockwise from the shortest ray $i$ to a distinct shortest
ray $j$, allowing intermediate rays. Write $\theta_i,\theta_j$ for
their angular coordinates on the terminal cylinder.
Form the cycle $\gamma_{ij}$
by going out on $i$, crossing the high cylinder counterclockwise to
$j$ in this sector, and coming back on $j$. Then
\begin{equation}\label{massperiod}
 \lim_{n\to\infty}
 \frac{\#\{z\in\Omega_{ij}:S_n(z)=0\}}{n}
    =\sigma_t(\Omega_{ij})
    =\frac{1}{2\pi i}\int_{\gamma_{ij}}\omega
    =\frac{(\theta_j-\theta_i)\bmod 2\pi}{2\pi}.
\end{equation}
The numerator counts multiplicities. Along an ordinary oriented
spectral edge with $i$ winning on the left,
\begin{equation}\label{variation}
             d\mu_Q(t)=d\big[\sigma_t(\Omega_{ij}(t))\big].
\end{equation}
Here the gap in \eqref{massperiod} runs from $i$ to $j$, so on
this edge the sector fraction is $1-b_e$ in \eqref{root:winding}.
It increases strictly in this orientation. Both the probability
and the sector move with $t$.
\end{theorem}

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (0,2.64) {A sector in the $z$-plane};
  \coordinate (R) at (32:1.77);
  \coordinate (L) at (148:1.77);
  \fill[hstOcean!8] (0,-.19)..controls(.48,.39) and (.97,.61)..(R)
    arc(32:148:1.77)..controls(-.97,.61) and (-.48,.39)..(0,-.19);
  \draw[hst alt,dashed,->,shorten >=2pt] (L) arc(148:392:1.77);
  \draw[hst main,->] (0,-.19)..controls(.48,.39) and (.97,.61)..(R);
  \draw[hst main,->] (R) arc(32:148:1.77);
  \draw[hst main,->,shorten >=3pt] (L)..controls(-.97,.61) and (-.48,.39)..(0,-.19);
  \draw[hst main,->] (65:1.77) arc(65:99:1.77);
  \node[hst dot] at (0,-.19) {};
  \node[below=2pt] at (0,-.19) {$t$};
  \node[above right] at (R) {$\theta_i$};
  \node[above left] at (L) {$\theta_j$};
  \node at (1.03,.17) {$i$};
  \node at (-1.03,.17) {$j$};
  \node at (0,.82) {$\Omega_{ij}$};
  \node[text=hstOcean] at (0,2.02) {$\beta$};
  \node[text=hstClay] at (0,-1.29) {$2\pi-\beta$};
  \node[hst note] at (0,-2.42) {Out on $i$, back on $j$};
  \begin{scope}[xshift=7.23cm]
    \node[hst head] at (0,2.64) {An edge in the $t$-plane};
    \node[text=hstOcean] at (0,1.87) {$\sigma_t(\Omega_{ij})=\beta/(2\pi)$};
    \draw[hst main,->] (-2.60,1.06)--(2.60,1.06)
       node[midway,above=1pt,fill=white,hst note,text=hstOcean] {increases};
    \node at (0,.38) {$i$ wins};
    \draw[hstInk,line width=1.12pt,->] (-2.60,-.08)--(2.60,-.08)
      node[right=2pt] {$e$};
    \node[hst dot] at (0,-.08) {};
    \node at (0,-.47) {$j$ wins};
    \draw[hst alt,dashed,->] (-2.60,-1.01)--(2.60,-1.01)
       node[midway,below=1pt,fill=white,hst note,text=hstClay] {decreases};
    \node[text=hstClay] at (0,-1.85) {$b_e=(2\pi-\beta)/(2\pi)$};
    \node at (0,-2.42) {$d\mu_Q=d[\sigma_t(\Omega_{ij})]=-db_e$};
  \end{scope}
\end{tikzpicture}
\caption{Complementary angular gaps at an ordinary edge. Shading shows
the part of $\Omega_{ij}$ up to a high level. The solid arc on the
terminal cylinder runs counterclockwise from $i$ to $j$ through angle $\beta$. The fraction
$\beta/(2\pi)$ of Stieltjes zeros in the limit varies along the edge.
Its variation gives the Van Vleck mass. The dashed arc gives $b_e$.}
\label{fig:hst-mass}
\end{figure}

\begin{proof}
Existence of spectral sequences at every $t\in T_Q$ follows from
Hausdorff convergence. The compactness and derivative-ratio argument
in Proposition~\ref{test} applies also when $Q(t)=0$, since the
limiting rational function is still finite and nonzero a.e.
Consequently every joint subsequential limit gives a solution to
\eqref{aux}. For a fixed nondegenerate operator, Holst and Shapiro
\cite[Theorem~3]{HS} proved convergence of the Stieltjes zero measures
along any convergent sequence of monic normalized Van Vleck polynomials.
Their Theorem~4 gives uniqueness of the compactly supported probability
solving the algebraic Cauchy transform equation for monic numerator
and denominator of degree difference $k\ge2$. Here that equation is
\eqref{aux} in the $z$-plane. Our metric proof also identifies the
potential and gives the sector counts.

For any such solution use the continuous representative \(V\)
of its potential as in Proposition~\ref{test}. The construction there
also works after cancellation. If \(c=t\) is a root of multiplicity
\(m\), the pulled-back primitive vanishes to order \(k+1-m>0\).
Hence at least one direction of exact increase exists there, which
is all that is required. The same compact-ball argument gives, from
each point below a high level, a minimizing segment of unit increase
reaching that level. As \(V=h_t\) high in the end, the Lipschitz
bound gives \(V\ge B_t\), and the segment gives equality. The
circle-mean argument in \S\ref{potential-test} proves uniqueness
of the measure and hence the asserted convergence.

On either boundary ray $B_t$ increases at unit speed, by minimality
of every final segment. In any regular flat chart along its interior
every active affine function must have directional derivative one
along the ray, by comparison on the two sides of the point
\emph{along} the ray. This determines a unique slope. In particular
the potential is harmonic near every such point and
$C_{\sigma_t}\,dz=\omega=ds$ along the ray on its calibrated sheet.
The vertex $t$ has zero mass by continuity. Hence $\Omega_{ij}$ is
a continuity set of $\sigma_t$, proving the first equality of
\eqref{massperiod}.

Write \(\beta=(\theta_j-\theta_i)\bmod 2\pi\) for the positive
terminal gap. For the two boundary rays alone the winding calculation
in \S3 gives, off those rays,
\[
 2\pi{\bf1}_{\Omega_{ij}}(w)
       =\beta-\Delta_j(w)+\Delta_i(w).
\]
Each \(\Delta_i\) has mean zero for \(\sigma_t\). Indeed on a fixed
time interval \([r,R]\subset(0,\infty)\) the ray stays a positive
distance from the compact support. Fubini gives the mean change of
argument on this interval as
\[
 \int_r^R \Im\bigl(\gamma_i'(s) C_{\sigma_t}(\gamma_i(s))\bigr)\,ds=0.
\]
Near each end the ray has strictly increasing projection on a fixed
direction. Thus on either tail the absolute change of any continuous
argument about \(w\) is at most \(2\pi\). A larger change would cross
the line through \(w\) perpendicular to that direction twice.
The middle part contributes a bounded function on the support, so
dominated convergence proves the assertion. Averaging the winding
identity gives \(\sigma_t(\Omega_{ij})=\beta/(2\pi)\).

Finally the rays reach the same high level at equal times. Their
integrals cancel in \(\gamma_{ij}\). In the end coordinate with
primitive \(h_t+i\theta\), the connecting arc has constant height and
angular increase \(\beta\), so its integral is \(i\beta\). This fixes
the lift in \eqref{massperiod}. On an ordinary edge \eqref{jump}
gives $db_e=-d\mu_Q$, proving \eqref{variation} by the complementary
gap above.
\end{proof}

The formula concerns a limit of actual counts along arbitrary
convergent spectral sequences. No choice of a preferred eigenvector
inside an eigenspace enters it.

\begin{remark}[Moving boundaries at finite degree]
In \eqref{massperiod} one may also count in the sector bounded by the
two continued rays at $t_n$, even when one has ceased to minimize.
Indeed the cone charts preserve the distinct initial
directions. Regular local coordinates give local injectivity in
the middle, and the terminal half-lines stay separated and
injective in the end chart. Any new intersection would give a
sequence of intersection times. Two bounded times have subsequential
limits, contradicting the embedded limiting pair or local injectivity.
One unbounded time is impossible by escape, and two are covered by
the end charts.

To see stability of the side of a point \(w\) off the two rays,
write \(\gamma_q(s)\) for one continued boundary ray with mark
\(q\). For \(u\) near \(w\), the ratio
\[
        \frac{\gamma_q(s)-u}{\gamma_t(s)-w}
\]
stays in the principal slit plane for every \(s\ge0\) when
\((q,u)\) is sufficiently close to \((t,w)\). This follows
by compactness on bounded times and the joint limit of
\(e^{-s}\gamma_q(s)\) at the end. Thus the change in argument
differs from the limiting one by the difference of the principal
arguments of this ratio at the two ends. The two angular changes
are distinct since their terminal directions differ. The sign of
their difference therefore persists. By the winding formula this
fixes membership locally, and hence uniformly on compact sets off
the limiting boundary. For the moving sectors $\Omega_n$, the open sets
$G_N=\operatorname{int}\bigcap_{n\ge N}\Omega_n$ increase to a set
containing the interior of the limiting sector. Applying the open-set
bound for weak convergence to each $G_N$ gives the required lower
bound for the normalized counts. The same argument with the
complements gives the upper bound, since the corresponding increasing
union contains the opposite open sector and the limiting boundary has
zero mass. This proof applies to $S_n^{(l)}$ with normalization
$n-l$ for each $0\le l\le k$.
\end{remark}

\subsection{Uniqueness, degeneracies and examples}
\paragraph{Why the class matters.}
For noncollinear roots the Dirichlet average following
\eqref{moment2} has a planar density and support $K$. Here are details
of absolute continuity that also cover repetitions. An affine line
has probability zero as soon as one root lies off it. Indeed,
condition on the old average at each beta split. Unless both the
new root and the old average lie on the line, at most one value of
the splitting variable reaches it. Induction proves the assertion.
By the same conditioning, every real linear projection that is
nonconstant on the roots has a density. The old average almost surely
projects to a value different from that of the new root, so each
conditional projection is a nonconstant affine image of a beta law.

If the first two roots $\xi,\eta$ are distinct, condition on the
average $z$ of all the others. It lies off their line almost surely.
In the real basis $\xi-\eta,z-\eta$ based at $\eta$, the two
remaining independent beta variables $x,y$ give coordinates
$(x,(1-x)(1-y))$. This pair has an area density by Fubini, since
$x=1$ has probability zero. If the first two roots coincide, remove
the first copy, use induction and restore it by a split. Conditional
on the splitting variable, this last map is almost surely an invertible
affine map of the plane.
Equation~\eqref{moment2} gives it the same exterior germ and hence
the same differential equation there. Its support differs from the
tree. Thus even a positive planar measure restricted to $K$ cannot
in general be identified by the exterior equation alone.

\paragraph{Collinear and lower-order cases.}
For collinear roots the segment $K$ has connected complement and
area zero. For the fixed operator, Shapiro's localization theorem for
Van Vleck roots \cite[Theorem~9]{S11}, restated in
\cite[Theorem~1]{S}, implies that the spectra stay
bounded and every subsequential limit measure is supported on $K$.
Equation~\eqref{moment2} identifies its exterior germ with that of
the Dirichlet image law. The argument above then gives weak convergence,
as in \cite[Theorem 5]{S}. The support is
the whole segment, since the original law has full simplex support.
Together with localization this gives Hausdorff convergence, including
the point mass for a collapsed segment. The same common-exterior
argument gives the mother body, and the hull restriction alone gives
uniqueness for \eqref{pf}. Equations \eqref{band}--\eqref{pf} remain
valid as germ statements regardless of collisions of leading roots.
For a nondegenerate segment the exterior equation holds on its
whole complement by analytic continuation. Fix an interior point
\(t_0\) where \(Q(t_0)\ne0\). To see that both branches extend across
a common disk, write \eqref{pf} as a system
\(Y'=f(t,Y)\) for the derivatives of orders \(0,\ldots,k-1\).
The right side is affine in \(Y\), with holomorphic coefficients
near \(t_0\). Choose a disk of radius \(r\) about \(t_0\) with
\(\|f(t,0)\|\le K_0\), Lipschitz constant at most \(K_0\) in \(Y\)
and \(2rK_0\le1/2\). Starting from any interior point with any
initial value \(Y_0\), integrate successive right sides from that
point, beginning with the constant \(Y_0\). The successive
differences are bounded by \((1+\|Y_0\|)2^{-n}\), \(n\ge1\),
by integration along chords. Uniform convergence of functions and
derivatives gives a solution. Two solutions with the same initial
value agree on any convex subdomain containing that point, by the
same contraction estimate on each closed chord from it. Taking
initial values from the two half disks gives holomorphic extensions
\(C_i,C_j\) satisfying the same equation on the disk. Their
difference solves the homogeneous equation.

Orient the segment from \(\xi\) to \(\xi'\) and put
\(b=(\xi'-\xi)/i\). The chart \(t=t_0+bz\) takes the positive
imaginary direction to the chosen orientation. The two branches
also have the relative-period description \eqref{perioddiff}.
Indeed, for \(v=-b,b\), respectively, choose \(c=t_0-v\), set
\(s=t-c\), and put
\[
 w=(1-x^k)/s,\qquad G(w)=\prod_\ell(1-w(\xi_\ell-c))^a .
\]
The principal factors are regular for \(0\le x\le1\) at \(t_0\)
and on \(\Re((t-t_0)/v)>0\). In fact
\(\Re((\xi_\ell-c)/v)=1\), whereas \(\Re(s/v)>1\) in the
half-plane. Hence \((\xi_\ell-c)/s\) cannot be real and at least
one there, or at \(t_0\) since it is a nonroot. Applying
\eqref{band} after translation and continuing from infinity gives
\[
 C(t)=\int_0^1\frac{dx}{sG(w)} .
\]
Direct substitution on the cover gives the same integral of
\(a\eta\) on \(z=c+1/w,\ y=xw/G(w)\), starting at \(t\) and
ending with \(zy\to1\). Write \(P=1/G\). Up to a common constant
the action is
\[
 A_c=-\log s+\int_0^1\frac{kx^k}{1-x^k}\,(P(w)-1)\,dx .
\]
Indeed the omitted integrand \(kx^k/(1-x^k)\) is independent of
\(c,t\), and \(z(1-x^k)\to s\). The remainder is regular at
\(x=1\) since \(P(0)=1\). Differentiating and integrating
\((xP(w)/s)'\) in \(x\) gives \(A_c'=-C\).
Thus subtraction uses two actual lifts with the same end
normalization.

In this chart the
pulled-back Cauchy field is the holomorphic term \(b C_i\) plus
\(b(C_j-C_i)\mathbf 1_{\Re z>0}\) almost everywhere. Multiplying a
test function by the holomorphic jump and integrating as in
\eqref{jump} gives \(d\mu_Q=(C_j-C_i)\,dt/(2\pi i)\).
The Dirichlet image on a nondegenerate segment is absolutely
continuous by projection, so there is no remaining mass at the
finitely many leading roots. For \(k=2\) with noncollinear roots,
\cite[Theorem~2]{STT} gives the weak limit and its supporting tree.
The same moment argument gives the mother body. For the three arcs
in the parameter plane corresponding to positive critical measures
of mass one, see Mart\'{\i}nez-Finkelshtein and Rakhmanov
\cite[\S8.4, Theorem~8.16]{MR}.

In order one, write $Q(z)=(z-\xi)(z-\xi')$. Translating $\xi$
to zero makes $B_n$ triangular in the monomial basis, with diagonal
$j(\xi'-\xi)/n$ for $0\le j\le n$ and $n\ge1$. Translating back
gives the spectral points $\xi+j(\xi'-\xi)/n$ with multiplicities.
The Riemann sums give the uniform segment law, including the point
mass when $\xi=\xi'$. The mesh tends to zero, giving Hausdorff
convergence as well. By the same moment comparison on the segment,
this law is the Dirichlet average in order one.

\begin{corollary}[A family with a leading root of large degree]\label{star}
Let $Q(z)=z^{k+1}-z$, $k\ge3$. For any allowed lower coefficients,
\[
  T_Q=\bigcup_{\zeta^k=1}[0,\zeta],\qquad
  \mu_Q=\operatorname{Law}(U X Y^{1/k}),
\]
where $U$ is uniform on the $k$-th roots of unity,
$X\sim\operatorname{Beta}(1,a)$, $Y\sim\operatorname{Beta}(a,1-a)$
and all three are independent.
\end{corollary}
\begin{proof}
The roots are noncollinear, since $0,1$ and a primitive $k$-th root
of unity occur among them. A real root of unity would have order at most
two. Apply Theorem~\ref{main} to this polynomial. Both endpoints of
each displayed segment are roots and hence belong to $T_Q$.
Fix $\zeta^k=1$ and $t=x\zeta$ with $0<x<1$. Reflection
$Rz=\zeta^2\bar z$ fixes $t$ and satisfies $Q(Rz)=\zeta^2\overline{Q(z)}$.
It preserves the length density and the high levels in the cylindrical
end, since the normalized differential is conjugated. Thus it takes a
shortest ray to another with the same unit-speed parameter. If that ray
were unique, reflection would fix its value at every time. It would
remain on $\zeta\mathbb R$, where it could reach infinity only by
crossing $0$ or $\zeta$ at positive time. Shortest rays cannot pass
through a leading root. This proves that all the segments lie in $T_Q$.

By \eqref{moment2} the moments
vanish for $k\nmid m$, and for $m=kj$ they equal
\[
 \frac{(kj)!}{(1+a)_{kj}}\frac{(a)_j}{j!}
       =\mathbb E X^{kj}\,\mathbb E Y^j .
\]
The displayed random variable has support exactly the union of
the segments. Indeed both beta laws have support $[0,1]$, so
$XY^{1/k}$ has that same support, and each rotation has positive
probability. Both measures are therefore carried by $T_Q$. Theorem~\ref{main}
has already given a finite tree of area zero with connected complement.
Equality of exterior germs on this common support set identifies
the two measures. Equality of their supports now gives the asserted
formula for $T_Q$. The degree of the central root is exactly
\(k\). Indeed, the rotations \(z\mapsto\zeta z\) with
\(\zeta^k=1\) preserve the canceled metric and the high levels.
Applied to any shortest ray from zero, they give \(k\) different
rays, as a positive-time point is nonzero. The cancellation bound
gives at most \(N-1=k\) rays. Now apply Theorem~\ref{root:theorem}.
\end{proof}
The moment computation also gives a direct example of the need for
the support condition in Problem~3. Even before identifying the
spectral limit, we know that the product law in the corollary and the
Dirichlet law are supported in the same convex hull. Their Cauchy
transforms solve the same equation near infinity. The product law is
carried by finitely many line segments, a set of area zero, while the
Dirichlet law has an area density.

For zero lower coefficients, Colbrook \cite[(1)--(2), \S\S1--5]{C}
gives a proof of the full-sequence limit for $k=3$.
Section~6 of \cite[p.~5]{C} also states the same law and $k$-armed support
with center of degree $k$ for every $k\ge3$ along $n=kq$,
with $X$ and $Y$ interchanged relative to our notation.
Here the law holds along the full sequence for arbitrary fixed
lower coefficients satisfying the degree bounds. The spectra also
converge to the star in Hausdorff distance by Theorem~\ref{main}.
The star refutes the assertion in \cite[\S4, Conjecture~3]{ST}
that every root is a leaf. For simple roots, Shapiro's published
conjecture \cite[Conjecture~1]{S} requires every leaf to be a root
and reserves the converse for generic noncollinear configurations. Theorem~\ref{root:theorem} explains the
distinction by the metric after cancellation.

\subsection{The derivative-period locus in the quartic problem}
Equation (26) of \cite{S} proposes a locus for a period of $\eta$.
It is useful to record precisely what the jump theorem says about it.
On an ordinary edge let $\gamma=b_i-b_j$ be the jump cycle of
the two competing branches. Write $s$ for arclength, so $ds=|dt|$
and $T=dt/ds$ is the unit tangent. Then
\[
   \Re\int_\gamma\omega=0,\qquad
   \Re\left(T\int_\gamma\eta\right)=0,\qquad
   a\left|\int_\gamma\eta\right|=2\pi\,\frac{d\mu_Q}{ds}.
\]
The tangent factor in the middle expression is essential. For example,
rotate the three-arm star of Corollary~\ref{star} by $i$ as in
Figure~\ref{fig:hst-rotation}, so that
$Q(z)=z^4+iz$. Every point of the open arm $(0,i)$ is ordinary.
Indeed the local description in Section~\ref{sec:transfer} gives one
disjoint half-arc per active ray, and an interval has room for
only one on each side by the intermediate value theorem. On this
entire arm the jump period of
$\eta$ is real and nonzero, by \eqref{jump}. This can also be
seen directly at every point \(t_0\) of the arm. Among the finitely
many local branches, some pair ties along a sequence
\(t_0+is_n\) with \(s_n\downarrow0\). Differentiating their
real-part equality at \(s=0\) gives \(\Re(i(C_i-C_j))=0\).
Separation gives \(C_i\ne C_j\). Thus the real part of this
derivative period does not vanish on the arm.

\begin{figure}[htbp]
\centering\small
\begin{tikzpicture}[hst]
  \node[hst head] at (0,2.27) {The original star};
  \foreach \a in {120,240}{
    \draw[hstSlate,line width=1pt] (0,0)--(\a:1.77);
    \node[hst root] at (\a:1.77) {};
  }
  \draw[hst main,line width=1.7pt] (0,0)--(1.77,0);
  \node[hst root] at (0,0) {};
  \node[hst root] at (1.77,0) {};
  \node[left=3pt] at (0,0) {$0$};
  \node[right=3pt] at (1.77,0) {$1$};
  \node at (0,-2.04) {$Q(z)=z^4-z$};
  \draw[hst alt,->] (3.53,-.23) arc(0:90:.81);
  \node[hst note] at (3.11,-.61) {$z\mapsto iz$};
  \begin{scope}[xshift=5.90cm]
    \node[hst head] at (0,2.27) {A quarter-turn};
    \foreach \a in {210,330}{
      \draw[hstSlate,line width=1pt] (0,0)--(\a:1.77);
      \node[hst root] at (\a:1.77) {};
    }
    \draw[hst main,line width=1.7pt] (0,0)--(0,1.77);
    \node[hst root] at (0,0) {};
    \node[hst root] at (0,1.77) {};
    \node[right=3pt] at (0,1.77) {$i$};
    \node[below=2pt] at (0,0) {$0$};
    \draw[hst fine,->] (.39,.29)--(.39,1.40) node[midway,right=2pt] {$T=i$};
    \node at (0,-2.04) {$Q(z)=z^4+iz$};
  \end{scope}
  \begin{scope}[xshift=10.25cm]
    \node[hst head] at (0,2.27) {On the open vertical arm};
    \node at (0,1.05) {$\displaystyle\int_\gamma\eta\ \in\ \mathbb{R}\setminus\{0\}$};
    \draw[hstSlate!55] (-1.65,.28)--(1.65,.28);
    \node at (0,-.45) {$\displaystyle\Re\!\left(T\!\int_\gamma\eta\right)=0$};
    \node at (0,-1.43) {$\displaystyle\Re\!\int_\gamma\omega=0$};
  \end{scope}
\end{tikzpicture}
\caption{The star of Figure~\ref{fig:hst-supports} returns in the
quartic jump test. On the open arm $(0,i)$ the jump cycle $\gamma$
has a real, nonzero $\eta$-period. Multiplication by the unit tangent
makes the product purely imaginary. The action period itself has
zero real part.}
\label{fig:hst-rotation}
\end{figure}

\begin{proposition}\label{rotation}
Fix a noncollinear simple-root quartic and any ordinary open edge.
For all but countably many rotations of the configuration, at most
countably many points of the rotated edge can satisfy
$\Re\int_\gamma\eta=0$ for some integral cycle with nonzero period
germ. In particular even allowing changes of the cycle does not in
general recover a whole edge by that condition.
\end{proposition}
\begin{proof}
With $|b|=1$ replace $(Q,z,t)$ by $(b^4 Q(\cdot/b),bz,bt)$.
The identification $y\mapsto y/b$ preserves $\omega$ and multiplies
$\eta$ by $1/b$. The metric is preserved, so the edge rotates too.
Use integral cycles represented by finite sums of oriented
\(C^1\) pieces in the regular part of the cover, with integer
multiplicities and zero total boundary. Representatives can
avoid the finitely many branch points and ends.

Here is the reduction explicitly for the period of a jump. Cut the
two paths at small positive times and again far out at the normalized
end. In each punctured chart connect the two cut points \(u_0,u_1\)
by \(\exp((1-x)\log u_0+x\log u_1)\), \(0\le x\le1\), staying
within the larger endpoint radius. Use \(z=t+u^k\), \(y=uF(z)\)
at the tip and \(u=1/z\) at the end. Different choices of \(F\) in
the first chart differ by a constant \(k\)-th root of unity absorbed
in \(u\). For the mark \(s\) near \(t\), transport the connecting
arcs by keeping their projections fixed. In the tip chart the new
coordinate is \(u(1-(s-t)/(z-t))^a\). On the end chart the point
stays on the normalized sheet. The two local forms for \(a\eta\) are
\[
 F(s+u^k)\,du,\qquad -a\,\frac{p_s(u)}{1-su}\,du .
\]
Both have primitives on the full disks. Thus the connectors give
exactly the differences of the removed integrals as germs. The two
middle pieces, with opposite signs, and the connectors form an
integral cycle for \(k(C_i-C_j)\). On that very cycle the
\(\omega\)-period gives \(A_i-A_j\) up to an integer multiple
of \(2\pi i\) fixed in the neighborhood. Indeed at the base
point the initial connector integrates \(k u^k F(t+u^k)\,du\).
On the terminal connector use the primitive
\[
 -\log u-\int_0^u\frac{p_t(v)-1}{v}\,dv,
\]
taking the linear interpolation of logarithms in the exponential
parametrization. Both evaluations recover the corresponding endpoint
differences in \eqref{action}. In the neighborhood the derivatives
of the two expressions coincide by differentiation of the compact
ordinary arcs and \eqref{perioddiff}.

We now count period germs directly.

The moving regular surface in \((t,z,y)\)-space is second countable.
Take a countable cover by open charts on which, for fixed parameter
\(s\), the differential \(y\,dz/(z-s)\) has a primitive \(P_i(s,z)\).
Indeed \(y\ne0\) and \(Q(z)\ne0\), so local inversion of the power
map supplies a holomorphic sheet over a product of disks in \(s,z\).
On an overlap the difference \(P_i-P_j\) is independent of \(z\)
locally. As a function germ of \(s\) it can thus be evaluated at
one of a fixed countable dense set of \(z\)'s. Keep the projection
of each piece fixed and transport its sheet as in
\S\ref{sec:band}. Subdivision into chart pieces and cancellation
of endpoint contributions express any period germ as a finite
integer combination of these transition functions. At a joint use
one common primitive for all incident pieces and subtract it from
each local primitive. The common term cancels because the boundary
is zero. Thus a countable family of functions suffices to represent
all the germs, and each period itself is analytic on a neighborhood
by differentiation of the transported integrals.

Cover the open edge by countably many injective analytic charts.
In each chart take a countable dense set of parameters. For every
representing function and every such parameter at which its value
is nonzero, at most two rotations make the value purely imaginary.
Exclude this countable set of rotations. A germ that is nonzero
as a holomorphic germ cannot vanish on an open subarc. Hence for
each remaining rotation the real part of its rotated value is a
nontrivial real analytic germ on the subarc. Its zeros are isolated
for each representing function and chart, so their union is countable.
The exceptional rotations cannot exhaust the unit circle, whose real
projection contains an interval. Likewise the image of any nonempty
open edge under the imaginary part of a local action difference
contains an interval by \eqref{jump}. Thus the countable locus cannot
exhaust the rotated edge.
\end{proof}
A period germ identically zero cannot give the nonzero jump density.
The proposition concerns the literal derivative-period equation with
integral cycles and the given normalization. It is compatible with
the action-period condition in \cite[Section 7]{S}.

\paragraph{Scope.}
The jumps above are jumps of the limiting Cauchy transform. They do
not imply an individual finite-degree quantization formula. The
higher Fuchs indices discussed in \cite[Section 8]{S} concern
polynomials of Van Vleck parameters of a different degree and are
outside Problems 1--3.
\appendix
\begingroup
\newcommand{\hprof}{\widehat H}
\newcommand{\hsinc}{\operatorname{sinc}}
\newcommand{\hwt}{\mathcal W}
\newcommand{\hint}{\mathcal J}
\newcommand{\hnum}{\mathcal C}
\newcommand{\hpi}{\pi_{\mathrm{up}}}
\newcommand{\hdif}{\,\mathrm d}
\newcommand{\hker}{\mathcal A}
\newcommand{\hpair}{\mathcal D_2}
\section{Verification of the uniform turn estimate}
\label{high:verification}

We give the proofs of Lemmas~\ref{high:phase}, \ref{high:spatial}
and~\ref{high:box}, including the finite comparisons used in them.
In the companion directory \texttt{certificate/}, run
\texttt{python3 -B verify.py} for this appendix and separately
\texttt{python3 -B lowcheck.py} for Section~\ref{low:section}.
Use Python~3.10 or later and a C++17 compiler supporting
signed 128-bit integers. Assertions must be enabled. All tests use
integers or rational numbers. The decimal formatting of the output
is applied after the comparisons.

In particular, the enclosures of \(\pi\) used below follow from
\(\pi=16\arctan(1/5)-4\arctan(1/239)\), taking twenty terms in each
alternating series and bounding the remainder by its first omitted
term. Taylor estimates for \(\exp(i x)\) on the real axis use the
integral remainder and \(|\exp(i x)|=1\).

\subsection{Transport of two adjacent averages}
\label{high:phaseproof}

\paragraph{The coefficient of the inhomogeneous term.}
To prove the \(V\) estimate of Lemma~\ref{high:phase}, divide by \(R\)
and allow the two masses to range independently over \([0,1]\).
The norm is convex, so it suffices to check the corners. A single
unit mass gives at most one. With both masses one, the norm is
\(|F_0(a)-\overline{F_0(b)}|\) where
\[
 F_0(t)=\int_0^1 e^{2iwt}\hdif w=e^{it}\hsinc t,\qquad
 a=\pi\delta_+,\quad b=\pi\delta_-.
\]
Here and below \(a,b\) used as angular arguments are local to the
calculation. By \(|F_0'|\le1\), the norm is bounded by
\(a+b\le 2\pi/(kp)\). We also need the bound \(1.45\).

In fact \(M(y)=F_0(y/2)\) lies in the closed disk of center
\(c=31/100\) and radius \(r=29/40\) for every real \(y\).
The diameter gives the desired bound, since
\(\overline{F_0(b)}=M(-2b)\). At zero use \(M(0)=1\), and for
\(|y|\ge5\) use \(|M(y)|\le2/|y|\). For \(0<|y|\le5\) put \(x=|y|\).
Then
\[
 x^2|M(y)-c|^2=2(1-\cos x)-2cx\sin x+c^2 x^2 .
\]
The Taylor polynomials of degrees \(10,11\) at zero are lower
bounds for \(\cos x,\sin x\), respectively, by successive integration
starting with \(\sin x\ge x-x^3/6\). Substituting these bounds gives
\(r^2-|M(y)-c|^2\ge D(x^2)\), where direct expansion gives
\[
 \begin{aligned}
 D(z)&=\frac{1981}{40000}-\frac{z}{50}+\frac{43z^2}{18000}
       -\frac{37z^3}{504000}+\frac{z^4}{864000}
       -\frac{31z^5}{1995840000}\\
 &=\frac{12225289}{38500000000}+\frac{125729z}{3080000000}\\
 &\quad+\left(z-\frac{27}{5}\right)^2
 \left[\frac{402593}{3080000000}+\frac{49319(25-z)}{792000000}
      +z^2\left(\frac{6001}{9979200000}+\frac{31(25-z)}{1995840000}\right)\right].
 \end{aligned}
\]
The last two lines are nonnegative for \(0\le z\le25\).

\paragraph{An arc inequality.}
To treat the other coefficient, put
\[
 U_*=\frac{v_0-v}{\pi q(1-u)},\qquad y_0=\frac{\Theta}{2\pi}.
\]
This function of \(y_0\) has mean zero and \(|U_*|\le1\)
by \eqref{high:velocity}. On every open piece the derivative
\(-2v_\Theta/(q(1-u))\) lies in \([-2/u,2/(1-u)]\)
by \eqref{high:transport}. By continuity and subdivision,
every secant slope lies in the same interval.
For an arc \(I\) of fractional length \(s_0\),
\begin{equation}\label{high:arc}
 \left|\int_I U_*\hdif y_0\right|\le s_0(1-s_0).
\end{equation}
For \(0<s_0<1\), write \(I=[c,c+s_0]\) modulo one. Parametrize
the arc and its complement in opposite directions by
\(x=c+s_0t\) and \(y=c-(1-s_0)t\) for \(0\le t\le1\).
Since \(x-y=t\), periodicity and the slope bounds
\(-2/u\le U_*'\le2/(1-u)\) give
\[
 U_*(x)-U_*(y)\le\min\{2t/(1-u),2(1-t)/u\}.
\]
The right side is triangular with base one and height two, hence
integral one. For the reverse difference interchange \(u\) and
\(1-u\). Thus the two averages differ by at most one. Their weighted
mean is zero, proving \eqref{high:arc}. The endpoints are immediate.

\paragraph{The two unit masses.}
Now let \(a,b\) denote the fractional lengths \(\delta_+,\delta_-\).
Reflection and conjugation permit \(0<b\le a\), \(s_0=a+b\le1\).
Let \(\xi_0,\xi_1,\xi_2\) be the values of \(U_*\) at \(0,a,-b\)
in the coordinate \(y_0\). The function is linear on each interval.
Applying \eqref{high:arc} to the two intervals and their union gives
\begin{equation}\label{high:polytope}
 \begin{gathered}
 |\xi_j|\le1,\qquad |\xi_0+\xi_1|\le2(1-a),\qquad
 |\xi_0+\xi_2|\le2(1-b),\\
 |s_0\xi_0+a\xi_1+b\xi_2|\le2s_0(1-s_0).
 \end{gathered}
\end{equation}
Write
\[
 B_0(r)=\int_0^1(1-t)e^{-2\pi irt}\hdif t,\qquad
 B_1(r)=\int_0^1 t e^{-2\pi irt}\hdif t .
\]
The difference of the two averages of \(U_*e^{-i\Theta}\)
has modulus
\begin{equation}\label{high:obj}
 \left|(B_0(a)-\overline{B_0(b)})\xi_0+
                  B_1(a)\xi_1-\overline{B_1(b)}\xi_2\right|.
\end{equation}
Table~\ref{high:two} bounds this expression whenever \(b\) is
at least the indicated threshold. In particular, for arbitrary
masses in \([0,1]\) the bound \(1.05\) follows by convexity and
the single-mass bound one.

\begin{table}[htbp]
\centering\small
\caption{Upper bounds on the modulus for two unit masses.
The two blocks use the same column headings.}
\label{high:two}
\begin{tabular}{c|cc@{\qquad}c|cc}
\(b\) at least & \(s_0\le1\)& \(s_0\le1/2\)&
\(b\) at least & \(s_0\le1\)& \(s_0\le1/2\)\\\hline
.00&1.050&1.004&.14&.890&.844\\
.08&.970&.952&.15&.876&.821\\
.09&.958&.938&.16&.861&.818\\
.10&.945&.923&.17&.846&.818\\
.11&.932&.905&.18&.830&.818\\
.12&.919&.886&.19&.818&.818\\
.13&.905&.866&&&
\end{tabular}
\end{table}

Here is the verification of Table~\ref{high:two} for the positive
widths used here. The proof in \texttt{Phase/Table.lean} uses the
following affine tests. Write \(x,y,z\) for \(\xi_0,\xi_1,\xi_2\),
\(s=a+b\), \(D=s(1-s)\), \(u=(x+y)/2\), \(v=(x+z)/2\).
For each real linear functional \(\alpha x+\beta y+\gamma z\)
of the complex expression in \eqref{high:obj}, central symmetry
allows \(\alpha-\beta-\gamma\le0\). At fixed \(u,v\) decrease \(x\)
to \(\max(-1,2u-1,2v-1)\), which preserves feasibility and does
not decrease the functional. Three faces suffice.

On \(x=-1\) negate all coordinates, so the pair \(u,v\) for the
negated point satisfies \(0\le u\le1-a\), \(0\le v\le1-b\),
\(au+bv\le D\). To bound the absolute value use the pairs
\[
 (0,0),\ (1-a,0),\ (1-a,1-s-a)
\]
and, when \(a+2b\le1\), also \((0,1-b),(1-s-b,1-b)\).
When \(a+2b\ge1\) use \((0,D/b)\) instead.
Indeed for a linear part \(Au+Bv\), when \(B\le0\) set \(v=0\).
For \(B>0\) use \(v\le(D-au)/b\) if \(bA\ge aB\).
Otherwise use \(u\le(D-bv)/a\) and \(v\le1-b\) when \(A\ge0\),
or \(u\ge0\) and \(v\le1-b\) when \(A<0\). In this last pair of
cases \(v\le D/b\) is also available.

On \(y=1\) we have \(0\le u\le1-a\), \(v\ge b-1\),
\(u-1\le v\le u\), \(|au+bv|\le D\). Use
\[
\begin{gathered}
 (0,0),\ (1-s,1-s),\ (1-a,1-a-s),\\
 (a+2b-1,b-1),\ (b,b-1),\ (1-a,-a)
\end{gathered}
\]
and either \((0,b-1)\) or \((0,-D/b)\).
To see sufficiency for \(Au+Bv\), suppose first \(B\ge0\).
If \(A+B\le0\) use the origin. Otherwise use the upper slant
\(au+bv\le D\) together with \(v\le u\) or \(u\le1-a\),
according as \(bA\le aB\) or \(bA\ge aB\). When \(B<0\) and
\(A+B\ge0\), use \(v\ge u-1\) and \(u\le1-a\).
When \(B<0\) and \(A+B<0\), use \(u\le v+1\), \(v\ge b-1\)
if \(A\ge0\). For \(A<0\) use the lower slant together with
\(v\ge b-1\) if \(bA\ge aB\), or with \(u\ge0\) otherwise.
In the latter case one can also use \(u\ge0,v\ge b-1\) directly.
On \(z=1\) interchange \(u,v\) and \(a,b\), taking the last
test \((0,b-1)\) in the interchanged notation.

For \(y=1\) choose the last test \((0,b-1)\) below \(a+2b=1\)
and \((0,-D/b)\) above it. Wherever \(D/b\) occurs use both
endpoints of \(0\le D/b\le2-a-3b\), since
\(b(2-a-3b)-D=(a-b)(a+2b-1)\ge0\).
Recover the triples by \(y=2u-x,z=2v-x\), using \(x=1\)
on the negated first face, \(x=2u-1\) on the second and
\(x=2v-1\) on the third. Removing duplicates up to sign leaves
ten common affine triples, two more below the line and one more
above. Some test points enlarge the region, which is harmless
for an upper bound. Each coordinate \(c+da+eb\) has modulus at
most three on the triangle and satisfies \(|d|\le4\),
\(2|d|+|e|\le10\).

At \(r=j/600\), \(0\le j\le600\), compute
\(J_n=\int_0^1(1-t)^n e^{-2\pi irt}\hdif t\) using
\[
 (n+1)J_n=1-2\pi i rJ_{n+1},\qquad B_0=J_1,\quad B_1=J_0-J_1 .
\]
Take 32 backward steps from zero for each of \(J_0,J_1\),
replacing \(2\pi r\) by \(628318530717959\,j/(600\cdot10^{14})\).
The error is bounded by \(E(n,32)\), with
\(E(n,0)=1\), \(E(n,m+1)=(7E(n+1,m)+10^{-13})/(n+1)\),
since the replacement has modulus at most seven and error at most
\(10^{-13}\). Direct rational evaluation gives
\(E(0,32),E(1,32)\le10^{-8}\).
Rounding each component down to a multiple of \(10^{-9}\) gives
error at most \(3\cdot10^{-8}\) per complex coefficient, hence at
most \(10^{-6}\) for \eqref{high:obj} at any test point.

If along a line segment the widths change by at most \(A,B\)
and each affine coordinate by at most \(L\), the modulus inside
is bounded by the larger endpoint modulus plus
\[
 \big(20(A^2+B^2)+(16/5)(A+B)L\big)/4 .
\]
Indeed along the segment parametrized on \([0,1]\), expand the
integrand to first order at the interior point. The exponential
remainder is at most half the squared angle change. Integrating
\(t^2\) and using the bound three gives \(2\pi^2<20\) for the
quadratic coefficient of either width. The cross term uses
\(\int_0^1 2\pi t\,dt=\pi<16/5\). Linear interpolation cancels
the first-order term and contributes the factor at most \(1/4\).

The first panel in \((b,a)\) treats the shorter range.
\[
\begin{array}{c|c}
 b & a\\\hline
 {}[0,1/4]&[b,1/2-b]\\
 {}[0,1/3]&[b,1-2b]\ \text{or}\ [1-2b,1-b]\\
 {}[1/3,1/2]&[b,1-b]
\end{array}
\]
On each row start at the left end, step by \(h=6/600\), and
include the right end. Step in \(b\) from the bottom by \(v=3/600\),
including the top. For \(b<3/600\) use \(h=3/600,v=1/600\).
Interpolate along rows with \((A,B,L)=(h,0,4h)\), then between
rows at fixed relative horizontal position with
\((A,B,L)=(2v,v,10v)\). In millionths the error budgets, including
coefficient rounding, are \(820+1226+1=2047\) and
\(205+140+1=346\) on the finer patch. At each node subtract the
corresponding budget from the smallest applicable table bound
and compare squared moduli in integers. All tests pass. Each
displayed threshold is a row, so no interpolation crosses a change
of bound. The scripts \texttt{check\_SCtable.py} and
\texttt{check\_SCphase.py} provide separate checks by subdivision.

\paragraph{The actual masses.}
For sector \(j\), let \(z_j^*=\rho_j/r_j\).
By \eqref{high:mass},
\(a_j\hdif x\le(A_j/u_j)\hdif\log s=\hdif\log z_j^*\).
Together with monotonicity of \(A_j\) this gives
\[
 R_j^*\le-\log z_j^*,\qquad
 (1-R/N)R_j^*/R\le A_j/u_j,\qquad
 R_j^*/R\le\min\{1,A_j/u_j-(\log z_j^*)/N\}.
\]
For the last inequality add the first, divided by \(N\), to the
second. The function \(k(1/u_j-1)+\log A_j\) tends to zero
at the inner end. By \eqref{high:profiles} its derivative in \(x\) is
\(kp A_j(u_j-1)/u_j^2\le0\). Hence
\[
 \frac1{u_j}-1\le-\frac{\log A_j}{k}.
\]
For \(0<w<1\) put
\[
 v_c(w)=e^{-k(1/w-1)},\quad
 l_c(w)=-k^{-1}\log(1-v_c(w)),\quad
 T_c(w)=\min\{1,v_c(w)/w+l_c(w)/N\}.
\]
Then \(A_j\le v_c(u_j)\), \(-\log z_j^*\le l_c(u_j)\), and
\(R_j^*/R\le T_c(u_j)\). Extend \(T_c\) by one for \(w\ge1\).
It is nondecreasing, since \(l_c\) is nondecreasing and
\(\log(u/w)\le u/w-1\le k(1/w-1/u)\) for \(0<w\le u<1\).
When \(R\ge1\) one may also include \(l_c\) in the minimum.

For \(kp\le K\), enlarge the allowed mass rectangle to
\([0,T_a]\times[0,T_b]\), where \(T_a=T_c(Ka)\ge T_b=T_c(Kb)\).
Let \(D_b\) be the applicable bound in Table~\ref{high:two} and
\(S_a\) a single-interval bound for width \(a\). At the corner with
both masses maximal, take the common mass \(T_b\) and its excess
\(T_a-T_b\) to obtain the bound
\begin{equation}\label{high:capcorner}
 (T_a-T_b)S_a+T_bD_b .
\end{equation}
The other corners require only the single-interval bounds and zero.

For the single interval put \(h_0=(\xi_0+\xi_1)/2\),
\(\Delta=(\xi_0-\xi_1)/2\), \(M=|B_0(a)+B_1(a)|=\hsinc(\pi a)\),
\(D=|B_0(a)-B_1(a)|\). Reflection gives \(|B_0|=|B_1|\), so the
squared modulus is \(h_0^2 M^2+\Delta^2D^2\). We have
\[
 D\le\min(2/3,\pi a/3).
\]
For the first bound integrate
\(|1-2t|\le((1-2t)^2+1)/2\). For the second subtract the exponential
at the midpoint and integrate \(\pi a(1-2t)^2\).
Use \(|\Delta|\le1-|h_0|\) and convexity in
\(0\le|h_0|\le1-a\). For \(a\ge .19\),
\[
 M\le1-X^2/6+X^4/120\le .98,\qquad X=\pi a\in[.5,3.15],
\]
by Taylor's inequality and convexity in \(X^2\).
The two endpoints of \(0\le|h_0|\le.81\), with \(D\le2/3\),
give \(S_a=.81\) as a valid upper bound.

For the remaining comparisons use sixteen cells \((l,r]\) with
the following scaled endpoints \(2000l,2000r\).
\[
 \begin{gathered}
 0,\ 160,\ 165,\ 180,\ 200,\ 220,\ 240,\ 245,\ 260,\\
 280,\ 281,\ 300,\ 320,\ 340,\ 360,\ 380,\ 2000 .
 \end{gathered}
\]
For \(r\le.19\) use
\(M_*=1-(3.14l)^2/6+(3.14l)^4/120\) and \(D_*=3.15r/3\)
as upper bounds. Round
\(\sqrt{\max(D_*^2,(1-l)^2 M_*^2+l^2D_*^2)}\) up to millionths
for the bound on \(S_a\).

For \(kp\le4\) take \(K=4\) and calculate the caps at \(k=5\),
which suffices for all \(k\ge5\) since \(v_c,l_c\) decrease with
\(k\). For \(kp\ge4\) take \(K=N\) and use the shorter column of
Table~\ref{high:two}, since \(a+b\le2/(kp)\le1/2\).
For \(k=5,\ p\le1.05\) use \(K=21/4\) in this second range.
In each case take \(w=Kr\). The last cell, or \(w\ge1\), has the
unit mass cap. Otherwise round the reciprocal of
\(\sum_{i=0}^6[k(1/w-1)]^i/i!\) up to millionths to obtain \(v\).
Use the unit cap if \(v\ge1\). For \(v<1\) use
\[
 g(v)=\frac{2v}{2-v}+\frac{v^3}{6(2-v)(1-v)},\qquad
 \widehat T=\min\left\{1,\frac vw+\frac{g(v)}{k(k+1)}\right\}
\]
rounded up to millionths. Indeed \(v\ge v_c(w)\) and
\(g(v)+\log(1-v)\) vanishes at zero and has derivative
\(v^4/[6(2-v)^2(1-v)^2]\ge0\).

Use \(D_b\) at the left endpoint of the cell for \(b\). For every
ordered pair of cells, including equal cells, check the bound
\[
 \widehat T_a\widehat S_a+
 \widehat T_b(\widehat D_b-\widehat S_a)_+ .
\]
In \eqref{high:capcorner} the coefficient of \(S_a\) is nonnegative,
so replace \(S_a\) first. Equal cells cover the single masses.
The comparisons are in \texttt{Phase/Cap16.lean} through
\texttt{Phase/Cap48.lean}, with file indices \(4K\).
The script \texttt{check\_SCcaps.py} uses an independent subdivision.
The resulting bounds for \(5\le k\le11\) are at most \(.818\)
when \(kp\le4\), and respectively
\[
 .837,\quad .866,\quad .896,\quad .922,\quad .938,\quad .949,
 \quad .972
\]
in the second range. For \(k=5,\ p\le1.05\) the bound is \(.823\).
These comparisons, together with the unrestricted bound \(1.05\),
prove Lemma~\ref{high:phase}.

\subsection{The spatial norm of the sector averages}
\label{high:spaceproof}

\paragraph{The angular kernel.}
For \(0\le x\le2\pi\), let \(L_x\) denote averaging on \([0,x]\)
and \(L_{-x}\) averaging on \([-x,0]\), using evaluation at zero
when \(x=0\). In this calculation \(x,y\) are angular lengths.
On the modes and in the dual norm of Lemma~\ref{high:spatial} set
\(\hker(x)=\|L_x\|^2\) and
\(\hpair(x,y)=\|L_x-L_{-y}\|^2\) for \(x+y\le2\pi\).
The real part of the point-evaluation pairing at separation \(s\)
is \(2-K(s)\), where
\[
 K(s)=\sum_{n\ne0,1}\frac{1-\cos(ns)}{n(n-1)}
      =1-\cos s+(\pi-s)\sin s,\qquad 0\le s\le2\pi .
\]
Indeed pair \(n=-m-1,m+2\) for \(m\ge0\). For \(|z|<1\),
integration of the logarithm series gives
\[
 \sum_{m\ge0}\frac{z^{m+2}}{(m+1)(m+2)}=z+(1-z)\log(1-z).
\]
The series converges uniformly on the closed disk. For \(z=e^{is}\ne1\)
add the real parts of the identity and its conjugate multiplied by
\(z\), using \(\arg(1-z)=(s-\pi)/2\). This gives \(2-K(s)\) for
the cosine sum. At \(z=1\) the weights telescope. Averaging yields
\begin{align}
 \hker(x)&=2-2\int_0^1(1-t)K(xt)\hdif t,\label{high:angularA}\\
 \hpair(x,y)&=\hker(x)+\hker(y)-4+
       2\int_0^1\int_0^1 K(tx+sy)\hdif t\hdif s.\label{high:angularD}
\end{align}
The norm of the mean over \([-y,x]\) also gives
\begin{equation}\label{high:Dformula}
 \hpair(x,y)=(x+y)
 \left(\frac{\hker(x)-\hker(x+y)}{y}
          +\frac{\hker(y)-\hker(x+y)}{x}\right),
\end{equation}
with \(\hpair(x,0)=2-\hker(x)-x\hker'(x)\).
We use the inequalities
\begin{equation}\label{high:kernelest}
 \hker''>0,\qquad -\pi/3\le\hker'\le0,\qquad
 \hpair(x,y)\le2.325 .
\end{equation}
The absolute derivative bound follows from
\(K'(s)=(\pi-s)\cos s\) in \eqref{high:angularA}.
Convexity implies monotonicity since \(\hker\ge0\) and
\(\hker(2\pi)=0\).

Here are details of the two angular bounds. Write
\(U(x)=\hker(2\pi x)\), \(F(x)=K(2\pi x)\) for \(0\le x\le1\).
Then \(F'(x)=2\pi^2(1-2x)\cos(2\pi x)\). Let \(C_{12},S_{11}\)
be the Maclaurin polynomials for cosine and sine of degrees 12 and
11. Put \(p=3.1416\), \(z=1-2x\) and
\[
 T(x)=-2p^2z C_{12}(pz)=\sum_{j=0}^{13}d_jx^j,\qquad
 T'(x)=4p^2[C_{12}(pz)-pz S_{11}(pz)].
\]
For \(|z|\le1\) put \(r=\pi z\), \(t=pz\). The next terms bound
\(|\cos t-C_{12}(t)|\le.000105\) and
\(|\sin t-S_{11}(t)|\le.000467\). Using
\(|\pi-p|\le.00001\), \(|\pi^2-p^2|\le.00007\),
\(|\pi^3-p^3|\le.00031\) and the Lipschitz bounds for cosine and sine gives
\[
 |\pi^2\cos r-p^2 C_{12}(t)|\le.0013,\qquad
 |\pi^2 r\sin r-p^2 t S_{11}(t)|\le.017 .
\]
Hence \(|F'-T|\le.003\) and \(|F''-T'|\le.1\).
Set
\[
 P(x)=2+\sum_{j=1}^{14} b_j x^j,\qquad
 b_j=-2d_{j-1}/[j(j+1)(j+2)] .
\]
Equation~\eqref{high:angularA} gives
\(|U'-P'|\le .001\), \(|U''-P''|\le1/60\) by integrating against
\(2t(1-t)\) and \(2t^2(1-t)\).

For positive fractional lengths \(x,y\) with \(s=x+y\le1\) put
\(t=x/s\). Substitution of \(P\) for \(U\) in
\[
 \hpair(2\pi x,2\pi y)
    =\frac{U(st)-U(s)}{1-t}+\frac{U(s(1-t))-U(s)}t
\]
costs at most \(.002s\), by the first derivative estimate.
Subtract the polynomial expression from \(2.322\) and use the
geometric sums for \((1-t^j)/(1-t)\) and its reflection.
Multiplying each monomial of degree \(m\) by
\((t+(1-t))^{13-m}\) gives
\(\sum_{i=0}^{13}Q_i(s)t^i(1-t)^{13-i}\) with
\[
 Q_i(s)=2.322\binom{13}{i}+
 \sum_{j=1}^{14} b_j s^j\sum_{m=0}^{j-1}
 \left[\binom{13-m}{i-m}+\binom{13-m}{i}\right].
\]
Out-of-range binomial coefficients mean zero.
Since \(Q_{13-i}=Q_i\), it suffices to check the eight polynomials
\(Q_0,\ldots,Q_6,P''-1/40\) for nonnegativity on \([0,1]\).
For each substitute \(s=(h+u)/64\), \(0\le h<64\) integral,
and clear positive denominators to obtain \(\sum c_i u^i\).
Start at \(L=0\) and set \(L\leftarrow c_i+\min(0,L)\) in descending
order. This bounds each Horner step from below for \(0\le u\le1\).
All \(8\cdot64\) final values are nonnegative, as checked in
\texttt{Spatial/AngularChecks.lean}. Thus
\(\hpair\le2.322+.002<2.325\), also at zero by continuity,
and \(U''\ge1/40-1/60>0\). This proves \eqref{high:kernelest}.
The function \texttt{angular\_check} in \texttt{extsc\_kernel.py}
gives a separate grid verification.

By \eqref{high:mass}, \(0\le a_j^*\le h/(1-R/N)\le pD\), since
\(A_j\le u_j\). At the four corners of the weight square, the
squared norm is bounded by \(2.325(pD)^2\), using
\(\hker(0)=2\) and \eqref{high:kernelest}. Convexity proves
\(\hwt\le1.526pD\).

\paragraph{Comparison with cutoffs.}
Return to the circle parameter \(x\). Write
\(a=a_+^*\), \(b_*=a_-^*\), \(d_\pm=2\pi\delta_\pm\),
\(d_*=\min(2\pi,2\alpha/p)\), \(A_0=\hker(2\pi/N)\).
Then \(u_jd_*\le d_j\le d_*\) for each sector and
\(d_*\ge2\pi/N\). By convexity and monotonicity,
\[
 \hker(d_*)\le\hker(d_j)\le
       \hker(d_*)+(2-\hker(d_*))(1-u_j).
\]
For \(a\ge b_*\), expand the square as
\[
 \hwt^2=(a-b_*)[a\hker(d_+)-b_*\hker(d_-)]
                       +ab_*\hpair(d_+,d_-).
\]
Interchanging sectors when necessary, we conclude that
\begin{equation}\label{high:spatialmajor}
 \hwt^2\le A_0(a-b_*)^2+2.325ab_*+
        (2-\hker(d_*))\sum_{j=+,-}a_j^2(1-u_j).
\end{equation}
The last term contributes at most
\begin{equation}\label{high:shift}
 \Delta_k=\frac{3691}{1000k^3}
\end{equation}
to \(\hint_e\).
Indeed \(p(2-\hker(d_*))\le p\pi d_*/3\le2\pi^2/(3k)\).
For one sector write \(A=A_j,\ u=u_j,\ w=a_j\).
We have \(w\le pA/u\) by \eqref{high:mass},
\(1/u-1\le-(\log A)/k\) as above and
\(A'=-k(1-A)Ap/u\), hence
\[
 \frac{w^2(1-u)}p\le\frac{-A'}{k^2}\frac{A(-\log A)}{1-A}.
\]
For \(0<A<1\), the inequality \(A(-\log A)\le(1-A^2)/2\)
follows by differentiating the difference and using
\(1-A+\log A\le0\). Thus
\[
 \frac{A(-\log A)}{1-A}
 \le(-\log A)\sum_{j=1}^{16}A^j+\frac{A^{16}(1+A)}2 .
\]
The right side has nonnegative increasing primitive
\[
 \sum_{j=1}^{16}A^{j+1}\left(\frac1{(j+1)^2}
                         -\frac{\log A}{j+1}\right)
          +\frac{A^{17}}{34}+\frac{A^{18}}{36}.
\]
At one this equals \(96825155431261/150117385017600<.645\).
Integrating first on finite intervals and exhausting the real line
gives \(\int w^2(1-u)\hdif x/p\le .645/k^2\).
The two sectors and the denominator bound \(B\) now give
\eqref{high:shift}, since \(4(9.87)(.645)/(3B)=42441/11500<3.691\).

The remaining expression \(A_0(a-b_*)^2+2.325ab_*\) is convex
in each variable separately. Each \(a_j\) is a probability mixture
of functions \(h\,\mathbf1_{\{x\le T\}}/(1-R(T)/N)\).
Indeed, integrate the indicators against \(-dA_j(T)\) and use
the probability measure \((1-R(T)/N)(-dA_j(T))/m_j\)
for the normalized functions. Scaling by \(\lambda_j\) amounts
to allowing mass at the zero function. Apply Jensen's inequality
with independent cutoff parameters to the two variables. Hence an
upper bound uniform over cutoff pairs and individual cutoffs suffices.

\paragraph{The positive term in the denominator.}
Use \(e=d/2\) from Table~\ref{high:constants}, so \(0<e\le1\).
Define
\[
 Q_*(w)=B+Jw(w-H_0(w)/2)+e\min(w,1),\qquad
 Y_*(v)=\int_v^N\frac{H_0(w)}{Q_*(w)}\hdif w .
\]
We claim that
\begin{equation}\label{high:denom}
 \frac{h}{B+JR(R-h/2)+eG}\le\frac{H_0(R)}{Q_*(R)} .
\end{equation}
Put \(t=1-R/N\), \(H=H_0(R)\), \(m=\min(R,1)\) and
\(C_0=B+JR^2\). The two branches \(H=R\) for \(R\le1\) and
\(H=Pt\) for \(R\ge1\) give \(H(R+t-m)=Rt\).
Also \(G=R+(h-R)/p\), \(h\le H\le R\) and \(h/p\le t\), so
\[
 h(R+t-G)=ht+(R-h)h/p\le Rt,\qquad
 hH(m-G)\le Rt(H-h).
\]
Now \(Rt/H\le\max(1,R)\le C_0\), using \(B\ge1\) and
\(2\sqrt{BJ}\ge1\). As \(G\ge0\), this gives
\(e(hm-HG)\le eh(m-G)\le C_0(H-h)\). After cancellation of
the two terms in \(JR hH/2\), this is precisely the cross-multiplied
form of \eqref{high:denom}.

Put \(d_v=1-v/N\). For ordered cutoff parameters
\(r=R(T)\le v=R(S)\), set \(\lambda=d_v/d_r\).
On the interval \(r\le R<v\) one weight is \(h/d_r\) and the
other zero. On \(v\le R\le N\) they are \(\lambda h/d_v,h/d_v\).
Using \(-dR=h\hdif x\) and \eqref{high:denom}, the contribution
after removal of \(\Delta_k\) is bounded by
\[
 A_0\frac{Y_*(r)-Y_*(v)}{d_r^2}
       +[A_0(1-\lambda)^2+2.325\lambda]\frac{Y_*(v)}{d_v^2}.
\]
In particular \(A_0\) can be increased before collecting terms.
Equivalently,
\begin{equation}\label{high:cutoffs}
 \hint_e\le\Delta_k+\sup_{0\le r\le v<N}
 \left\{ A_0\frac{Y_*(r)}{d_r^2}
     +[A_0+(2.325-2A_0)\lambda]\frac{Y_*(v)}{d_v^2}\right\},
\end{equation}
where the supremum includes the first term alone for a single cutoff.

\paragraph{Finite orders.}
For \(5\le k\le31\) we separate the two cutoff parameters.
We first record rational bounds for the angular term and the shift.
For \(0\le s\le x=2\pi/N\),
\(K'(s)=(\pi-s)\cos s\ge\pi-s-\pi s^2/2\), so
\(K(s)\ge\pi s-s^2/2-\pi s^3/6\). Thus \eqref{high:angularA} gives
\[
 A_0\le2-\frac{2\pi^2}{3N}+\frac{\pi^2}{3N^2}
                  +\frac{2\pi^4}{15N^3}
 \le \frac{300N^3-986N^2+500N+2000}{150N^3}.
\]
The last step uses \(9.86\le\pi^2\le10\).

Choose \(A\) at least the rational bound above. Write
\(\beta=2A-2.325\), \(S(w)=Y_*(w)/d_w^2\).
For each order we give \(U>0,\ V\ge0,\ 0\le g\le A\) such that,
for \(0\le w<N\),
\[
 S(w)\le U,\qquad AS(w)-\beta U/d_w\le(A-g)U,\qquad
 (A-gd_w)S(w)\le V .
\]
These constants are local to this estimate.
Put \(z=d_v S(v)\in[0,U]\). At \(w=r\) multiply the first
inequality by \(A\), then combine it with the second using weights
\(1-z/U,z/U\). This gives \(AS(r)-\beta z/d_r\le AU-gz\).
Adding the third inequality at \(w=v\) bounds the sum in braces
in \eqref{high:cutoffs} by \(AU+V\). A lone cutoff costs at most \(AU\).

To check the three inequalities everywhere, use a continuous piecewise
cubic \(F\) on \([0,N]\), with a knot at \(1\) and \(F(N)=0\).
On every cell check the polynomial inequalities
\[
 \begin{aligned}
 -Q_*F'&\ge H_0,& F&\le U d_w^2,\\
 AF&\le (A-g)U d_w^2+\beta U d_w,&
 (A-gd_w)F&\le V d_w^2 .
 \end{aligned}
\]
Integrating the first inequality after division by \(Q_*\) gives
\(Y_*\le F\). The other three yield the required bounds, without
dividing by \(d_N\). Write \(u,v\) for the two affine coordinates on
a cell, with \(u+v=1\) and \(v\) increasing from zero to one.
Each difference has degree at most four. Homogenize it to degree four
with \(u+v\) and check that every coefficient is nonnegative.

The integer data for the \(546\) cells are in
\texttt{HeunSpectralTrees/Spatial/Row0.lean} through
\texttt{Row4.lean}, entries \texttt{cert5} through \texttt{cert31}.
The initial record gives a common scale and the scaled values of
\(e,A,U,g,V\). Each knot gives the scaled values of
\(w,d_w,H_0(w),F(w)\). The two extra integers on a cell give the
scaled coefficients of \(u^2v,uv^2\), with the endpoint values
supplying those of \(u^3,v^3\).
The resulting upper bounds on \((AU+V+3691/(1000k^3))/4\),
in increasing row order and with denominator \(4\cdot10^{10}\),
have numerators
\[
 15713673331,\quad16897231171,\quad18360017370,\quad
 20070210156,\quad22614582397 .
\]
The accompanying \texttt{verify.py} also checks the row bounds
by an independent grid calculation.

\paragraph{Uniform estimate for \(k\ge32\).}
Enlarge \(A_0\) to \(2\) in \eqref{high:cutoffs}. Here
\(e=.875\), \(L=B+e-J/16=3.1425\) and \(N\ge33\).
On \([0,1]\) the reciprocal \(1/(B+ew)\) lies below its chord.
On \([1,N]\) use \(H_0\le1\) and
\(Q_*(w)\ge L+J(w-1/4)^2\). The function
\(F(w)=.783\arctan(.407(w-1/4))\) has derivative at least
\(1/(L+J(w-1/4)^2)\), since \(.783\cdot.407L\ge1\) and
\(.783J\ge.407\). Also \(\arctan(.407\cdot.75)\ge.29\)
by \(\arctan x\ge\sin(\arctan x)=x/\sqrt{1+x^2}\) for \(x\ge0\).
Consequently
\[
 Y_*(0)\le\frac1{6B}+\frac1{3(B+e)}
                  +.783(\pi/2-.29)\le1.1885 .
\]
For \(1\le v<N\), substitute \(w=N-(N-v)t\) and use \(H_0(w)=Pd_w\).
Then
\[
 S(v)=PN\int_0^1\frac{t\hdif t}{Q_*(N-(N-v)t)}
        \le\frac{PN}{2Q_*(v)} .
\]
Since \(Q_*\) is nondecreasing on \([1,N]\), \(S\) is
nonincreasing there. Thus on the entire range \(0\le v<N\)
we have \(S(v)\le(33/32)^2Y_*(0)\le1.265\).
For \(v\le N/3\), \(\lambda\ge2/3\) and the bracket in
\eqref{high:cutoffs} with \(A_0\) increased to \(2\) is at most
\(.884\). For \(v>N/3\), \(v>11\) and \(Q_*(v)\ge.468v^2\),
so \(S(v)\le9/(2\cdot.468k)\le.31\).
Finally \(\Delta_k\le.00012\), so
\[
 \hint_e/4\le
 \tfrac14\left(.00012+2\cdot1.265+
    \max\{.884\cdot1.265,\ 2\cdot.31\}\right)\le.92 .
\]
This proves the last row of the spatial estimate. The finite
comparisons above give the other rows in Table~\ref{high:totals}
and complete the proof of Lemma~\ref{high:spatial}.

\subsection{The interval proof of Lemma~\ref{high:box}}
\label{high:boxproof}

The verifier \texttt{verify\_boxes.cpp} reads the six rows of
\texttt{coefficients.txt}. A row specifies the first and last
orders, the constants \(1000d,1000U\), and the eight coefficients
\(1000c_i\) in Table~\ref{high:constants}. A last order of zero
means no upper bound. On orders from \(a\) to \(b\) use
\[
 P\in[1+1/b,1+1/a],\qquad 1/N\in[1/(b+1),1/(a+1)] ,
\]
interpreting the two left endpoints as \(1,0\) for the infinite
range. Ignoring dependencies between the parameters only enlarges
the enclosures. The initial four-dimensional box is
\([0,1+1/a]\times[0,1]^3\) in \((p,\zeta,D,\nu)\).
Every finite level belongs to the positive part of this box by
\eqref{high:vars}.

\paragraph{Arithmetic.}
Each interval endpoint is an integer in units of \(10^{-9}\).
The functions \texttt{lo} and \texttt{hi} perform division with
floor and ceiling, including for negative numerators. Addition and
subtraction use the extreme endpoints, and multiplication uses
extremal endpoint products with rounding outwards. Division of a
nonnegative interval by a positive one uses opposite endpoints.
For an interval meeting zero, squaring uses zero as the lower
bound. The functions \texttt{top} and \texttt{minbox} enclose
the maximum and minimum by acting on corresponding endpoints.
Stored endpoints have magnitude below \(10^{16}\) in integer units.
This is checked at construction or follows directly for integer
constants and intersections. The sums, midpoint computations and
weighted widths fit signed 64-bit integers. Products and scaled
numerators are formed in signed 128-bit arithmetic, with magnitudes
below \(10^{33}\). Assertions are enabled throughout.

\paragraph{Enclosures near the outer faces.}
Boxes with \(P-p<0\) or \(\rho<0\) throughout are discarded.
Otherwise intersect \(r=P-p\) with the nonnegative half-line and
\(\rho\) with \([0,1]\). For \(t_*\) intersect the enclosures from
\[
 t_*=1-p(1-1/N-\zeta)=\rho+p/N,\qquad t_*\ge1/N .
\]
The bounds \(0\le G\le D\), \(0\le\hprof\le1\) used below are
valid on the stated domain of Lemma~\ref{high:box}. Indeed,
\(t_*-p\zeta=1-\kappa p\ge0\), and \(\rho\le t_*\).

If \(t_*\) has positive lower bound and division gives upper
bound at most \(100\) for \(R=Dp/t_*\), use the resulting
interval. In the remaining boxes use only
\(\min(100,(Dp)_{\rm low}/(t_*)_{\rm high})\), rounded down,
as a lower bound on \(R\). The placeholder value \(100\) used
for the other endpoint in that case is discarded wherever an
upper bound is required. In particular \(G=R\zeta\) then has
upper bound \(D_{\rm high}\). Compute \(F=G\nu\), \(u=\zeta\nu\),
\(b=p(1-u)\), \(\hwt_*=1.526pD\), and
\[
 Y=B+JR^2g_*+dG(2-\tfrac32\nu),\qquad g_*=1-\rho/2 .
\]
Only the lower bound on \(Y\) enters the enclosure of \(1/Y\).
Use also
\[
 \frac{R}{Y}\le\frac{1}{\sqrt{2BJ}}<.647,\qquad
 \frac{R}{Y}\le\frac1{Jg_*R},\qquad
 \frac{R^2}{Y}\le\frac1{Jg_*}.
\]
These follow from \(Y\ge B+Jg_*R^2\) and \(g_*\ge1/2\).
The middle bound is used when the lower endpoint of \(R\)
exceeds one and needs only that lower endpoint. When an upper
bound on \(R\) is available, the code also bounds the last two
ratios by multiplying the corresponding powers by \(1/Y\).

\paragraph{The tested expression.}
For \(k=5\), bound \(U\) by \(.823\) on boxes with
\(p_{\rm high}\le1.05\) and by \(.837\) on every other box,
including those straddling \(1.05\). For all other orders use
the row bound. Start with \(V=1.45\)
and when \(p_{\rm low}>0\) use the minimum with
\(\max(1,2\hpi(P-1)/p)\). In these upper estimates replacing
\(\pi\) by \(\hpi=3.141593\) is valid by monotonicity in \(V\).
Evaluate \eqref{high:rs} using the three ratios just bounded.
A box succeeds only if the upper endpoint of \(r_2\) is less than
\(d\), and then the upper bound for \(\hnum\) in
\eqref{high:reduce} is available.

To enclose the polynomial part of \eqref{high:deriv}, the function
\texttt{pol} evaluates \(n f(p)+p^2\zeta f'(p)\) for a quadratic
\(f(p)=a+bp+cp^2\). For its value term use the identity
\[
 f(p)=a+m(b+cm)+(p-m)[b+c(p+m)]
\]
with \(m\) the midpoint of the box in \(p\), rounded down.
The last term of \eqref{high:deriv} uses
\(\hprof=D\rho/t_*\) when \(c_7>0\) and the division is available.
The two fractions
\[
 \frac{\rho(c_6+c_7G)y^2 r}{pu},\qquad
 \frac{a_{\rm lo}pt_*(u-\tfrac13)^2(\tfrac43-u)}{D}
\]
are nonnegative. Divide the lower numerator endpoints by upper
denominator endpoints, rounding down. An identically zero
denominator on a face requires no estimate there, since only
\(pu,D>0\) occur in the lemma. This gives a lower bound on
\(\mathcal P+a_{\rm lo}\Lambda-\hnum\).

The box is accepted if this bound is nonnegative. Otherwise split
the coordinate having largest width after multiplying the widths
in their stated order by \(6,5,2,3\), respectively, taking the
first in case of a tie. Split at the integer midpoint and include
that point in both subboxes. Both must succeed. An unresolved
box at depth greater than \(100\) stops the verification with
failure. In the row order of Table~\ref{high:constants}, the
numbers of visited nodes, including internal nodes, are
\[
 560379,\quad900523,\quad109443,\quad125315,\quad136815,\quad11407
\]
and the maximum depths are \(30,37,29,29,37,27\). Thus all six
initial boxes are covered, proving Lemma~\ref{high:box}.

The separate formal calculation may split at different coordinates.
The proposed subdivision is checked again at every leaf. Two optional
interval refinements use exact identities. Put
\(A=1-p(1-1/N)\), \(B_0=p\zeta\), so that
\(GA=(D-G)B_0\). For positive denominators intersect the enclosure
of \(G\) with
\[
 \left[\frac{D_- B_{0,-}}{A_++B_{0,-}},
       \frac{D_+ B_{0,+}}{A_-+B_{0,+}}\right].
\]
Here \(-,+\) denote lower and upper endpoints, and the bounds follow
from monotonicity since \(A,B_0,D\ge0\). Also, writing
\(f=1-1/N-\zeta\), \(\alpha_*=\hpi U\),
\(k_*=.785C\), \(h_*=1.092C\), the mixed term \(L_*\) can be enclosed again
using its equivalent form
\[
 (1-u)\max\{k_*+p(\alpha_*-k_*f),\;
              h_*+p(2\alpha_*/3-h_*f)\}.
\]
Neither refinement changes the target inequality.
The separate calculation uses \(1\,114\) subboxes of the six starting
boxes and \(211\,357\) leaves, for \(422\,708\) nodes including the
initial splits. Of the subboxes, \(177\) use the initial enclosure
and \(937\) the refinements. The file \texttt{check\_lean\_plans.py}
compares regenerated data with the subdivision files. The Lean
proofs independently recompute and verify the inequalities on the
leaves and combine the bounds for each of the six starting boxes.

\subsection{Final scalar comparisons}
\label{high:totalsproof}

The driver \texttt{verify.py} checks the order ranges, the
compatibility of \(U\) with the mass bounds, the elementary
constant inequalities in the proof and the scalar bounds in
Table~\ref{high:totals}. For each finite range take the maximum
of the spatial bounds for its individual orders. The last range
uses the uniform estimate in Section~\ref{high:spaceproof}.
For \eqref{high:final}, maximize the quadratic
\(f_1(P)+f_2(P)\) over the entire row interval, checking the
two endpoints and any interior maximum. Bound \(P\) in the
remaining positive term by its upper endpoint. For
\(\lambda_0=e^{-.76}\) use the Taylor sums of degrees \(15\)
and \(16\) as lower and upper bounds, respectively, with the
lower bound in the negative term. In particular
\(\lambda_0>.46766\) as used in Lemma~\ref{high:box} and
\eqref{high:final}.

For a row starting at order \(k_0\) put \(x=3.1415926536/(k_0+1)\).
Then \(0<\theta_0=\pi/N\le x\) and \(2x\le2\).
The polynomial \(L(t)=1-t^2/6+t^4/120-t^6/5040\) is nonnegative
and nonincreasing on \([0,2]\) and bounds \(\hsinc t\) from below
there. Hence throughout the row the target satisfies
\[
 2\pi\hsinc(\theta_0)\hsinc(2\theta_0)
 \ge 2(3.1415926535)L(x)L(2x).
\]
The comparisons use the full rational enclosures before any of the
six-place roundings in Table~\ref{high:totals}.
Each comparison gives a strictly positive excess over \(0.02\)
for the target minus the error bound. These computations establish
the entries of Table~\ref{high:totals} and finish the verification.
\endgroup


\clearpage
\begin{thebibliography}{STT}
\bibitem[BR]{BR}
T.~Bergkvist and H.~Rullg{\aa}rd,
\emph{On polynomial eigenfunctions for a class of differential operators},
Math. Res. Lett. \textbf{9} (2002), 153--171.
\href{https://intlpress.com/site/pub/files/_fulltext/journals/mrl/2002/0009/0002/MRL-2002-0009-0002-a003.pdf}{Publisher's text}.
\bibitem[C]{C}
M.~J. Colbrook,
\emph{A leading Heun root at a branch point of its limiting spectral tree},
online manuscript, 3 November 2026,
\href{https://github.com/MColbrook/AIM/blob/b2ec0fac559f532fc0ed04fce81deea0ce07c68b/research/solutions/1032-heun-star-counterexample/aim1032.pdf}{AIM 1032, manuscript b2ec0fac559f}.
\bibitem[HS]{HS}
T.~Holst and B.~Shapiro,
\emph{On higher Heine--Stieltjes polynomials},
Israel J. Math. \textbf{183} (2011), 321--345.
\href{https://arxiv.org/abs/0904.0218v1}{arXiv:0904.0218v1}.
\bibitem[MR]{MR}
A.~Mart\'{\i}nez-Finkelshtein and E.~A. Rakhmanov,
\emph{Critical measures, quadratic differentials, and weak limits
of zeros of Stieltjes polynomials},
Comm. Math. Phys. \textbf{302} (2011), 53--111.
\href{https://doi.org/10.1007/s00220-010-1177-6}{doi:10.1007/s00220-010-1177-6}.
\href{https://arxiv.org/abs/0902.0193v3}{arXiv:0902.0193v3} (\S8.4).
\bibitem[O]{O}
Y.~Odagiri, \emph{Zero Distributions and a Quartic Oscillator at the
Spectral Edge of a Third-Order Differential Operator}, preprint (2026).
\href{https://hexagonmath.org/abs/2612.11423v1}{Hexagon 2612.11423v1}.
\bibitem[S11]{S11}
B.~Shapiro, \emph{Algebro-geometric aspects of Heine--Stieltjes theory},
J. Lond. Math. Soc. (2) \textbf{83} (2011), 36--56.
\href{https://doi.org/10.1112/jlms/jdq061}{doi:10.1112/jlms/jdq061}.
\bibitem[S]{S}
B.~Shapiro,
\emph{Van Vleck spectra of high-order Heun operators:
finite-band universality and exterior asymptotics},
Anal. Math. Phys. \textbf{17} (2027), article 6.
Published online 7 December 2026.
\href{https://doi.org/10.1007/s13324-026-01290-8}{doi:10.1007/s13324-026-01290-8}.
Problem and equation numbers refer to the published version.
\bibitem[ST]{ST}
B.~Shapiro and M.~Tater, \emph{On spectral polynomials of the Heun equation. I},
J. Approx. Theory \textbf{162} (2010), 766--781.
\href{https://doi.org/10.1016/j.jat.2009.09.005}{doi:10.1016/j.jat.2009.09.005}.
\href{https://arxiv.org/abs/0812.2321v1}{arXiv:0812.2321v1} (\S4).
\bibitem[STT]{STT}
B.~Shapiro, K.~Takemura and M.~Tater,
\emph{On spectral polynomials of the Heun equation. II},
Comm. Math. Phys. \textbf{311} (2012), 277--300.
\href{https://doi.org/10.1007/s00220-012-1466-3}{doi:10.1007/s00220-012-1466-3}.
\end{thebibliography}
\end{document}